\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.00in,top=.96in,bottom=.94in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newcommand{\R}{\mathbb R}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\ind}{\operatorname{ind}_{\rm ev}}
\title{\vspace{-8mm}\bfseries\Large The angle map for four-ended solutions\\
of the Allen--Cahn equation in the plane}

\author[Y. Liu]{Yong Liu}
\address{Yong Liu, School of Mathematics and Statistics,
	Beijing Technology and Business University, Beijing, China}
\email{yliumath@btbu.edu.cn}

\author[K.L. Wang]{Kelei Wang}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan, China}
\email{wangkelei@whu.edu.cn}

\author[Y. Wang]{Yifei Wang}
\address{Yifei Wang, School of Mathematics and Statistics,
	Beijing Technology and Business University, Beijing, China}
\email{wangyf@st.btbu.edu.cn}

\hypersetup{pdftitle={The angle map for four-ended solutions of the Allen-Cahn equation in the plane},
 pdfsubject={Bounded Jacobi fields, Morse index and multiplicity for double well potentials},
 pdfkeywords={Allen-Cahn equation, four-ended solutions, Morse index, Jacobi fields}}
\begin{document}
\begin{abstract}
For the standard Allen--Cahn equation with potential $W_0(u)=(1-u^2)^2/4$, we prove that the angle at infinity is a global smooth coordinate on the space of normalized four-ended solutions in the plane. Each solution has Morse index one, and its bounded Jacobi fields are generated by translations. The conclusion depends on the potential. For even polynomial double wells $W$ arbitrarily close to $W_0$ in $C^1([-1,1])$, the angle map can have arbitrarily many strict local extrema, even when $-W'$ is strictly concave on $(0,\infty)$.
\end{abstract}
\maketitle

\section{Introduction}

We consider the Allen--Cahn equation in the plane and its linearization
\begin{equation}\label{ac}
 \Delta u=W'(u),\qquad L_u=-\Delta+W''(u)\quad\text{in }\R^2 .
\end{equation}
Suppose that outside a large disk the nodal set of $u$ consists of four curves, each asymptotic to an affine ray. This is called four-end solutions.  

Throughout the paper $W$ is smooth, even and nonnegative, with exactly two zeros at $\pm1$. We assume that
\[
 W'<0\ \text{in }(0,1),\qquad W'>0\ \text{in }(1,\infty),\qquad
 W''(0)<0,\qquad W''(\pm1)=2 .
\]  Let $f=-W'$ and let $H$ be the increasing odd heteroclinic joining the two wells. Thus
\[
 H'=\sqrt{2W(H)},\qquad H(0)=0,\qquad H(\pm\infty)=\pm1.
\]
For $W_0$ we have $H(t)=\tanh(t/\sqrt2)$. The energy per unit length of the solution $u(x,y)=H(y)$ is
\[
 \sigma=\int_\R (H')^2\,dt=\int_{-1}^1\sqrt{2W(s)}\,ds .
\]

The original model of Allen--Cahn \cite{AC} describes the motion of interfaces. For stationary solutions the energy per unit length explains the role of straight lines in the plane. Indeed, rescaling $u$ to $u(\cdot/\varepsilon)$ leads to the energy
\[
 \int_\Omega\left(\frac{\varepsilon}{2}|\nabla v|^2+
                     \frac{W(v)}{\varepsilon}\right)\,dx\,dy .
\]
For minimizers, Modica \cite{Mod2} related the limiting energy to the perimeter of the phase regions. For critical points, Hutchinson--Tonegawa \cite{HT} studied the limiting interfaces and their multiplicities. In the other direction, Pacard--Ritor\'e \cite{PR} constructed solutions near suitable nondegenerate minimal hypersurfaces. On a surface the corresponding curves are geodesics. Several transition layers can approach the same geodesic, as in the construction of Liu--Pacard--Wei \cite{LPW}. The relation between curvature, separation of the layers and index also appears in the work of Chodosh--Mantoulidis \cite{CM} in dimension three.

In the plane a single straight interface is particularly rigid. Ghoussoub--Gui \cite{GG} proved that a bounded solution of the standard equation which is strictly monotone in one direction depends on one variable. For a different rigidity result, based on flatness of the level sets, see Savin \cite{Savin} and Wang \cite{Wang}. The simplest example with more than one interface is the saddle solution. After a rotation its nodal set is the union of the coordinate axes, and its sign agrees with that of $xy$. Dang--Fife--Peletier \cite{DFP} studied this solution for bistable nonlinearities.

For a precise description of an end, we follow del Pino--Kowalczyk--Pacard \cite{dPKP}. A four-ended solution belongs by definition to the class $\mathcal M_4$ of \cite{dPKP,KLP}. Outside a disk the nodal set is asymptotic to four affine rays with distinct directions. Near each ray the solution is asymptotic to $H$ or $-H$ evaluated at the signed distance to the corresponding line. The signs alternate in cyclic order, with the same convention for the normal to each ray. More precisely, the difference between $u$ and the function obtained by joining these four translates and rotations of $H$ with a partition of unity belongs to $W^{2,2}(\R^2)$.

This description arises naturally from the study of the Morse index. For compactly supported $H^1$ functions we set
\begin{align*}
 Q_u(v)&=\int_{\R^2}\big(|\nabla v|^2+W''(u)v^2\big)\,dx\,dy,\\
 Q_u(v,\zeta)&=\tfrac14\big(Q_u(v+\zeta)-Q_u(v-\zeta)\big)\\
 &=\int_{\R^2}\big(\nabla v\cdot\nabla\zeta+W''(u)v\zeta\big)\,dx\,dy .
\end{align*}
The Morse index of $u$ is the maximal dimension of a subspace on which $Q_u$ is negative definite. By approximation, smooth functions of compact support lead to the same index. Under a linear bound on the energy in disks, Wang \cite{HT2} proved uniqueness of the blowdown and, for solutions of finite Morse index, multiplicity one. Wang--Wei \cite{WW} proved that finite Morse index alone implies both linear energy growth and finiteness of the number of ends in the plane. In the reverse direction, Mantoulidis \cite{Man} bounded the index of a solution with $2k$ ends from below by $k-1$. Thus for four ends the smallest possible index is one.

Schatzman \cite{Sch} stated that the saddle solution of the standard Allen--Cahn equation has Morse index one. Our proof for the whole family is independent of this assertion. The index of a saddle solution depends strongly on the dimension. In even dimensions the analogue of the two nodal lines is the cone $|x'|=|x''|$ in $\R^m\times\R^m$. Cabr\'e--Terra \cite{CT,CT2} constructed saddle solutions and proved instability in dimensions four and six. Cabr\'e \cite{Cab} proved uniqueness and stability in dimensions at least fourteen, and Liu--Wang--Wei \cite{LWW} proved stability for the standard equation in dimensions eight, ten and twelve. Pacard--Wei \cite{PW} also constructed stable solutions with nonplanar nodal sets in dimensions at least eight. In dimension three, Gui--Wang--Wei \cite{GWW} related the number of ends to the index for solutions with axial symmetry.

We return to the plane. To see how four ends can arise with angles other than $\pi/4$, consider two transition layers that are nearly parallel. Their separation varies slowly along the layers. In the construction of del Pino--Kowalczyk--Pacard--Wei \cite{ME}, the leading equations for the locations of the layers form a Toda system. This construction works for any even number of ends. For four ends it provides a family in which the acute angle between adjacent rays tends to zero. For a discussion of the classification problem see Kowalczyk--Liu--Pacard \cite{NHM}.

The symmetry theorem of Gui \cite{Gui}, in the form stated in \cite[Theorem 2.2]{KLP}, allows us to normalize every member of $\mathcal M_4$ by a rigid motion and a possible change of sign. The normalized solution is even in each variable and satisfies
\begin{equation}\label{norm}
 u_x<0\quad\text{for }x>0,\qquad u_y>0\quad\text{for }y>0.
\end{equation}
The origin is its only critical point. We denote by $a=u(0,0)$ the center value and by $\theta\in(0,\pi/2)$ the angle between the ray in the first quadrant and the positive $x$ axis. The saddle solution in these coordinates has nodal lines $y=\pm x$, so $a=0$ and $\theta=\pi/4$. In what follows, an even function is even in each variable separately. We denote by $\ind(u)$ the index of $Q_u$ on even functions. We shall see that it agrees with the full Morse index.

One can read the directions of the rays from integrals along the two axes. For example, integrating the divergence of the stress tensor over a large quarter disk and using the asymptotics at the end gives
\[
 \sigma\cos\theta=\int_0^\infty
 \left(\tfrac12 u_y(0,y)^2+W(u(0,y))\right)\,dy .
\]
The analogous identity on the horizontal axis has $\sin\theta$ in place of $\cos\theta$. These identities are instances of the Hamiltonian identities studied by Gui \cite{GuiH}. They express the angle in terms of the traces of $u$ on the two axes. For $W=W_0$, the angle in turn determines both traces of the normalized solution.

The local theory of del Pino--Kowalczyk--Pacard \cite{dPKP} describes variations of a solution through changes in the directions and positions of its ends. For four ends, Kowalczyk--Liu--Pacard \cite{KLP} proved that the normalized solutions form a smooth curve and that the angle map is proper and onto. They subsequently proved uniqueness for nearly parallel ends and connectedness of the whole curve \cite{Class}. In particular, one can deform the saddle solution continuously to a solution with any prescribed angle. Along such a deformation the angle could, in principle, pass through the same value several times. Kowalczyk--Liu--Pacard \cite[after Theorem 2.7]{KLP} conjectured that the angle map is a diffeomorphism.

To understand what happens at a critical angle, let $v$ be the derivative of a smooth family of solutions. Then $v$ is a Jacobi field, that is, $L_uv=0$. The derivative of the leading term along the first end can be computed directly. At a fixed point $(x,y)$ let $n=-x\sin\theta+y\cos\theta-r$ be the signed distance to the asymptotic line. We have
\[
 \frac{d}{dt}H(n)
 =-\big(\dot r+(x\cos\theta+y\sin\theta)\dot\theta\big)
   H'(n),
\]
where the dot denotes differentiation in the family parameter $t$. Thus translating the line contributes a bounded term, while rotating it contributes a term which grows linearly along the line. In Lemma~\ref{ends} we justify differentiating the asymptotic expansion of the solution.

The nondegeneracy theorem in \cite{KLP} excludes nonzero Jacobi fields that decay exponentially at all four ends. A bounded field, however, may have a nonzero translation term. For the standard Allen--Cahn equation, Kowalczyk--Liu--Pacard--Wei \cite[Lemma 5.1]{KLPW} related the derivative of the angle to the coefficient of the rotation term and proved that this derivative can vanish at only finitely many points. Our first theorem rules out all such critical points.

There is a related example for which the solutions are explicit. For the elliptic equation $\Delta u=\sin u$, Liu--Wei \cite{LW} classified solutions of finite Morse index and computed the index $k(k-1)/2$ for $2k$ ends. This gives index one for four ends. For the standard Allen--Cahn equation we can determine both the index and all bounded Jacobi fields without an explicit formula for the solutions.

\begin{theorem}\label{main}
Let $W=W_0$. The center value $a$ is a global smooth parameter on the family of normalized four-ended solutions, and
\[
 \theta:(-1,1)\longrightarrow(0,\pi/2)
 \quad\text{is a diffeomorphism with }\theta'(a)>0 .
\]
Every four-ended solution $u$ has Morse index one and satisfies
\[
 \ker_{L^\infty(\R^2)}\big(-\Delta+3u^2-1\big)
       =\operatorname{span}\{u_x,u_y\}.
\]
In particular, if $u$ is even, every bounded even Jacobi field vanishes.
\end{theorem}

The center value remains a global smooth parameter for every potential considered here. We therefore continue to denote the angle by $\theta(a)$. Its behavior can change even among potentials for which $f$ is strictly concave on $(0,\infty)$. The next theorem relates the number of strict extrema of $\theta$ to the index at the saddle solution.

\begin{theorem}\label{many}
Given $\tau>0$ and an integer $m\ge1$, there is an even polynomial
double well $W$ satisfying all the preceding hypotheses, with
\begin{equation}\label{concavity}
 \|W-W_0\|_{C^1([-1,1])}<\tau,\qquad
 W'''(s)>0\quad\text{for every }s>0 ,
\end{equation}
such that the saddle has index exactly $m$ and admits a nonzero bounded
even Jacobi field. For this same potential $\theta(a)$ has at least
$m-1$ distinct strict local extrema in $(-1,0)$ and at least $m-1$
in $(0,1)$. At every such extremum there is a nonzero bounded even
Jacobi field. If $m\ge2$, some open interval of angles has at least
three distinct normalized solutions at each angle. They can be taken
pairwise inequivalent under rigid motions and changes of sign.
\end{theorem}

The inequality $W'''>0$ in \eqref{concavity} implies
\[
 \left(\frac{f(s)}s\right)'=
 -\frac1{s^2}\int_0^s vW'''(v)\,dv<0\qquad\text{for }s>0 .
\]
Thus the saddle solution is still unique in the class obtained by odd reflection of a positive Dirichlet solution in the quadrant. The multiplicity concerns the angle at infinity, with the nodal lines allowed to bend.

To see how a large index can arise from a small perturbation, consider the following family. For odd $N\ge3$ let
\begin{equation}\label{example}
 \begin{aligned}
 G_N(s)&=\sqrt N\int_0^s(1-v^2)^N\,dv,\qquad c_N=G_N(1),\\
 -W_{N,\mu}'(s)&=(1-\mu c_N/2)s(1-s^2)+\mu\big(G_N(s)-c_Ns\big),\\
 W_{N,\mu}(1)&=0,\qquad 0\le\mu\le1/4 .
 \end{aligned}
\end{equation}
Let $I_N(\mu)$ denote the index of the corresponding saddle solution. For fixed $\mu>0$ the perturbation of $W_0'$ stays uniformly bounded in $N$, while $W_{N,\mu}''(0)$ tends to $-\infty$. The following estimate quantifies the increase in the index.

\begin{theorem}\label{quant}
There is an absolute constant $c>0$ such that for odd $N\ge3$ and $0\le\mu\le1/4$,
\begin{equation*}
 I_N(\mu)\ge c\left(1+
       \min\{\sqrt\mu\,\log N,\sqrt{\log N}\}\right).
\end{equation*}
For each fixed $0<\mu\le1/4$,
\begin{equation*}
 \liminf_{\substack{N\to\infty\\N\ {\rm odd}}}
 \frac{I_N(\mu)}{\sqrt{\log N}}\ \ge\ \frac{\sqrt2}{\pi}.
\end{equation*}
For each integer $1\le m<I_N(\mu)$ there exists
$\lambda_m\in(0,\mu)$ for which $I_N(\lambda_m)=m$ and the saddle for
$W_{N,\lambda_m}$ has a nonzero bounded even Jacobi field. For fixed
$m$ and all sufficiently large odd $N$ one can take
$0<\lambda_m\le C_m/(\log N)^2$.
\end{theorem}

The common starting point of the proofs is the behavior of the tangent field $\partial_a u_a$ at infinity. The coefficient of its linearly growing term is determined by $\theta'(a)$. We show that
\[
 \ker_{L^\infty,\mathrm{ev}}L_{u_a}=
 \begin{cases}
 \{0\} &\text{if }\theta'(a)\ne0,\\
 \operatorname{span}\{\partial_a u_a\}&\text{if }\theta'(a)=0 .
 \end{cases}
\]
For nearly parallel ends the index is one and $\theta'(a)>0$. At a critical point of the angle the index can change by at most one. We determine which side has the larger index from the normal displacement of the end.

For $W_0$, suppose that $\theta'$ first vanishes at $a_*\in(-1,0]$. At this point the index is still one. A nodal domain argument applied to linear combinations of $u_x,u_y$ and $\partial_a u$ leads to a strict monotonicity formula. In the first quadrant we use
\[
 P=W_0(u)-\tfrac12|\nabla u|^2,\qquad
 \frac{\nabla u}{|\nabla u|}=(-\sin\alpha,\cos\alpha)
\]
as coordinates. At fixed $\alpha$ the formula reads
\[
 \partial_P\left(\frac{\partial_a u}{|\nabla u|}\right)>0 .
\]
Subtracting the average of this quotient over $(0,P)$ from its value at $P$ and multiplying by $|\nabla u|$, we obtain a positive solution of
\[
 (\Delta+1-3u^2+2\Delta\log P)\xi=0 .
\]
The special form of $W_0$ allows us to construct a function from the stress tensor for which Green's identity contradicts the positivity and decay of $\xi$. This excludes the first critical point.

For \eqref{example}, we estimate the saddle solution near the intersection of its nodal lines. On annuli about the origin, the substitution $\ell=\log(1/r)$ reduces the quadratic form on radial tests to a Dirichlet integral in one variable with an explicit bound on the potential. Counting negative directions on disjoint intervals in $\ell$ gives the lower bound for the index. We then vary the coefficient of the perturbation and use the change of index at a critical angle to count strict extrema. Both constructions in the last section control the distance to $W_0$ in $C^1([-1,1])$. The corresponding question in $C^2([-1,1])$ remains outside the scope of this paper.

This paper is organized as follows. In Section~\ref{family} we study the center value, the angle and the index for a fixed potential. Sections~\ref{geometry} and~\ref{standard} prove Theorem~\ref{main}, and Section~\ref{examples} proves Theorems~\ref{many} and~\ref{quant}.

\section{The angle map and the Morse index}\label{family}

We parametrize the solutions by their center value, determine the index for nearly parallel ends and relate its changes to the critical points of the angle.

\subsection{The center and the angle for a fixed potential}

We fix a potential $W$ as in the Introduction and consider real Jacobi
fields. We first show that the value of a normalized solution at the
origin parametrizes the entire curve of solutions. The expansion of the
tangent vector along the ends then relates the critical points of the
angle to bounded even Jacobi fields.

\begin{lemma}\label{axes}
Every four-ended solution satisfies $-1<u<1$. After a rigid motion
and possibly a change of sign, it is even and satisfies \eqref{norm}.
In these coordinates,
\begin{equation*}
 \{\nabla u=0\}=\{0\},\qquad u_{xx}(0,y)<0<u_{yy}(x,0),\qquad
 u_{xy}(0,0)=0 .
\end{equation*}
The critical point and the eigendirections of its Hessian determine
the center and the two axes up to interchange.
\end{lemma}

\begin{proof}
By Sobolev embedding, the $W^{2,2}$ remainder in the definition of
$\mathcal M_4$ tends uniformly to zero at infinity. Thus
$\limsup_{|z|\to\infty}|u(z)|\le1$. If $u$ took a value greater than
one, it would attain a maximum at which $0\ge\Delta u=W'(u)>0$.
Applying the same argument to $-u$, we obtain $|u|\le1$. Since $u$ is
nonconstant and
\begin{equation*}
 \Delta(1\mp u)=(1\mp u)\int_0^1 W''\big(\pm1+t(u\mp1)\big)\,dt ,
\end{equation*}
the strong maximum principle implies $|u|<1$.

By Gui's theorem \cite[Theorem 2.2]{KLP}, up to a rigid motion and
a change of sign, $u$ is even in both variables and $u_x<0<u_y$ in
the open first quadrant. Both derivatives solve the linearized equation.
By reflection and the strong maximum principle, $-u_x>0$ for $x>0$
and $u_y>0$ for $y>0$. Evenness implies $u_x(0,y)=u_y(x,0)=0$,
so the origin is the unique critical point. The Hopf lemma applied to
$-u_x$ and $u_y$ on the respective half planes shows that
$u_{xx}(0,y)<0<u_{yy}(x,0)$. Since $u_{xy}(0,0)=0$ by evenness,
the coordinate axes are the two eigendirections of the Hessian at
the origin.
\end{proof}

Henceforth we consider normalized solutions. Elliptic regularity
implies that every bounded distributional solution of $L_u\varphi=0$
is smooth.
By \cite[Theorems 2.2--2.7 and the discussion after Theorem 2.4]{KLP}
and \cite[Theorem 1.4]{Class}, the normalized solutions form a connected
smooth curve. The angle is proper and onto $(0,\pi/2)$, and $(\theta,r)$
is an immersion. Here $r$ is the signed distance from the origin to
the asymptotic line of the first end, with the sign specified below.
The change $u\mapsto-u$ reverses the signs in \cite[(1-8)]{Class}.
The projection in \cite{KLP} is $\theta-\pi/4$.

\medskip\noindent\emph{The asymptotic lines.}
In the first quadrant we use the coordinates
\begin{equation*}
 \ell=x\cos\theta+y\sin\theta,\qquad
 n=-x\sin\theta+y\cos\theta-r .
\end{equation*}
The next integral distinguishes translations of the first end from
rotations about the origin.

\begin{lemma}\label{flux}
Suppose the following expansions hold in the closed first quadrant,
also after one differentiation:
\begin{equation*}
 \phi=H'(n)+O(e^{-c|z|}),\qquad
 \psi=\ell H'(n)+O(e^{-c|z|}) .
\end{equation*}
For the outward unit normal $\nu$ of $B_R$,
\begin{equation*}
 \lim_{R\to\infty}\int_{\partial B_R\cap\{x,y>0\}}
   (\phi\partial_\nu\psi-\psi\partial_\nu\phi)\,ds=\sigma .
\end{equation*}
\end{lemma}

\begin{proof}
We orient the arc from the positive horizontal axis to the positive
vertical axis. The leading terms containing $H''$ cancel, and we find
\begin{align*}
 \ell^2+(n+r)^2&=R^2,\qquad \partial_\nu\ell=\ell/R,\qquad
 \,dn=(\ell/R)\,ds,\\
 \phi\partial_\nu\psi-\psi\partial_\nu\phi
 &=(H'(n))^2\ell/R+O((1+R)e^{-cR}),\\
 \int_{\partial B_R\cap\{x,y>0\}}
   (\phi\partial_\nu\psi-\psi\partial_\nu\phi)\,ds
 &=\int_{-R\sin\theta-r}^{R\cos\theta-r}(H'(n))^2\,dn+O(R^2e^{-cR})
 \longrightarrow\sigma .
\end{align*}
\end{proof}

We next choose coordinates in which the asymptotic lines can vary
while the remainder belongs to a fixed weighted space.

\begin{lemma}\label{chart}
Near $u$ the normalized solutions form a smooth curve in the chart
\begin{equation*}
 (w,\beta,b)\longmapsto (u+w)\circ\Phi_{\beta,b}^{-1},\qquad
 (\theta,r)\longmapsto(\theta+\beta,r+b).
\end{equation*}
Here $w$ is even and exponentially decaying in the weighted $W^{2,2}$
space of \cite{dPKP}, and $\Phi_{\beta,b}$ fixes a disk about the origin
and acts by a rigid motion near each end. At $(0,0,0)$ the differential
of the equation maps onto the even weighted $L^2$ space and its kernel
has dimension one. For polynomial $W$ the equation is real analytic in
these coordinates.
\end{lemma}

\begin{proof}
By \cite[Theorem 2.1 and the following remark]{dPKP} the remainder in
the end expansion is continuous locally on the curve in an exponentially
weighted $W^{2,2}$ space. For $z=(x,y)$ with $|z|$ large, Sobolev
embedding and interior estimates for $\Delta u=W'(u)$ imply
\begin{align*}
 \|u-H(n)\|_{C^2(B_1(z))}&\le C e^{-c|z|}
                 &&\text{in a cone about the first end},\\
 \|u-(\pm1)\|_{C^2(B_1(z))}&\le C e^{-c|z|}
                 &&\text{off the four end cones}.
\end{align*}
The sign depends on the well approached by $u$. To estimate higher
derivatives in the first cone, we use the equation for the difference
and interior estimates. Locally uniformly along the curve, for each $k\ge1$,
\begin{align*}
 \Delta(u-H(n))&=(u-H(n))\int_0^1 W''(H(n)+t(u-H(n)))\,dt,\\
 \|u-H(n)\|_{C^k(B_1(z))}&\le C_k\|u-H(n)\|_{L^\infty(B_2(z))}
                        \le C_k e^{-c|z|}
\end{align*}
in that cone. Reflection gives the estimates at the other ends,
and the same argument applies to $u-(\pm1)$ outside the cones.

\smallskip
\noindent\emph{Change of variables.}
We work in the spaces $W^{2,2}_{-\gamma,-\delta}$ and $L^2_{-\gamma,-\delta}$
of \cite[Sections 6 and 8]{dPKP}, with weights invariant under reflection and
$\gamma,\delta>0$ sufficiently small as in \cite[Proposition 6.1]{dPKP}.
On the first end the weight multiplying the function in the norm is
comparable to $e^{\gamma\ell}(\cosh n)^\delta$.

Let $R_\beta$ denote rotation by $\beta$. In the first cone, outside
a large disk, we start with the rigid motion
\begin{equation*}
 \Phi_{\beta,b}(z)=R_\beta z+bR_\beta(-\sin\theta,\cos\theta) .
\end{equation*}
We multiply its displacement from the identity by smooth radial and
angular cutoffs equal to one on a smaller cone near infinity. We extend
the construction by reflection to the other three cones, all chosen
disjoint. The resulting map fixes the inner disk. The first and second
derivatives of the angular cutoffs are bounded by $C/|z|$ and $C/|z|^2$,
respectively. Hence
\begin{align*}
 \|D\Phi_{\beta,b}-\mathrm{Id}\|_\infty+
 \|D^2\Phi_{\beta,b}\|_\infty&\le C(|\beta|+|b|),\\
 |\Phi_{\beta,b}(z)-\Phi_{\beta,b}(z')|
 &\ge\big(1-C(|\beta|+|b|)\big)|z-z'| .
\end{align*}
For small parameters $\Phi_{\beta,b}$ is a proper diffeomorphism,
and its first two derivatives depend analytically on $(\beta,b)$
in $L^\infty$. In the region of rigid motion,
\begin{align*}
 &\Phi_{\beta,b}(z)\cdot(-\sin(\theta+\beta),\cos(\theta+\beta))-(r+b)\\
 &\quad=\big(z+b(-\sin\theta,\cos\theta)\big)\cdot(-\sin\theta,\cos\theta)
      -(r+b)=n .
\end{align*}

We pull the equation back by $\Phi_{\beta,b}$ and apply the chain rule:
\begin{align*}
 0&=W'(u+w)-\Delta\big((u+w)\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b},\\
 \nabla\big((u+w)\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}
 &=(D\Phi_{\beta,b})^{-T}\nabla(u+w),\\
 \Delta\big((u+w)\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}
 &=\frac{\operatorname{div}\!\left(
 (\det D\Phi_{\beta,b})(D\Phi_{\beta,b})^{-1}
 (D\Phi_{\beta,b})^{-T}\nabla(u+w)\right)}{\det D\Phi_{\beta,b}} .
\end{align*}
The coefficients are analytic in $D\Phi_{\beta,b},D^2\Phi_{\beta,b}$
near $(\mathrm{Id},0)$. In the rigid regions,
\begin{equation*}
 (D\Phi_{\beta,b})^T D\Phi_{\beta,b}=\mathrm{Id}
 \quad\Longrightarrow\quad
 \Delta\big(u\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}=\Delta u .
\end{equation*}
In the unbounded regions where the cutoffs vary, $u$ approaches a
well exponentially. It follows that
\begin{align*}
 \left|\Delta\big(u\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}-\Delta u\right|
 &\le C(|\beta|+|b|)(|\nabla u|+|D^2u|)\\
 &\le C(|\beta|+|b|)e^{-c|z|}.
\end{align*}
We choose $\gamma$ and $\delta$ small enough that the weight grows
more slowly than the reciprocal of the exponential bound above.
For each integer $j\ge1$, Sobolev embedding implies
\begin{equation*}
 \|w^j\|_{L^2_{-\gamma,-\delta}}
 \le\|w\|_\infty^{j-1}\|w\|_{L^2_{-\gamma,-\delta}}
 \le C_j\|w\|_{W^{2,2}_{-\gamma,-\delta}}^j .
\end{equation*}
For polynomial $W$, the resulting map into $L^2_{-\gamma,-\delta}$
is analytic. Indeed, since $\Delta u=W'(u)$,
\begin{align*}
 &W'(u+w)-\Delta\big((u+w)\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}\\
 &\quad=\Delta u-\Delta\big(u\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}
 -\Delta\big(w\circ\Phi_{\beta,b}^{-1}\big)\circ\Phi_{\beta,b}
 +\sum_{j=1}^{\deg W-1}\frac{W^{(j+1)}(u)}{j!}w^j .
\end{align*}
For smooth $W$, Taylor's formula for $\|w\|_\infty\le1$ implies
\begin{equation*}
 \left\|W'(u+w)-\sum_{j=0}^m\frac{W^{(j+1)}(u)}{j!}w^j\right\|_{L^2_{-\gamma,-\delta}}
 \le C_m\|w\|_\infty^m\|w\|_{L^2_{-\gamma,-\delta}}
\end{equation*}
and the map is smooth.

\smallskip
\noindent\emph{The extended linearization.}
Let us differentiate at $(w,\beta,b)=0$ in the direction
$(\dot w,\dot\theta,\dot r)$. Since $\nabla\Delta u=W''(u)\nabla u$,
we obtain
\begin{align*}
 \left.\tfrac{\mathrm d}{\mathrm dt}
 \big((u+t\dot w)\circ\Phi_{t\dot\theta,t\dot r}^{-1}\big)\right|_{t=0}
 &=\dot w-\nabla u\cdot\dot\Phi,\\
 \left.\tfrac{\mathrm d}{\mathrm dt}
 \left[\Delta\big((u+t\dot w)\circ\Phi_{t\dot\theta,t\dot r}^{-1}\big)
 \circ\Phi_{t\dot\theta,t\dot r}\right]\right|_{t=0}
 &=\Delta(\dot w-\nabla u\cdot\dot\Phi)+\nabla\Delta u\cdot\dot\Phi,\\
 W''(u)\dot w-\Delta(\dot w-\nabla u\cdot\dot\Phi)-\nabla\Delta u\cdot\dot\Phi
 &=L_u(\dot w-\nabla u\cdot\dot\Phi).
\end{align*}
On the first end,
\begin{align*}
 -\nabla u\cdot\dot\Phi
 &=-\dot\theta(xu_y-yu_x)-\dot r(u_y\cos\theta-u_x\sin\theta)\\
 &=-(\dot r+\dot\theta\,\ell)H'(n)+O(e^{-c|z|}).
\end{align*}
Changing the center of rotation adds a translation. Its tangential
component contributes only an exponentially small term, since
$u_x\cos\theta+u_y\sin\theta=O(e^{-c|z|})$.
The other expansions follow by reflection. Changes of cutoff contribute
$O((1+|z|)|\nabla u|)=O(e^{-c|z|})$ on the transition regions.
Thus, modulo the weighted space, the two geometric variations are
precisely the even combinations of the end variations in
\cite[Proposition 6.2 and Section 8]{dPKP}.
We take the second exponent in \cite[Definition 2.3]{dPKP} equal to
$-\delta$. In the first quadrant,
\begin{equation*}
 \ell=x\cos\theta+y\sin\theta\ge\min\{\cos\theta,\sin\theta\}|z|,
 \qquad e^{\gamma\ell}(\cosh n)^\delta\ge e^{c|z|}.
\end{equation*}
The reflected estimates also hold on sufficiently small overlaps
near the bisectors. Thus, if $L_uv=0$ and $v\in L^2_{-\gamma,-\delta}$,
local elliptic estimates imply
\begin{equation*}
 \|v\|_{W^{2,2}(B_1(z))}
 \le C\|v\|_{L^2(B_2(z))}
 \le Ce^{-c|z|}\|v\|_{L^2_{-\gamma,-\delta}} .
\end{equation*}
The nondegeneracy theorem \cite[Theorem 2.4]{KLP} now implies $v=0$.
By \cite[Proposition 6.2]{dPKP} the full extended operator maps onto
$L^2_{-\gamma,-\delta}$ and its kernel has dimension four. The weight
varies by a bounded factor on each unit ball. Summing local estimates
over a covering with bounded overlap, we obtain
\begin{equation*}
 \|w\|_{W^{2,2}_{-\gamma,-\delta}}
 \le C\big(\|L_u w\|_{L^2_{-\gamma,-\delta}}+
                 \|w\|_{L^2_{-\gamma,-\delta}}\big).
\end{equation*}
Since $L_u$ commutes with both reflections, we can average a solution
over the group generated by these reflections whenever the data are
even. The extended operator is therefore onto in the even spaces.

\smallskip
\noindent\emph{Dimension of the even kernel.}
The kernel splits into four parity classes. We indicate the parities
in $x$ and $y$ by signs, with $+$ for even and $-$ for odd. Translations
and rotation account for three classes, since on the first end
\begin{align*}
 L_u(xu_y-yu_x)&=xL_u u_y-yL_u u_x-2u_{xy}+2u_{yx}=0,\\
 u_x&=-\sin\theta\,H'(n)+O(e^{-c|z|}) &&(-,+),\\
 u_y&=\cos\theta\,H'(n)+O(e^{-c|z|}) &&(+,-),\\
 xu_y-yu_x&=\ell H'(n)+O(e^{-c|z|}) &&(-,-).
\end{align*}
In each class the two coefficients of $H'(n)$ and $\ell H'(n)$
on the first end determine the field. Indeed, if both vanish, reflection
implies exponential decay at all four ends. Away from the cones,
exponential decay follows from the definition of the extended space.
Thus the field vanishes by \cite[Theorem 2.4]{KLP}.

If two independent fields belonged to the same class, we could choose
linear combinations $\phi,\psi$ with the leading terms of
Lemma~\ref{flux}. Interior estimates ensure exponential decay of
the first derivatives of the remainders. By parity, the four arcs
contribute equally to the boundary integral in Green's identity.
Lemma~\ref{flux} would then imply
\begin{align*}
 0&=\lim_{R\to\infty}\int_{B_R}(\psi L_u\phi-\phi L_u\psi)\,dz\\
  &=\lim_{R\to\infty}\int_{\partial B_R}
    (\phi\partial_\nu\psi-\psi\partial_\nu\phi)\,ds
    =4\int_\R H'(n)^2\,dn=4\sigma>0 .
\end{align*}
Each class therefore has dimension at most one. Since their dimensions
sum to four, the even kernel has dimension one.

\smallskip
\noindent\emph{The local family.}
The implicit function theorem now provides a smooth local curve.
Suppose $u_j\to u$ in the normalized family, with end data
$(\theta+\beta_j,r+b_j)$. The estimates at the ends imply
\begin{align*}
 u_j\circ\Phi_{\beta_j,b_j}&\longrightarrow u
     \quad\text{in }C^2_{\rm loc}(\R^2),\\
 \sum_{i=0}^2|D^i(u_j\circ\Phi_{\beta_j,b_j}-u)|
    &\le Ce^{-c|z|}\qquad\text{for large }|z|.
\end{align*}
For $\gamma+\delta<c$, dominated convergence implies convergence in
$W^{2,2}_{-\gamma,-\delta}$ of the difference to zero. Thus the chart
contains all nearby solutions. Conversely, each solution in the chart
is even and has four ends, with the same limits as $u$ along the axes.
Lemma~\ref{axes} determines its
axes and the limits fix the signs in \eqref{norm}.
\end{proof}

We can now differentiate the expansion at infinity while keeping the
point in the plane fixed.

\begin{lemma}\label{ends}
Let a dot denote differentiation along a smooth regular parametrization
of the normalized family, at a fixed point $z=(x,y)$. Locally uniformly
in the parameter, for $k\ge0$,
\begin{equation*}
 \|u-H(n)\|_{C^k(B_1(z))}\le C_k e^{-c|z|}\qquad\text{for }x,y\ge0,
\end{equation*}
and in the same quadrant, with an error bounded in $C^k(B_1(z))$ by
$C_k e^{-c|z|}$,
\begin{equation}\label{exp}
 \dot u=-(\dot r+\ell\dot\theta)H'(n)+O(e^{-c|z|}),\qquad
 (\dot r,\dot\theta)\ne(0,0) .
\end{equation}
Reflection gives the expansions in the other quadrants. Outside fixed cones
about the four ends, $u$ tends exponentially to the corresponding well
and $\dot u$ to zero, with the same derivative bounds.
\end{lemma}

\begin{proof}
The estimates for $u$ follow from \cite[Theorem 2.1]{dPKP} as in
Lemma~\ref{chart}. Outside a smaller cone in the first quadrant,
$|n|\ge c|z|$ for $|z|$ large, and the exponential convergence of $H$
to the wells extends the estimate to the whole quadrant.

We fix a chart as in Lemma~\ref{chart} and a compact parameter
interval in its domain. For $z=\Phi_{\beta,b}(q)$ we differentiate
the pullback identity at fixed $q$. Since the weighted norm of $\dot w$
is bounded on the interval and $|z|\le C(1+|q|)$, we obtain
\begin{align*}
 \dot u(z)&=\dot w(q)-\nabla u(z)\cdot\dot\Phi_{\beta,b}(q),
 \qquad L_u\dot u=0,\\
 |\dot w(q)|&\le C e^{-c|q|}\|\dot w\|_{W^{2,2}_{-\gamma,-\delta}}
 \le C e^{-c'|z|}.
\end{align*}
On the smaller cone the map is a rigid motion. Evaluating
$\theta,r,n,\ell$ at the current parameter, we find
\begin{align*}
 \dot\Phi_{\beta,b}(q)
 &=\dot\theta\,(-y,x)+\dot r\,(-\sin\theta,\cos\theta),\\
 \dot u(x,y)&=\dot w(q)-\dot\theta(xu_y-yu_x)
                    -\dot r(u_y\cos\theta-u_x\sin\theta)\\
 &=-(\dot r+\ell\dot\theta)H'(n)+O((1+|z|)e^{-c'|z|}).
\end{align*}
Away from the smaller cones,
\begin{equation*}
 |\dot u(z)|\le|\dot w(q)|+C(1+|z|)|\nabla u(z)|
 \le C(1+|z|)e^{-c'|z|}.
\end{equation*}
To estimate derivatives of the error on the smaller cone, we use
the equation for $H'$ and the orthogonality of the coordinates:
\begin{align*}
 \nabla\ell\cdot\nabla n&=0,\qquad |\nabla n|^2=1,\qquad
 H'''(n)=W''(H(n))H'(n),\\
 \Delta\big((\dot r+\ell\dot\theta)H'(n)\big)
 &=(\dot r+\ell\dot\theta)H'''(n),\\
 L_u\big(\dot u+(\dot r+\ell\dot\theta)H'(n)\big)
 &=\big(W''(u)-W''(H(n))\big)(\dot r+\ell\dot\theta)H'(n)\\
 &=O((1+|z|)e^{-c|z|}).
\end{align*}
The estimates for $u-H(n)$ imply the same bound for derivatives of
the last expression of every fixed order. Interior estimates in the
cones and the equation $L_u\dot u=0$ elsewhere imply \eqref{exp}
in $C^k$ after decreasing $c$. Since the end data define an immersion,
$(\dot r,\dot\theta)\ne(0,0)$.
\end{proof}

\medskip\noindent\emph{The center value as a parameter.}
To prove that a tangent vector has nonzero value at the origin, we
first study the nodal domains of even Jacobi fields. For $R>1$ we
use the radial cutoff
\begin{equation*}
 \eta_R(z)=
 \begin{cases}
 1& |z|\le R,\\
 \log(R^2/|z|)/\log R& R<|z|<R^2,\\
 0& |z|\ge R^2.
 \end{cases}
\end{equation*}

\begin{lemma}\label{truncation}
For $v\in C^2(\R^2)$ we have
\begin{align*}
 \int_{\R^2}|\nabla\eta_R|^2\,dz&=\frac{2\pi}{\log R},\\
 Q_u(\eta_R v)&=\int_{\R^2}\eta_R^2 v L_u v\,dz+\int_{\R^2}v^2|\nabla\eta_R|^2\,dz .
\end{align*}
If $\phi$ is a Jacobi field of $u$ bounded on a nodal domain $D$, then
$\eta_R\phi\mathbf 1_D\in H^1_0(D)$,
$\nabla(\phi\mathbf 1_D)=\mathbf 1_D\nabla\phi$ almost everywhere, and
\begin{equation*}
 Q_u(\eta_R\phi\mathbf 1_D)=\int_D\phi^2|\nabla\eta_R|^2\,dz
 \le \frac{2\pi}{\log R}\|\phi\|_{L^\infty(D)}^2 .
\end{equation*}
The Dirichlet form is nonnegative on each coordinate half plane.
More precisely, for $\zeta\in C^\infty_c(\{x>0\})$,
\begin{equation*}
 Q_u(\zeta)=\int_{x>0}u_x^2|\nabla(\zeta/u_x)|^2\,dz .
\end{equation*}
The same formula holds on $x<0$, and with $u_y$ on $y>0$ and $y<0$.
\end{lemma}

\begin{proof}
Polar integration gives
\begin{equation*}
 \int_{\R^2}|\nabla\eta_R|^2\,dz
 =\frac{2\pi}{(\log R)^2}\int_R^{R^2}\frac1r\,dr
 =\frac{2\pi}{\log R}.
\end{equation*}
The identity for $Q_u(\eta_Rv)$ follows by expanding
$|\nabla(\eta_Rv)|^2$ and integrating $\nabla v\cdot\nabla(\eta_R^2v)$
by parts. To justify integration by parts on $D$, we use the following
truncations, which have compact support in $D$:
\begin{equation*}
 \eta_R\mathbf 1_D\operatorname{sgn}(\phi)(|\phi|-\varepsilon)_+
 \xrightarrow[\varepsilon\downarrow0]{H^1}
 \eta_R\mathbf 1_D\phi\in H^1_0(D).
\end{equation*}
This convergence also proves the gradient formula on $B_R$.
Testing $L_u\phi=0$ with $\eta_R^2\phi\mathbf 1_D$, we obtain
\begin{equation*}
 \int_D \eta_R^2\big(|\nabla\phi|^2+W''(u)\phi^2\big)\,dz
   =-2\int_D\eta_R\phi\,\nabla\eta_R\cdot\nabla\phi\,dz .
\end{equation*}
Expanding $Q_u(\eta_R\phi\mathbf 1_D)$ proves the stated estimate.
Finally, since $u_x<0$ on $x>0$, we may test $L_u u_x=0$ there
with $\zeta^2/u_x$ for $\zeta\in C^\infty_c(\{x>0\})$. This gives
\begin{equation*}
 Q_u(\zeta)=\int_{x>0}\left|\nabla\zeta-\frac{\zeta}{u_x}\nabla u_x\right|^2\,dz
 =\int_{x>0}u_x^2|\nabla(\zeta/u_x)|^2\,dz .
\end{equation*}
Reflection and interchange of the variables prove the other identities.
Nonnegativity extends to $H^1_0$ by density.
\end{proof}

The tangent vector can grow linearly along the ends. The next lemma
requires only a lower bound.

\begin{lemma}\label{oneside}
Let $\phi$ be an even Jacobi field bounded below on $\R^2$.
If $\phi(0,0)=0$, then $\phi\equiv0$.
\end{lemma}

\begin{proof}
We adapt the nodal domain argument of \cite[Section 6]{KLP}.
Suppose $\phi\not\equiv0$. We first show that every nodal domain $D$
on which $\phi$ is bounded meets both axes. If $D\subset\{x>0\}$,
we apply Lemma~\ref{truncation} by approximation in
$H^1_0(\{x>0\})$. For $K\Subset D$ and $R$ large,
\begin{equation*}
 \int_K u_x^2|\nabla(\phi/u_x)|^2\,dz
 \le Q_u(\eta_R\phi\mathbf 1_D)\longrightarrow0 .
\end{equation*}
Thus $\phi/u_x$ is constant in $D$. By unique continuation,
$\phi=cu_x$ throughout the plane, which contradicts the evenness of
$\phi$ in $x$. Reflection excludes $D\subset\{x<0\}$. The same
argument with $u_y$ excludes both half planes bounded by $y=0$.
Thus $D$ meets both axes. Each reflection fixes a point of $D$ and
maps $D$ onto a nodal domain, so both reflections preserve $D$.

By strong unique continuation, $\phi$ vanishes to finite order $k$
at the origin. Since $\Delta\phi=W''(u)\phi$, the first nonzero
homogeneous term in the Taylor expansion is harmonic. Evenness in
both variables implies that $k\ge2$ is even and
\begin{equation*}
 \phi(r\cos\beta,r\sin\beta)
 =c r^k\cos k\beta+O(r^{k+1}),\qquad c\ne0 .
\end{equation*}
We choose nodal domains $D_+$ and $D_-$ containing short radial
segments of opposite signs with the origin in their closure. Since
$\|\phi\|_{L^\infty(D_-)}\le-\inf\phi<\infty$, the preceding argument
implies $-D_-=D_-$.

Let $\gamma$ be a polygonal path in $D_-$ joining a point to its
negative. Following $\gamma$ and then $-\gamma$ defines a closed
curve $\Gamma_-$ in $D_-$. Its winding number about the origin is odd:
\begin{equation*}
 \frac1{2\pi}\int_{\Gamma_-}\,d\arg z
 =\frac1\pi\int_\gamma\,d\arg z\in2\mathbb Z+1 .
\end{equation*}
The winding number is constant on the connected set $D_+$ and takes
the same value there as at the origin by continuity. It vanishes at
every $b\notin\Gamma_-$ with $|b|\ge\max_{z\in\Gamma_-}|z|$, since
the ray from $b$ radially outward misses $\Gamma_-$. Consequently,
\begin{equation*}
 D_+\subset B_{\max_{z\in\Gamma_-}|z|},\qquad
 \sup_{D_+}|\phi|\le\max_{|b|\le\max_{z\in\Gamma_-}|z|}|\phi(b)|<\infty .
\end{equation*}
We can therefore apply the same argument to $D_+$ and construct
$\Gamma_+\subset D_+$. The two inclusions contradict each other:
\begin{equation*}
 \max_{z\in\Gamma_+}|z|<\max_{z\in\Gamma_-}|z|<\max_{z\in\Gamma_+}|z| .
\end{equation*}
\end{proof}

To determine the range of the center value we use two conserved
integrals. We shall also use the function $P$ defined below when we study
the standard Allen--Cahn equation.

\begin{lemma}\label{hamlemma}
For a normalized solution let $P=W(u)-|\nabla u|^2/2$. Then
\begin{align*}
 P&>0,\qquad \nabla P=(\Delta u\,\mathrm{Id}-D^2u)\nabla u,\qquad
 \Delta P=2\det D^2u,\\
 D^2u\,\nabla P&=(\det D^2u)\nabla u,\qquad
 \partial_y(P+u_x^2)=\partial_x(u_xu_y),\quad
 \partial_x(P+u_y^2)=\partial_y(u_xu_y),\\
 \operatorname{div}\left(\frac{\nabla P}{|\nabla u|^2}\right)
 &=0\qquad\text{on }\R^2\setminus\{0\}.
\end{align*}
On every horizontal and vertical line, respectively,
\begin{equation}\label{ham}
 \begin{aligned}
 \int_0^\infty u_x^2\,dx&\le\int_0^\infty(P+u_x^2)\,dx
      =\sigma\sin\theta,\\
 \int_0^\infty u_y^2\,dy&\le\int_0^\infty(P+u_y^2)\,dy
      =\sigma\cos\theta .
 \end{aligned}
\end{equation}
In particular,
\begin{align*}
 \|u_x\|_\infty^3&\le C(W)\sin\theta,\\
 \int_{-1}^a\sqrt{2W(s)}\,ds&\le\sigma\sin\theta,\qquad
 \int_a^1\sqrt{2W(s)}\,ds\le\sigma\cos\theta .
\end{align*}
\end{lemma}

\begin{proof}
We derive the identities that imply the strict form of Modica's
bound \cite{Modica} in the plane. Differentiating $P$ and using
$\Delta u=W'(u)$, we obtain
\begin{align*}
 \nabla P&=(\Delta u\,\mathrm{Id}-D^2u)\nabla u
   =\begin{pmatrix}u_{yy}&-u_{xy}\\-u_{xy}&u_{xx}\end{pmatrix}\nabla u,\\
 \Delta P&=W''(u)|\nabla u|^2+W'(u)\Delta u-|D^2u|^2
             -\nabla u\cdot\nabla\Delta u\\
          &=(\Delta u)^2-|D^2u|^2=2(u_{xx}u_{yy}-u_{xy}^2),\\
 D^2u\,\nabla P&=(\det D^2u)\nabla u .
\end{align*}
By Lemma~\ref{axes}, $|\nabla u|>0$ away from the origin.
The preceding identities then imply
\begin{equation*}
 \operatorname{div}\left(\frac{\nabla P}{|\nabla u|^2}\right)
 =\frac{\Delta P}{|\nabla u|^2}
  -2\frac{\nabla u\cdot D^2u\,\nabla P}{|\nabla u|^4}=0 .
\end{equation*}
By Lemma~\ref{ends} and the minimum principle, for $0<\varepsilon<|z|<R$,
\begin{align*}
 \sup_{\partial B_R}|P|
 &\le\sup_\R\big|W(H)-\tfrac12(H')^2\big|+Ce^{-cR}=Ce^{-cR},\\
 P(z)&\ge\min_{\partial B_\varepsilon\cup\partial B_R}P
 \xrightarrow[\varepsilon\downarrow0,\ R\to\infty]{}
 \min\{W(a),0\}=0 .
\end{align*}
Since $P(0)=W(a)>0$, the strong minimum principle implies $P>0$.

The equation $\Delta u=W'(u)$ implies the two differential identities
below. Evenness and the decay at infinity in Lemma~\ref{ends}
eliminate the boundary terms after integration:
\begin{align*}
 \partial_y\left(W(u)+\tfrac12 u_x^2-\tfrac12 u_y^2\right)
 &=(W'(u)-u_{yy})u_y+u_xu_{xy}=\partial_x(u_xu_y),\\
 \partial_x\left(W(u)+\tfrac12 u_y^2-\tfrac12 u_x^2\right)
 &=(W'(u)-u_{xx})u_x+u_yu_{xy}=\partial_y(u_xu_y),\\
 \frac{\mathrm d}{\mathrm dy}
 \int_0^\infty\left(W(u)+\tfrac12 u_x^2-\tfrac12 u_y^2\right)\,dx
 &=[u_xu_y]_{x=0}^{x=\infty}=0,\\
 \frac{\mathrm d}{\mathrm dx}
 \int_0^\infty\left(W(u)+\tfrac12 u_y^2-\tfrac12 u_x^2\right)\,dy
 &=[u_xu_y]_{y=0}^{y=\infty}=0 .
\end{align*}
To evaluate the first integral, we fix $\theta$ and let $y\to+\infty$.
Since $2W(H)=(H')^2$, Lemma~\ref{ends} implies
\begin{align*}
 W(H(n))+\tfrac12(\sin^2\theta-\cos^2\theta)H'(n)^2
 &=\sin^2\theta\,H'(n)^2,\\
 \int_0^\infty\!\left|W(u)+\tfrac12(u_x^2-u_y^2)-\sin^2\theta\,H'(n)^2\right|\,dx
 &\le C\int_0^\infty e^{-c\sqrt{x^2+y^2}}\,dx\\
 &\le C\int_0^\infty e^{-c(x+y)/\sqrt2}\,dx=o(1).
\end{align*}
Since $\partial_x n=-\sin\theta$, the change of variable from $x$ to
$n$ gives
\begin{equation*}
 \int_0^\infty (P+u_x^2)\,dx
 =\lim_{t\to\infty}\sin\theta
    \int_{-\infty}^{t\cos\theta-r}H'(n)^2\,dn
 =\sigma\sin\theta .
\end{equation*}
For the second integral we let $x\to+\infty$ and use
$\partial_y n=\cos\theta$. Thus
\begin{equation*}
 \int_0^\infty (P+u_y^2)\,dy
 =\lim_{t\to\infty}\cos\theta\int_{-t\sin\theta-r}^\infty H'(n)^2\,dn
 =\sigma\cos\theta .
\end{equation*}
The inequalities in \eqref{ham} now follow from $P>0$.

Interior estimates imply $\|D^2u\|_\infty\le C(W)$. Since $u_x(0,y)=0$,
we deduce from \eqref{ham} that for $x>0$,
\begin{align*}
 |u_x(x,y)|^3&=\left|3\int_0^x u_x(s,y)^2u_{xx}(s,y)\,ds\right|\\
 &\le 3\|u_{xx}\|_\infty\int_0^\infty u_x(s,y)^2\,ds
 \le 3\|u_{xx}\|_\infty\,\sigma\sin\theta .
\end{align*}
On the axes the normal derivatives vanish. Using the limits of $u$
along the axes, we complete the squares in \eqref{ham} and obtain
\begin{align*}
 \sigma\sin\theta-\int_{-1}^a\sqrt{2W(s)}\,ds
 &=\int_0^\infty\left(W(u)+\tfrac12u_x^2+\sqrt{2W(u)}\,u_x\right)(x,0)\,dx\\
 &=\tfrac12\int_0^\infty\left(u_x+\sqrt{2W(u)}\right)^2(x,0)\,dx\ge0,\\
 \sigma\cos\theta-\int_a^1\sqrt{2W(s)}\,ds
 &=\int_0^\infty\left(W(u)+\tfrac12u_y^2-\sqrt{2W(u)}\,u_y\right)(0,y)\,dy\\
 &=\tfrac12\int_0^\infty\left(u_y-\sqrt{2W(u)}\right)^2(0,y)\,dy\ge0 .
\end{align*}
\end{proof}

We now combine the estimate for even Jacobi fields with the expansions
at the ends and the bounds on the center value.

\begin{proposition}\label{center}
The map $u\mapsto a=u(0,0)$ is a smooth diffeomorphism from the
normalized family onto $(-1,1)$. Its inverse $a\mapsto u_a$ satisfies
\begin{align*}
 u_{-a}(x,y)&=-u_a(y,x),\qquad
 \theta(-a)=\pi/2-\theta(a),\qquad \theta'(-a)=\theta'(a),\\
 \lim_{a\downarrow-1}\theta(a)&=0,\qquad
 \lim_{a\uparrow1}\theta(a)=\pi/2 .
\end{align*}
The solution $u_0$ is the saddle. At every $a$,
$\partial_a u_a(0,0)=1$ and
\begin{align*}
 \ker_{L^\infty}L_{u_a}
 &=\operatorname{span}\{\partial_xu_a,\partial_yu_a\}
     \oplus\ker_{L^\infty,\mathrm{ev}}L_{u_a},\\
 \ker_{L^\infty,\mathrm{ev}}L_{u_a}
 &=\begin{cases}
 \{0\} & \theta'(a)\ne0,\\
 \operatorname{span}\{\partial_a u_a\} & \theta'(a)=0 .
 \end{cases}
\end{align*}
If $\theta'(a)=0$, then $r'(a)\ne0$ and $\partial_a u_a\notin L^2$.
The full index equals $\ind(u_a)=\ind(u_{-a})$.
\end{proposition}

\begin{proof}
\emph{The center as a local coordinate.}
Since $(\dot r,\dot\theta)\ne(0,0)$, we may orient the tangent at the
given solution so that $-\dot r-\ell\dot\theta>0$ for large $\ell$.
By Lemma~\ref{ends}, $\dot u\ge-Ce^{-c|z|}$ for $|z|$ large.
On the line $n=0$ we have
\begin{equation*}
 \dot u=-(\dot r+\ell\dot\theta)H'(0)+O(e^{-c\ell}).
\end{equation*}
Thus $\dot u$ is a nonzero even Jacobi field bounded below. By
Lemma~\ref{oneside}, $\dot a=\dot u(0,0)\ne0$, so $a$ is a
local coordinate and $\partial_a u=\dot u/\dot a$.

\smallskip
\noindent\emph{Bounded fields and parity.}
If $\psi$ is a bounded even Jacobi field, then
$\psi(0,0)\dot u-\dot a\psi$ is an even Jacobi field vanishing at the
origin. Since $\dot u$ is bounded below, this field or its negative is
bounded below as well. By Lemma~\ref{oneside} and \eqref{exp},
\begin{equation*}
 \psi=\frac{\psi(0,0)}{\dot a}\dot u,\qquad
 \dot u\in L^\infty\ \Longleftrightarrow\
 \dot\theta=0\ \Longleftrightarrow\ \theta'(a)=0 .
\end{equation*}
If $\dot\theta=0$, then $\dot r\ne0$. Since $H'$ is positive on
$[-1,1]$, \eqref{exp} implies for sufficiently large $R$ that
\begin{equation*}
 \int_{\R^2}\dot u^2\,dz\ge\int_R^\infty\int_{-1}^1\dot u^2\,dn\,d\ell
 \ge\frac{\dot r^2}{4}\int_R^\infty\int_{-1}^1 H'(n)^2\,dn\,d\ell=\infty .
\end{equation*}

For a bounded Jacobi field $\zeta$ odd in $x$, the trace on $x=0$
vanishes. We test the equation on $x>0$ with $\eta_R^2\zeta$ and
apply Lemma~\ref{truncation}. For each $K\Subset\{x>0\}$,
\begin{equation*}
 \int_K u_x^2|\nabla(\zeta/u_x)|^2\,dz
 \le\int_{x>0}\zeta^2|\nabla\eta_R|^2\,dz
 \le\frac{\pi}{\log R}\|\zeta\|_\infty^2\longrightarrow0 .
\end{equation*}
The quotient is constant, so unique continuation implies that $\zeta$
is a multiple of $u_x$. Likewise a bounded Jacobi field odd in $y$
is a multiple of $u_y$. Since $L_u$ commutes with both reflections,
we can decompose any bounded Jacobi field into its part odd in $x$,
its part even in $x$ and odd in $y$, and its even part. This proves
the asserted decomposition of the bounded kernel.

For a compactly supported test $\zeta$ let $\zeta_{\rm ev}$ be its
average under the two reflections and their compositions. The three
parts above are orthogonal for $Q_u$. Each of the first two has
nonnegative quadratic form by Lemma~\ref{truncation}, since it
vanishes on the corresponding axis. Thus $Q_u(\zeta_{\rm ev})\le Q_u(\zeta)$.
The projection onto even tests is injective on every negative subspace
and maps it onto a negative subspace. Hence the Morse index equals
$\ind(u)$.

\smallskip
\noindent\emph{Range and reflection.}
Since $W>0$ on $(-1,1)$, Lemma~\ref{hamlemma} gives
\begin{align*}
 0<\int_{-1}^a\sqrt{2W(s)}\,ds&\le\sigma\sin\theta
 \xrightarrow[\theta\to0]{}0
 \quad\Longrightarrow\quad a\to-1,\\
 0<\int_a^1\sqrt{2W(s)}\,ds&\le\sigma\cos\theta
 \xrightarrow[\theta\to\pi/2]{}0
 \quad\Longrightarrow\quad a\to1.
\end{align*}

Since $a$ has nonzero differential everywhere, the connected curve of
normalized solutions is diffeomorphic to an interval. We orient it so
that $\dot a>0$. Surjectivity of $\theta$ and the two limits above
imply $\inf a=-1$ and $\sup a=1$. Thus evaluation at the origin is a
diffeomorphism onto $(-1,1)$.
Conversely, since $H'=\sqrt{2W(H)}$,
\begin{align*}
 \liminf_{a\downarrow-1}\sigma\cos\theta(a)
 &\ge\int_{-1}^1\sqrt{2W(s)}\,ds=\sigma,\\
 \liminf_{a\uparrow1}\sigma\sin\theta(a)
 &\ge\int_{-1}^1\sqrt{2W(s)}\,ds=\sigma,\\
 \lim_{a\downarrow-1}\theta(a)&=0,\qquad
 \lim_{a\uparrow1}\theta(a)=\pi/2 .
\end{align*}
Since $W$ is even, $(x,y)\mapsto-u_a(y,x)$ is a solution. Its
derivatives have the signs in \eqref{norm}, and its center value is
$-a$. Uniqueness at each center value therefore implies
\begin{equation*}
 u_{-a}(x,y)=-u_a(y,x),\qquad \theta(-a)=\pi/2-\theta(a).
\end{equation*}
In particular, $\theta(0)=\pi/4$ and $u_0$ vanishes on both diagonals.
By \eqref{norm}, $(y^2-x^2)u_0(x,y)>0$ when $|x|\ne|y|$, so $u_0$
is the saddle. Differentiating the reflection law for the angle and
interchanging variables in the quadratic form, we obtain
\begin{align*}
 -\theta'(-a)&=-\theta'(a),\\
 Q_{u_{-a}}(\zeta)&=Q_{u_a}\big(\zeta(y,x)\big)
 \quad\Longrightarrow\quad \ind(u_{-a})=\ind(u_a).
\end{align*}
\end{proof}

\begin{proposition}\label{analytic}
For polynomial $W$ the end data $\theta(a)$ and $r(a)$ are real
analytic on $(-1,1)$. The critical points of $\theta$ are isolated.
\end{proposition}

\begin{proof}
Evaluation at the origin is continuous on the weighted $W^{2,2}$
space of Lemma~\ref{chart}. Since $\Phi_{\beta,b}$ fixes a
neighborhood of the origin, prescribing the center value amounts to
adjoining the equation $u(0)+w(0)=a$. By Lemma~\ref{chart}, the
original differential is onto and its kernel is the tangent line.
On each nonzero tangent vector, Proposition~\ref{center} implies
$\dot w(0)=\dot u(0)=\dot a\ne0$. Thus the augmented differential is
an isomorphism. The analytic implicit function theorem implies that
$\theta(a)$ and $r(a)$ are real analytic. Since the limits of $\theta$
at $-1$ and $1$ differ by Proposition~\ref{center}, the identity
theorem implies that the zeros of $\theta'$ are isolated.
\end{proof}

\subsection{The index for almost parallel ends}

For fixed $W$, we study the limit as two adjacent ends become parallel.
An inequality on vertical lines will control both the even Morse index
and the derivative of the angle. We prove the inequality as
$\theta\to0$ and use reflection for $\theta\to\pi/2$.

\begin{proposition}\label{small}
For each fixed potential $W$ as in the Introduction, if $\theta$ or
$\pi/2-\theta$ is sufficiently small, then $\ind(u)=1$, $\theta'(a)>0$
and the bounded even kernel is trivial.
\end{proposition}

First we construct a negative direction that works at every angle.

\begin{lemma}\label{negative}
For every normalized solution and all sufficiently large $R$,
\begin{equation*}
 Q_u(\eta_R|\nabla u|)<0,\qquad \ind(u)\ge1 .
\end{equation*}
\end{lemma}

\begin{proof}
The even test $\eta_R|\nabla u|$ belongs to $H^1(\R^2)$ and has
compact support. Applying Lemma~\ref{truncation} to the Jacobi fields
$u_x$ and $u_y$ and adding the two identities, we obtain
\begin{align*}
 Q_u(\eta_Ru_x)+Q_u(\eta_Ru_y)
 &=\int_{\R^2}|\nabla u|^2|\nabla\eta_R|^2\,dz ,\\
 Q_u(\eta_R|\nabla u|)
 &=\int_{\R^2}|\nabla u|^2|\nabla\eta_R|^2\,dz\\
 &\quad-\int_{\R^2}\eta_R^2\big(|D^2u|^2-\big|\nabla|\nabla u|\big|^2\big)\,dz .
\end{align*}
Indeed, the second identity follows by expanding the squares in the
first. Away from the origin we have
\begin{equation*}
 |D^2u|^2-\big|\nabla|\nabla u|\big|^2
 =\frac{(u_xu_{xy}-u_yu_{xx})^2+(u_xu_{yy}-u_yu_{xy})^2}{u_x^2+u_y^2}.
\end{equation*}
At $(x,0)$ with $0<x<1$, Lemma~\ref{axes} gives
\begin{equation*}
 u_y=u_{xy}=0,\qquad u_x<0,\qquad
 |D^2u|^2-\big|\nabla|\nabla u|\big|^2=u_{yy}(x,0)^2>0 .
\end{equation*}
By continuity, the last integrand is strictly positive on an open
subset of $B_1$. Since $\eta_R=1$ there, Lemma~\ref{truncation}
implies that for some $c>0$ and all sufficiently large $R$,
\begin{align*}
 Q_u(\eta_R|\nabla u|)
 &\le\frac{2\pi}{\log R}\|\nabla u\|_\infty^2
 -\int_{B_1}\frac{(u_xu_{yy}-u_yu_{xy})^2}{u_x^2+u_y^2}\,dz\\
 &\le\frac{2\pi}{\log R}\|\nabla u\|_\infty^2-c<0 .
\end{align*}
\end{proof}

\medskip\noindent\emph{A criterion on vertical lines.}
Let $u=u_a$. In what follows, brackets and unmarked norms refer to
$L^2(0,\infty)$ in $y$. We first express $\theta'(a)$ as an integral
that is independent of $x$.

\begin{lemma}\label{vertint}
For $x\ge0$,
\begin{equation*}
 \langle u_x,\partial_a u_x\rangle-\langle u_{xx},\partial_a u\rangle
 =-\langle u_{xx}(0,\cdot),\partial_a u(0,\cdot)\rangle
 =\sigma\sin\theta\,\theta'(a).
\end{equation*}
\end{lemma}
\begin{proof}
Lemma~\ref{ends} justifies differentiation under the integral
and integration by parts. Since $L_u u_x=L_u\partial_a u=0$ and
both fields are even in $y$,
\begin{align*}
 &\frac{\mathrm d}{\mathrm dx}\int_0^\infty
 (u_x\partial_a u_x-u_{xx}\partial_a u)\,dy\\
 &\quad=\int_0^\infty(u_x\partial_a u_{xx}-u_{xxx}\partial_a u)\,dy\\
 &\quad=\int_0^\infty (u_{xyy}\partial_a u-u_x\partial_a u_{yy})\,dy
 =[u_{xy}\partial_a u-u_x\partial_a u_y]_{y=0}^{y=\infty}=0 .
\end{align*}
At $x=0$ we have $u_x=0$. To evaluate the integral as $x\to\infty$,
we use Lemma~\ref{ends}. We find
\begin{align*}
 \partial_a u_x&=-\theta'(a)\cos\theta\,H'(n)
 +\sin\theta\,(r'(a)+\ell\theta'(a))H''(n)+O(e^{-c|z|}),\\
 u_x\partial_a u_x-u_{xx}\partial_a u
 &=\sin\theta\cos\theta\,\theta'(a)(H'(n))^2+O(e^{-c|z|}).
\end{align*}
Since $\partial_y n=\cos\theta$, it follows that
\begin{align*}
 &\int_0^\infty(u_x\partial_a u_x-u_{xx}\partial_a u)\,dy\\
 &\quad=\sin\theta\,\theta'(a)\int_{-x\sin\theta-r}^\infty(H'(n))^2\,dn
 +O(e^{-c'x})\\
 &\quad\longrightarrow\sigma\sin\theta\,\theta'(a).
\end{align*}
\end{proof}

We shall project both the tangent vector and the test functions onto
the orthogonal complement of $u_x$ on each vertical line. The same
inequality controls the terms arising from both projections.

\begin{lemma}\label{slice}
Suppose that for each $x>0$ and every nonzero $\zeta\in H^1(0,\infty)$
with $\langle u_x,\zeta\rangle=0$,
\begin{equation}\label{slicebd}
 \int_0^\infty\big(\zeta_y^2+W''(u)\zeta^2\big)\,dy
 >3\frac{\langle u_{xx},\zeta\rangle^2}{\|u_x\|^2} .
\end{equation}
Then $\theta'(a)\ne0$, $\ker_{L^\infty,\mathrm{ev}}L_u=\{0\}$ and
$\ind(u)=1$.
\end{lemma}

\begin{proof}
\emph{The angle derivative.}
Suppose $\theta'(a)=0$. By Proposition~\ref{center} and
Lemma~\ref{ends}, $\partial_a u$ is a bounded even Jacobi field
with $\partial_a u(0,0)=1$ and
\begin{equation*}
 \partial_a u=-r'(a)H'(n)+O(e^{-c|z|})
 \qquad\text{in the first quadrant}.
\end{equation*}
For $x>0$ let $v$ be its orthogonal projection onto $u_x^\perp$,
\begin{equation*}
 v=\partial_a u-\frac{\langle\partial_a u,u_x\rangle}{\|u_x\|^2}u_x,
 \qquad \langle v,u_x\rangle=0 .
\end{equation*}
The estimates of Lemma~\ref{ends} imply smooth dependence of
the slices on $x$ in $L^2$. To extend the projection to $x=0$, we use
\begin{equation*}
 \frac{u_x(x,y)}x=\int_0^1u_{xx}(tx,y)\,dt
 \longrightarrow u_{xx}(0,y)<0\qquad\text{as }x\downarrow0 .
\end{equation*}
The quotient $u_x/x$ extends smoothly and evenly across $x=0$.
Replacing $u_x$ by this quotient in the projection leaves $v$ unchanged
for $x>0$. Thus $v_x(0,y)=0$. Since $\theta'(a)=0$,
Lemma~\ref{vertint} implies that $\partial_a u(0,\cdot)$ is
orthogonal to $u_{xx}(0,\cdot)$, so $v(0,y)=\partial_a u(0,y)$.
The expansion at infinity also implies the uniform bound
\begin{align*}
 \|v\|^2
 &=\|\partial_a u\|^2-\frac{\langle\partial_a u,u_x\rangle^2}{\|u_x\|^2}\\
 &\le C(u)+\frac{2 r'(a)^2}{\cos\theta}\int_{-x\sin\theta-r}^\infty H'(n)^2\,dn
 \le C(u)+\frac{2r'(a)^2\sigma}{\cos\theta}.
\end{align*}

Differentiating the orthogonality relation and the projection
coefficient, we use Lemma~\ref{vertint} with $\theta'(a)=0$
to obtain
\begin{align*}
 \langle u_x,v_x\rangle&=-\langle u_{xx},v\rangle,\\
 \partial_x\left(\frac{\langle\partial_a u,u_x\rangle}{\|u_x\|^2}\right)
 &=\frac{2\langle\partial_a u,u_{xx}\rangle}{\|u_x\|^2}
 -\frac{2\langle\partial_a u,u_x\rangle\langle u_x,u_{xx}\rangle}{\|u_x\|^4}
 =2\frac{\langle u_{xx},v\rangle}{\|u_x\|^2}.
\end{align*}
The product rule, $L_u u_x=0$ and $\langle u_x,v\rangle=0$ imply
\begin{align*}
 L_uv&=2u_{xx}\partial_x\left(\frac{\langle\partial_a u,u_x\rangle}{\|u_x\|^2}\right)
   +u_x\partial_{xx}\left(\frac{\langle\partial_a u,u_x\rangle}{\|u_x\|^2}\right),\\
 \langle L_uv,v\rangle
 &=4\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2},\qquad
 [vv_y]_{y=0}^{y=\infty}=0 .
\end{align*}
Integrating by parts in $y$, we deduce that
\begin{equation*}
 \begin{aligned}
 \frac12\frac{\mathrm d^2}{\mathrm dx^2}\|v\|^2
 &=\|v_x\|^2+\langle v_{xx},v\rangle\\
 &=\|v_x\|^2+\langle -v_{yy}+W''(u)v,v\rangle-\langle L_uv,v\rangle\\
 &=\|v_x\|^2+\int_0^\infty(v_y^2+W''(u)v^2)\,dy
       -4\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2} .
 \end{aligned}
\end{equation*}
By the Schwarz inequality and \eqref{slicebd},
\begin{align*}
 \|v_x\|^2&\ge\frac{\langle u_x,v_x\rangle^2}{\|u_x\|^2}
             =\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2},\\
 \tfrac12\partial_{xx}\|v\|^2
 &\ge\int_0^\infty(v_y^2+W''(u)v^2)\,dy
        -3\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2}
 \ge0
\end{align*}
with strict inequality in the last step if $v(x,\cdot)\ne0$.
Since $\|v\|^2$ is bounded and convex and $v_x(0,\cdot)=0$, for
$0<x<t$ we have
\begin{equation*}
 0=\partial_x\|v\|^2\big|_{x=0}
 \le\partial_x\|v(x,\cdot)\|^2
 \le\frac{\|v(t,\cdot)\|^2-\|v(x,\cdot)\|^2}{t-x}
 \xrightarrow[t\to\infty]{}0 .
\end{equation*}
It follows that $\|v\|^2$ is constant. The strict inequality wherever
$v(x,\cdot)\ne0$ then implies $v\equiv0$, contrary to
$v(0,0)=\partial_a u(0,0)=1$. Thus $\theta'(a)\ne0$, and
Proposition~\ref{center} excludes nonzero bounded even Jacobi
fields.

\smallskip
\noindent\emph{The upper bound for the index.}
We now impose one linear condition on a smooth, even, compactly
supported test $\zeta$ and project it as before:
\begin{equation*}
 \langle\zeta(0,\cdot),u_{xx}(0,\cdot)\rangle=0,\qquad
 v=\zeta-\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2}u_x\quad\text{for }x>0 .
\end{equation*}
This condition ensures that the coefficient of $u_x$ vanishes as
$x\downarrow0$. Indeed, by evenness and Lemma~\ref{ends},
\begin{align*}
 \langle\zeta,u_x\rangle
 &=x\langle\zeta(0,\cdot),u_{xx}(0,\cdot)\rangle+O(x^3)=O(x^3),\\
 \|u_x\|^2&=x^2\|u_{xx}(0,\cdot)\|^2+O(x^4),\\
 \frac{\zeta-v}{u_x}
 &=\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2}=O(x),\qquad
 \partial_x\left(\frac{\zeta-v}{u_x}\right)=O(1),\qquad
 \partial_y\left(\frac{\zeta-v}{u_x}\right)=0 .
\end{align*}
We test $L_u u_x=0$ with $(\zeta^2-v^2)/u_x$. The preceding bounds
at $x=0$, the identity $u_{xy}(x,0)=0$ and the decay at infinity
eliminate the boundary terms:
\begin{align*}
 &\int_{x,y>0}\left(\nabla u_x\cdot\nabla\frac{\zeta^2-v^2}{u_x}
                         +W''(u)(\zeta^2-v^2)\right)\,dx\,dy\\
 &\quad=\left[\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2}
          \langle\zeta+v,u_{xx}\rangle\right]_{x=0}^{x=\infty}
 +\int_0^\infty\left[\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2}
                    (\zeta+v)u_{xy}\right]_{y=0}^{y=\infty}\,dx=0 .
\end{align*}
We expand the squares and use the orthogonality of $v$ to $u_x$:
\begin{align*}
 &|\nabla\zeta|^2-|\nabla v|^2
      -\nabla u_x\cdot\nabla\frac{\zeta^2-v^2}{u_x}\\
 &\quad=u_x^2\left(\partial_x\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2}\right)^2
 +2(u_xv_x-u_{xx}v)\,\partial_x\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2},\\
 &\langle u_x,v_x\rangle-\langle u_{xx},v\rangle
 =\partial_x\langle u_x,v\rangle-2\langle u_{xx},v\rangle
 =-2\langle u_{xx},v\rangle .
\end{align*}
Integrating over the first quadrant and completing the square, we obtain
\begin{align*}
 \tfrac14Q_u(\zeta)
 &=\int_0^\infty\left(\|u_x\|\partial_x\frac{\langle\zeta,u_x\rangle}{\|u_x\|^2}
                 -2\frac{\langle u_{xx},v\rangle}{\|u_x\|}\right)^2\,dx\\
 &\quad+\int_0^\infty\left(\|v_x\|^2
                      -4\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2}\right)\,dx
 +\int_{x,y>0}\big(v_y^2+W''(u)v^2\big)\,dx\,dy ,\\
 \|v_x\|^2&\ge\frac{\langle u_x,v_x\rangle^2}{\|u_x\|^2}
           =\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2}.
\end{align*}
Discarding the square and applying \eqref{slicebd} wherever
$v(x,\cdot)\ne0$, we conclude that
\begin{equation*}
 \tfrac14 Q_u(\zeta)\ge\int_0^\infty
 \left(\int_0^\infty(v_y^2+W''(u)v^2)\,dy
 -3\frac{\langle u_{xx},v\rangle^2}{\|u_x\|^2}\right)\,dx\ge0 .
\end{equation*}
Since $u_{xx}(0,y)<0$ by Lemma~\ref{axes}, the condition
$\langle\zeta(0,\cdot),u_{xx}(0,\cdot)\rangle=0$ has codimension one.
Thus $\ind(u)\le1$, and Lemma~\ref{negative} proves equality.
\end{proof}

\medskip\noindent\emph{Convergence near the upper nodal curve.}
To verify \eqref{slicebd} we first show that, after translation
to any point of this curve, $u$ approaches the same heteroclinic as
$\theta\to0$.

\begin{lemma}\label{flatlemma}
For sufficiently small $\theta$, the nodal set in $y>0$ is the
graph of an even function $\gamma$.
As $\theta\to0$,
\begin{equation*}
 \inf_x\gamma(x)=\gamma(0)\longrightarrow\infty,\qquad
 \|\gamma'\|_\infty\longrightarrow0 .
\end{equation*}
For each fixed $M>0$, with $z=(z_1,z_2)$, we have
\begin{equation}\label{flat}
 \sup_{x\in\R}
 \|u(x+z_1,\gamma(x)+z_2)-H(z_2)\|_{C^2_z(B_M)}
 \longrightarrow0 .
\end{equation}
Moreover, there is an $M_0$ independent of $\theta$ such that
\begin{equation}\label{far}
 W''(u(x,y))\ge1\qquad\text{if}\quad
 \big||y|-\gamma(x)\big|\ge M_0 .
\end{equation}
\end{lemma}

\begin{proof}
As $\theta\to0$, Lemma~\ref{hamlemma} and Proposition~\ref{center}
imply $a\to-1$ and $\|u_x\|_\infty\to0$. For small $\theta$,
$u(x,0)\le a<0$. Since $u_y>0$ in $y>0$ and $u(x,+\infty)=1$,
each vertical line meets the upper nodal set at a unique point
$(x,\gamma(x))$. This defines a smooth even function with
\begin{equation*}
 \gamma'(x)=-\frac{u_x(x,\gamma(x))}{u_y(x,\gamma(x))}>0
 \qquad\text{for }x>0 .
\end{equation*}
By interior estimates, every sequence with $\theta\to0$ has a subsequence
converging in $C^2$ on compact subsets of $\R^2$. Its limit attains
the minimum $-1$ at the origin and hence equals $-1$ by the strong
maximum principle. Thus $u\to-1$ in $C^2_{\rm loc}(\R^2)$ and
$\inf_x\gamma(x)=\gamma(0)\to\infty$.

Along any such sequence, choose arbitrary points $(x,\gamma(x))$ and
translate them to the origin. After passing to a subsequence, the
translated functions converge in $C^2$ on compact subsets of $\R^2$.
Since $\|u_x\|_\infty\to0$ and $\inf\gamma\to\infty$, the limit depends
only on $z_2$ and is nondecreasing. Denote it by $U$. We have
$U(0)=0$ and $U''=W'(U)$. If $U$ is nonconstant, uniqueness for this
ordinary differential equation implies $U'(0)>0$. Moreover, $U'$ is
integrable and $U''$ is bounded, so $U'(\pm\infty)=0$. The limits
of $U''$ exist and must vanish, hence $W'(U(\pm\infty))=0$. Since
$U(-\infty)<0<U(+\infty)$, we obtain $U(\pm\infty)=\pm1$.
The first integral $\tfrac12(U')^2-W(U)=0$ now implies $U=H$.

It remains to exclude $U\equiv0$. Fix $0\ne\zeta\in C^\infty_c(\R^2)$.
For each fixed $R$, the function $\zeta(z/R)$ in translated coordinates
has support in the original upper half plane once $\theta$ is small,
since $\gamma(x)\ge\gamma(0)\to\infty$. By Lemma~\ref{truncation},
a zero limit would imply
\begin{align*}
 0&\le\int_{\R^2}\left(\frac1{R^2}|\nabla\zeta(z/R)|^2
 +W''(u(x+z_1,\gamma(x)+z_2))\,\zeta(z/R)^2\right)\,dz\\
 &\longrightarrow\int_{\R^2}|\nabla\zeta|^2\,dz
       +R^2W''(0)\int_{\R^2}\zeta^2\,dz .
\end{align*}
This is negative for large $R$ since $W''(0)<0$. Hence every such
limit is $H$, which proves the uniform convergence in \eqref{flat}.
In particular,
\begin{equation*}
 \|\gamma'\|_\infty
 =\sup_x\frac{|u_x(x,\gamma(x))|}{u_y(x,\gamma(x))}
 \le \frac{2\|u_x\|_\infty}{H'(0)}\longrightarrow0 .
\end{equation*}
We choose $M_0$ so large that $W''(s)\ge1$ for
$H(M_0-1)\le|s|\le1$. By \eqref{flat}, evenness and monotonicity in
the upper half plane,
\begin{align*}
 |y|\ge\gamma(x)+M_0&\quad\Longrightarrow\quad
 u(x,y)\ge H(M_0)+o(1)\ge H(M_0-1),\\
 |y|\le\gamma(x)-M_0&\quad\Longrightarrow\quad
 u(x,y)\le-H(M_0)+o(1)\le-H(M_0-1).
\end{align*}
This proves \eqref{far}.
\end{proof}

\medskip\noindent\emph{Normalization of the horizontal derivative.}
The quotient $-u_x/x$ is positive even on the axis $x=0$ after
continuous extension. Regarding $x$ as the radius in $\R^3$ will
allow us to apply the following result to its translates.

\begin{lemma}\label{liou}
Every positive solution of
\begin{equation*}
 (-\Delta_X-\partial_t^2+W''(H(t)))B=0\quad\text{in }\R^3\times\R
\end{equation*}
is a constant multiple of $H'(t)$.
\end{lemma}
\begin{proof}
By Harnack's inequality and interior estimates, the positive solutions
with $B(0,0)=1$ form a compact convex subset of $C^2_{\rm loc}(\R^4)$.
Let $B$ be an extreme point. For fixed $Z\in\R^3$, the boundedness of
$W''(H)$ and Harnack's inequality imply $0<B(X+Z,t)\le C(Z)B(X,t)$.
For $0<\varepsilon<C(Z)^{-1}$ we can therefore express $B$ as a
convex combination of two normalized positive solutions:
\begin{align*}
 B(X,t)&=(1-\varepsilon B(Z,0))
 \frac{B(X,t)-\varepsilon B(X+Z,t)}{1-\varepsilon B(Z,0)}
 +\varepsilon B(Z,0)\frac{B(X+Z,t)}{B(Z,0)} .
\end{align*}
By extremality, the second quotient equals $B$. The logarithm of
$B(\cdot,0)$ is then additive and continuous. Consequently,
\begin{align*}
 B(X+Z,t)&=B(Z,0)B(X,t),\\
 \log B(X+Z,0)&=\log B(X,0)+\log B(Z,0),\\
 B(X,t)&=e^{\nabla_X\log B(0,0)\cdot X}B(0,t),\\
 -\partial_t^2 B(0,t)+W''(H(t))B(0,t)&=|\nabla_X\log B(0,0)|^2B(0,t).
\end{align*}
We choose a cutoff $\eta$ equal to one on $[-R,R]$, supported in
$[-2R,2R]$, with $|\eta'|\le C/R$. Testing the last equation with
$(\eta H')^2/B(0,t)$ and using the equation for $H'$, we obtain
\begin{align*}
 &|\nabla_X\log B(0,0)|^2\int_\R(\eta H')^2\,dt
   +\int_\R B(0,t)^2\left|\partial_t\frac{\eta H'}{B(0,t)}\right|^2\,dt\\
 &\quad=\int_\R\big(|(\eta H')'|^2+W''(H)(\eta H')^2\big)\,dt
  =\int_\R|\eta'|^2(H')^2\,dt\le C\sigma/R^2 .
\end{align*}
For fixed $M>0$, we restrict the second integral to $[-M,M]$ and
let $R\to\infty$. Since both terms are nonnegative,
\begin{align*}
 |\nabla_X\log B(0,0)|^2\sigma+\int_{-M}^M B(0,t)^2
 \left|\partial_t\frac{H'(t)}{B(0,t)}\right|^2\,dt&=0,\\
 \nabla_X\log B(0,0)=0,\qquad B(X,t)=B(0,t)&=\frac{H'(t)}{H'(0)} .
\end{align*}
Thus the compact convex set has only one extreme point, and the theorem
of Krein and Milman implies that the set is a singleton.
\end{proof}

At $x=0$ we interpret $-u_x/\|u_x\|$ as $-u_{xx}/\|u_{xx}\|$.
In the first norm below we extend the translated function by zero
for $t<-\gamma(x)$. In the second we differentiate at fixed $y$.

\begin{lemma}\label{horiz}
As $\theta\to0$,
\begin{equation}\label{kconv}
 \sup_{x\ge0}
 \left(\left\|\frac{-u_x(x,\gamma(x)+\cdot)}{\|u_x(x,\cdot)\|}
           -\frac{H'}{\sqrt\sigma}\right\|_{L^2(\R)}
             +\left\|\partial_x\frac{u_x}{\|u_x\|}\right\|\right)
 \longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
For $X\in\R^3$ let $x=|X|$. By Lemma~\ref{axes} and the formula
for the radial Laplacian,
\begin{align*}
 0<-\frac{u_x(x,y)}{x}
 &=-\int_0^1u_{xx}(tx,y)\,dt\le\|u_{xx}\|_\infty,\qquad
 \left.(-u_x/x)\right|_{x=0}=-u_{xx}(0,y)>0,\\
 \Delta_X\left(-\frac{u_x}x\right)
 &=-\frac{1}{x^2}\partial_x\left(x^2\partial_x\frac{u_x}x\right)
 =-\frac{1}{x^2}\partial_x(xu_{xx}-u_x)=-\frac{u_{xxx}}{x}.
\end{align*}
Since $u_x$ is odd in $x$, the quotient extends smoothly across $X=0$.
The equation $L_u u_x=0$ thus implies on $\R^3\times\R$ that
\begin{equation}\label{lift}
 (-\Delta_X-\partial_y^2+W''(u))\left(-\frac{u_x}x\right)
 =\frac{u_{xxx}+u_{xyy}-W''(u)u_x}{x}=0 .
\end{equation}
For $x=|X|$ and bounded $(Z,t)$, by Lemma~\ref{flatlemma},
\begin{align*}
 \big||X+Z|-x\big|&\le|Z|,\\
 W''(u(|X+Z|,\gamma(x)+t))&\longrightarrow W''(H(t))
 \qquad\text{uniformly in }X .
\end{align*}
Translate $(X,\gamma(x))$ to the origin and divide $-u_x/x$ by its
value there. For any sequence of such points with $\theta\to0$,
Harnack's inequality and interior estimates for \eqref{lift} imply
convergence along a subsequence in $C^1$ on compact subsets of $\R^4$.
The limit is a positive solution of the equation in Lemma~\ref{liou}
and equals one at the origin. Its uniqueness implies, uniformly in $X$,
\begin{equation}\label{bconv}
 \frac{u_x(|X+Z|,\gamma(x)+t)}{|X+Z|}
 \bigg/\frac{u_x(x,\gamma(x))}{x}
 \longrightarrow\frac{H'(t)}{H'(0)}
 \quad\text{in } C^1_{\rm loc}(Z,t).
\end{equation}
We take $X=(x,0,0)$ and evaluate the derivatives in \eqref{bconv}
at $(Z,t)=(0,0)$. Since $\|\gamma'\|_\infty\to0$, uniformly in $x$,
\begin{align*}
 \frac{\mathrm d}{\mathrm dx}\log\left(-\frac{u_x(x,\gamma(x))}{x}\right)
 &=\left.\frac{\partial_x(u_x/x)+\gamma'(x)\partial_y(u_x/x)}
                    {u_x/x}\right|_{y=\gamma(x)}\\
 &=o(1)+\gamma'(x)\left(\frac{H''(0)}{H'(0)}+o(1)\right)=o(1).
\end{align*}

To pass from local convergence to convergence in $L^2$, we need
uniform decay away from the strips $\big||y|-\gamma(|X|)\big|\le M_0$.
Fix $z_0=(X_0,y_0)$ at distance $D>0$ from these strips and let
$x_0=|X_0|$. For small $\theta$, the absolute value of the preceding
logarithmic derivative is at most $1/8$. Integrating it and using
\eqref{bconv} and evenness, we find on the boundary of the strips
\begin{align*}
 -\frac{u_x(x,y)}x
 &\le C\frac{|u_x(x,\gamma(x))|}x\\
 &\le C\frac{|u_x(x_0,\gamma(x_0))|}{x_0}
   e^{|x-x_0|/8}
 \le C\frac{|u_x(x_0,\gamma(x_0))|}{x_0}e^{|X-X_0|/8}.
\end{align*}
For $z=(X,y)$ outside the strips, \eqref{far} implies
\begin{align*}
 &(-\Delta_X-\partial_y^2+W''(u))
    \sum_{j=1}^4\cosh((z_j-z_{0,j})/2)\\
 &\quad=\left(W''(u)-\tfrac14\right)
         \sum_{j=1}^4\cosh((z_j-z_{0,j})/2)
 \ge\tfrac34\sum_{j=1}^4\cosh((z_j-z_{0,j})/2).
\end{align*}
On the boundary $|z-z_0|\ge D$, whence
\begin{equation*}
 e^{-D/8}\sum_{j=1}^4\cosh((z_j-z_{0,j})/2)
 \ge\tfrac12 e^{|z-z_0|/4-D/8}\ge\tfrac12 e^{|X-X_0|/8}.
\end{equation*}
The sum of hyperbolic cosines tends to infinity as $|z|\to\infty$, whereas
$|u_x/x|\le\|u_{xx}\|_\infty$. We may therefore apply the maximum
principle outside the strips. Evaluating at $z_0$ and using the
Lipschitz bound for $\gamma$, we obtain
\begin{align*}
 -\frac{u_x(x,y)}x&\le 2C\frac{|u_x(x_0,\gamma(x_0))|}{x_0}e^{-D/8}
             \sum_{j=1}^4\cosh((z_j-z_{0,j})/2),\\
 -\frac{u_x(x_0,y_0)}{x_0}&\le8C\frac{|u_x(x_0,\gamma(x_0))|}{x_0}e^{-D/8},\\
 \big||y_0|-\gamma(x_0)\big|-M_0
 &\le \sqrt{1+\|\gamma'\|_\infty^2}\,D\le\sqrt2 D .
\end{align*}
Combining this estimate with \eqref{bconv} inside the strips, we
apply interior estimates to \eqref{lift}. The bound on the logarithmic
derivative allows us to replace $x_0$ by $x$ in the factor at the
nodal curve whenever $|x_0-x|\le1$. For $X=(x,0,0)$ and $y\ge0$,
\begin{align*}
 \left|\frac{u_x(x,y)}x\right|
 +\left|\nabla_{X,y}\frac{u_x(x,y)}x\right|
 &\le C\sup_{(X_0,y_0)\in B_1(X,y)}\frac{|u_x(x_0,y_0)|}{x_0}\\
 &\le C\frac{|u_x(x,\gamma(x))|}x e^{-c|y-\gamma(x)|}.
\end{align*}
By \eqref{bconv}, $\inf\gamma\to\infty$ and dominated convergence,
uniformly in $x>0$,
\begin{align*}
 \frac{\|u_x(x,\cdot)\|^2}{u_x(x,\gamma(x))^2}
 &=\int_{-\gamma(x)}^\infty\frac{u_x(x,\gamma(x)+t)^2}{u_x(x,\gamma(x))^2}\,dt
 \longrightarrow \frac{\sigma}{H'(0)^2},\\
 \frac{x^2\|\partial_x(u_x/x)\|^2}{u_x(x,\gamma(x))^2}
 &=\int_{-\gamma(x)}^\infty
 \frac{(u_{xx}-u_x/x)^2(x,\gamma(x)+t)}{u_x(x,\gamma(x))^2}\,dt
 \longrightarrow0 .
\end{align*}
Since $\partial_x\|u_x\|=\langle u_x,u_{xx}\rangle/\|u_x\|$,
\begin{align*}
 \left\|\partial_x\frac{u_x}{\|u_x\|}\right\|^2
 &=\frac{\|u_{xx}\|^2}{\|u_x\|^2}
  -\frac{\langle u_x,u_{xx}\rangle^2}{\|u_x\|^4}\\
 &=\frac{\|u_{xx}-u_x/x\|^2}{\|u_x\|^2}
  -\frac{\langle u_x,u_{xx}-u_x/x\rangle^2}{\|u_x\|^4}
 \le\frac{x^2\|\partial_x(u_x/x)\|^2}{\|u_x\|^2}\longrightarrow0 .
\end{align*}
The same exponential bound and \eqref{bconv} imply
\begin{equation*}
 \frac{-u_x(x,\gamma(x)+\cdot)}{|u_x(x,\gamma(x))|}
 \longrightarrow\frac{H'}{H'(0)}
 \quad\text{in }L^2(\R),\qquad\text{uniformly in }x>0 .
\end{equation*}
Together with the limit of $\|u_x\|/|u_x(x,\gamma(x))|$, this proves
\eqref{kconv} for $x>0$. The limits extend to $x=0$ since $u_x/x$
is smooth and even there
with nonzero $L^2$ norm.
\end{proof}

\medskip\noindent\emph{Coercivity on vertical lines.}
We transfer the lower bound for the linearization at $H$ on the
orthogonal complement of $H'$ to the corresponding spaces for $u$.

\begin{lemma}\label{coercive}
For some $0<\lambda\le1$ and all sufficiently small $\theta$,
uniformly for $x\ge0$ and $\zeta\in H^1(0,\infty)$,
\begin{equation}\label{gap}
 \int_0^\infty(\zeta_y^2+W''(u)\zeta^2)\,dy
 \ge\tfrac{\lambda}{2}\|\zeta\|^2
 \qquad\text{if }\left\langle\frac{-u_x}{\|u_x\|},\zeta\right\rangle=0 .
\end{equation}
At $x=0$ the condition is $\langle u_{xx}(0,\cdot),\zeta\rangle=0$.
In particular, the hypothesis of Lemma~\ref{slice} holds.
\end{lemma}

\begin{proof}
For $\zeta\in C^\infty_c(\R)$, integration by parts and the equation
for $H'$ imply
\begin{align*}
 \int_\R\big(|\zeta'|^2+W''(H)\zeta^2\big)\,dt
 &=\int_\R\left(|\zeta'|^2-H''\left(\frac{\zeta^2}{H'}\right)'\right)\,dt\\
 &=\int_\R (H')^2\left|\left(\frac\zeta{H'}\right)'\right|^2\,dt\ge0 .
\end{align*}
Since $|H''/H'|=|W'(H)|/\sqrt{2W(H)}$ is bounded, the identity extends
to $H^1(\R)$. Thus
\begin{equation*}
 -\zeta''+W''(H)\zeta=0,\quad\zeta\in L^2(\R)
 \quad\Longrightarrow\quad\zeta\in H^2(\R),\quad
 (\zeta/H')'=0,\quad\zeta\in\operatorname{span}\{H'\}.
\end{equation*}
For $\zeta_j\rightharpoonup0$ in $H^2(\R)$, compactness on bounded
intervals implies
\begin{align*}
 \limsup_{j\to\infty}\|(W''(H)-2)\zeta_j\|_{L^2(\R)}
 &\le\sup_{|t|>R}|W''(H(t))-2|\sup_j\|\zeta_j\|_{L^2(\R)}
 \xrightarrow[R\to\infty]{}0 .
\end{align*}
Thus multiplication by $W''(H)-2$ is compact from $H^2$ to $L^2$,
and the essential spectrum is $[2,\infty)$. Since the kernel is
spanned by $H'$, we can choose $0<\lambda\le1$ so that
\begin{equation*}
 \int_\R \big(|\zeta'|^2+W''(H)\zeta^2\big)\,dt
 \ge\lambda\int_\R\zeta^2\,dt\qquad\text{if }\int_\R\zeta H'\,dt=0 .
\end{equation*}
Suppose that \eqref{gap} fails along a sequence $u_j$ with angles
$\theta_j\to0$ and upper nodal curves $y=\gamma_j(x)$. Then we can
choose $x_j\ge0$ and $\zeta_j\in H^1(0,\infty)$ satisfying
\begin{align*}
 \|\zeta_j\|&=1,\qquad
 \left\langle\left.\frac{-\partial_xu_j}{\|\partial_xu_j\|}\right|_{x=x_j},
 \zeta_j\right\rangle=0,\\
 \|\partial_y\zeta_j\|^2
 &<\tfrac{\lambda}{2}-\int_0^\infty W''(u_j(x_j,y))\zeta_j^2\,dy
 \le\tfrac{\lambda}{2}+\|W''\|_{L^\infty([-1,1])}.
\end{align*}
After translating $y=\gamma_j(x_j)$ to zero, the domains exhaust
$\R$ by Lemma~\ref{flatlemma}. The uniform $H^1$ bound therefore
implies, along a subsequence,
\begin{equation*}
 \zeta_j(\gamma_j(x_j)+\cdot)\rightharpoonup\zeta_\infty
 \ \text{in }H^1_{\rm loc}(\R),\qquad
 \zeta_j(\gamma_j(x_j)+\cdot)\to\zeta_\infty
 \ \text{in }L^2_{\rm loc}(\R).
\end{equation*}
The zero extensions converge weakly in $L^2(\R)$. By Lemma~\ref{horiz},
\begin{align*}
 \|\zeta_\infty\|_{L^2(\R)}&\le1,\\
 \int_\R \zeta_\infty\frac{H'}{\sqrt\sigma}\,dt
 &=\lim_{j\to\infty}
 \left\langle\left.\frac{-\partial_xu_j}{\|\partial_xu_j\|}\right|_{x=x_j},
 \zeta_j\right\rangle=0 .
\end{align*}
By \eqref{far}, the negative part of $W''(u_j)-1$ on each translated
half line is supported in $[-M_0,M_0]$. Lemma~\ref{flatlemma} and
strong local $L^2$ convergence imply
\begin{align*}
 &\int_0^\infty(1-W''(u_j(x_j,y)))_+\,\zeta_j(y)^2\,dy\\
 &\quad=\int_{-M_0}^{M_0}\big(1-W''(u_j(x_j,\gamma_j(x_j)+t))\big)_+
              \zeta_j(\gamma_j(x_j)+t)^2\,dt\\
 &\quad\longrightarrow\int_\R(1-W''(H))_+\zeta_\infty^2\,dt .
\end{align*}
We keep the term $\|\zeta_j\|^2=1$ in the quadratic form and apply
lower semicontinuity on increasing intervals to the nonnegative terms.
The lower bound on the orthogonal complement of $H'$ then implies
\begin{align*}
 \tfrac{\lambda}{2}
 &\ge\liminf_{j\to\infty}
   \int_0^\infty\big(|\partial_y\zeta_j|^2+W''(u_j(x_j,y))\zeta_j^2\big)\,dy\\
 &\ge 1+\int_\R\big(|\zeta_\infty'|^2+(W''(H)-1)_+\zeta_\infty^2\big)\,dt
        -\int_\R(1-W''(H))_+\zeta_\infty^2\,dt\\
 &= 1+\int_\R\big(|\zeta_\infty'|^2+
               (W''(H)-1)\zeta_\infty^2\big)\,dt\\
 &\ge 1-(1-\lambda)\|\zeta_\infty\|_{L^2(\R)}^2\ge\lambda ,
\end{align*}
a contradiction. Finally, for $x>0$ and $\zeta\ne0$ orthogonal to
$u_x$, Lemma~\ref{horiz} implies for sufficiently small
$\theta$ that
\begin{align*}
 3\frac{\langle u_{xx},\zeta\rangle^2}{\|u_x\|^2}
 &=3\left\langle\partial_x\frac{u_x}{\|u_x\|},\zeta\right\rangle^2
 \le3\left\|\partial_x\frac{u_x}{\|u_x\|}\right\|^2\|\zeta\|^2
 <\tfrac{\lambda}{2}\|\zeta\|^2 .
\end{align*}
Together with \eqref{gap}, this proves \eqref{slicebd}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{small}]
By Lemmas~\ref{slice} and~\ref{coercive}, for all sufficiently
small $\theta$,
\begin{equation*}
 \ind(u)=1,\qquad \ker_{L^\infty,\mathrm{ev}}L_u=\{0\},\qquad
 \theta'(a)\ne0 .
\end{equation*}
By Proposition~\ref{center} and Lemma~\ref{hamlemma},
$\theta\to0$ if and only if $a\downarrow-1$. Thus $\theta'$ has
constant sign on some interval $(-1,-1+\varepsilon)$. As $\theta$
is positive there and tends to zero at $-1$, this sign is positive.
Reflection as in Proposition~\ref{center} proves the result
near $a=1$.
\end{proof}

\subsection{The exterior estimate and change of index}

To study changes of the Morse index, we first control Jacobi fields
outside a fixed disk. This estimate allows us to pass from Dirichlet
problems on expanding disks to bounded fields on the plane. We allow
the potential to vary, then specialize to a fixed potential to express
the change of index in terms of the angle.

Consider a family of normalized four-ended solutions parametrized
by an interval. At parameters $\lambda_0$ and $\lambda$, denote the
solutions by $u$ and $\tilde u$ and the potentials by $W$ and
$\widetilde W$, respectively. We assume that the asymptotic lines vary
continuously and that for each $\lambda_0$ and each finite $R$,
\begin{equation*}
 \|\widetilde W-W\|_{C^3([-1,1])}+
 \|\widetilde W''(\tilde u)-W''(u)\|_{L^\infty(B_R)}\longrightarrow0
 \qquad\text{as }\lambda\to\lambda_0 .
\end{equation*}
We also assume that the exponential estimates for the solutions inside
and outside the cones about the ends hold locally uniformly in the
parameter. For a fixed potential and the center parameter, these
hypotheses follow from Lemma~\ref{ends} and Proposition~\ref{center}.

\begin{lemma}\label{outside}
Locally uniformly in the parameter, for every sufficiently large $R_0$
there is a constant $C$ such that for $R>R_0$ every solution of
\begin{equation*}
 L_u v=0\quad\text{in }B_R\setminus\overline B_{R_0},\qquad
 v=0\quad\text{on }\partial B_R ,
\end{equation*}
satisfies
\begin{equation*}
 \|v\|_{L^\infty(B_R\setminus B_{R_0})}
 \le C\|v\|_{L^\infty(\partial B_{R_0})}.
\end{equation*}
For each parameter there exists a bounded smooth function $\Psi>0$
with $L_u\Psi\ge0$ outside $B_{R_0}$. For every compactly supported
test $v$ with support in $\R^2\setminus B_{R_0}$,
\begin{equation*}
 Q_u(v)\ge\int_{\R^2}\Psi^2|\nabla(v/\Psi)|^2\,dz .
\end{equation*}
The Morse index is finite.
\end{lemma}

\begin{proof}
We adapt the supersolution in \cite[Proposition 3.1]{KLP} to obtain
bounds uniform in the outer radius and locally uniform in the parameter.
Let $0\le\chi_1\le1$ be an angular cutoff supported in the first cone
and equal to one in a smaller cone about the end. For positive constants
$\gamma,\kappa$ to be chosen, we set in the first quadrant
\begin{equation*}
 \Psi=\gamma e^{-\kappa|z|}+\chi_1(1-e^{-\kappa\ell})H'(n)
\end{equation*}
and extend $\Psi$ evenly across both axes. Since
$|\nabla n|=|\nabla\ell|=1$ and $\nabla n\cdot\nabla\ell=0$,
the equation for $H'$ implies
\begin{align*}
 \Delta\big((1-e^{-\kappa\ell})H'(n)\big)
 &=-\kappa^2e^{-\kappa\ell}H'(n)
   +(1-e^{-\kappa\ell})H'''(n),\\
 H'''(n)&=W''(H(n))H'(n),\\
 L_u\big((1-e^{-\kappa\ell})H'(n)\big)
 &=\kappa^2 e^{-\kappa\ell}H'(n)\\
 &\quad+(1-e^{-\kappa\ell})
   \big(W''(u)-W''(H(n))\big)H'(n).
\end{align*}
On $\operatorname{supp}\chi_1$, by the end estimates,
\begin{equation*}
 |W''(u)-W''(H(n))|
 \le \|W'''\|_{L^\infty([-1,1])}|u-H(n)|
 \le Ce^{-c|z|}.
\end{equation*}
We also need uniform decay of $H'$ and $H''$. Since $W''(1)=2$,
Taylor's formula at the well implies, locally uniformly in the
parameter and for large $t>0$,
\begin{align*}
 W(H(t))&=(1-H(t))^2+O((1-H(t))^3),\\
 H'(t)&=\sqrt{2W(H(t))}=(\sqrt2+O(1-H(t)))(1-H(t)),\\
 (\log(1-H(t)))'&=-\frac{H'(t)}{1-H(t)}\le-c,\qquad
 |H''(t)|=|W'(H(t))|\le C(1-H(t)),\\
 H'(\pm t)+|H''(\pm t)|&\le Ce^{-ct}.
\end{align*}
On $\operatorname{supp}\nabla\chi_1\cup\operatorname{supp}\Delta\chi_1$
we have $|n|\ge c_1|z|$ for $|z|$ large, whence
\begin{align*}
 &L_u\big(\chi_1(1-e^{-\kappa\ell})H'(n)\big)
 -\chi_1 L_u\big((1-e^{-\kappa\ell})H'(n)\big)\\
 &\quad=-(\Delta\chi_1)(1-e^{-\kappa\ell})H'(n)
 -2\kappa e^{-\kappa\ell}H'(n)\nabla\chi_1\cdot\nabla\ell\\
 &\qquad-2(1-e^{-\kappa\ell})H''(n)\nabla\chi_1\cdot\nabla n
 =O(e^{-c|z|}).
\end{align*}
In the first quadrant we choose $M$ so large that $W''(u)\ge1$
outside the tube $|n|\le M$, $\ell>0$, for large $|z|$.
Continuous dependence for the ordinary differential equation implies
a locally uniform positive lower bound for $\min_{[-M,M]}H'$.
For large $|z|$ we have $\chi_1=1$ in the tube. Thus, if
$0<\kappa<\min\{c,1/2\}$,
\begin{align*}
 e^{\kappa|z|}L_u(e^{-\kappa|z|})
 &= W''(u)-\kappa^2+\kappa/|z|,\\
 e^{\kappa|z|}L_u\Psi
 &\ge\gamma\big(W''(u)-\kappa^2\big)
    +\kappa^2\chi_1 e^{\kappa(|z|-\ell)}H'(n)
       -Ce^{-(c-\kappa)|z|}\\
 &\ge
 \begin{cases}
 \kappa^2\min_{[-M,M]}H'-C\gamma-Ce^{-(c-\kappa)|z|}
    &\text{on the tube},\\
 \tfrac34\gamma-Ce^{-(c-\kappa)|z|}&\text{elsewhere}.
 \end{cases}
\end{align*}
We first choose $\gamma>0$ small and then $R_0$ large so that
\begin{equation*}
 C\gamma\le\tfrac12\kappa^2\min_{[-M,M]}H',\qquad
 Ce^{-(c-\kappa)R_0}\le
 \min\{\tfrac12\kappa^2\min_{[-M,M]}H',\tfrac12\gamma\}.
\end{equation*}
For a solution $v$ on the annulus in the statement we now have
\begin{align*}
 L_u\Psi&\ge0,\qquad \gamma e^{-\kappa|z|}\le\Psi\le C
        \qquad\text{for }|z|\ge R_0 ,\\
 -\operatorname{div}\big(\Psi^2\nabla(v/\Psi)\big)
 &=-\operatorname{div}(\Psi\nabla v-v\nabla\Psi)\\
 &=\Psi L_uv-vL_u\Psi=-\Psi(L_u\Psi)(v/\Psi) .
\end{align*}
Since $v=0$ on $\partial B_R$, the maximum principle applied to
$\pm v/\Psi$ implies
\begin{equation*}
 \sup_{B_R\setminus B_{R_0}}|v|
 \le C\sup_{B_R\setminus B_{R_0}}\frac{|v|}{\Psi}
 \le C\sup_{\partial B_{R_0}}\frac{|v|}{\Psi}
 \le C\gamma^{-1}e^{\kappa R_0}\sup_{\partial B_{R_0}}|v| .
\end{equation*}

For each fixed parameter, we extend $\Psi$ smoothly and positively
to the interior, increasing $R_0$ if necessary. For compactly supported
tests, integration by parts gives
\begin{align*}
 |\nabla v|^2
 &=\Psi^2|\nabla(v/\Psi)|^2+\nabla\Psi\cdot\nabla(v^2/\Psi),\\
 Q_u(v)
 &=\int_{\R^2}\Psi^2|\nabla(v/\Psi)|^2\,dz
    +\int_{\R^2}\Psi(L_u\Psi)(v/\Psi)^2\,dz .
\end{align*}
Since $L_u\Psi\ge0$ outside the disk, the last term is nonnegative
for tests supported there. Finiteness of the Morse index follows from
\cite[Theorem 2.8]{KLP}, which applies to every four-ended solution.
\end{proof}

\begin{lemma}\label{cross}
The even index is lower semicontinuous. If its values at two parameters
differ, some parameter on the closed segment admits a nonzero bounded
even Jacobi field. The index is locally constant at any parameter with
trivial bounded even kernel.
\end{lemma}

\begin{proof}
At $\lambda_0$, choose a maximal negative subspace of even tests.
By Lemma~\ref{outside}, its dimension is finite, so all its elements
have support in a common disk $B_R$. By compactness of its $L^2$ unit
sphere, uniformly on this sphere as $\lambda\to\lambda_0$,
\begin{align*}
 Q_{\tilde u}(\zeta)
 &\le Q_u(\zeta)+
 \|\widetilde W''(\tilde u)-W''(u)\|_{L^\infty(B_R)}
 =Q_u(\zeta)+o(1)<0 .
\end{align*}
This proves lower semicontinuity. Now suppose the indices at the
ends of a closed parameter interval differ. We order the two parameters
so that $\ind(u)<\ind(\tilde u)$. For each even $\zeta\in H^1_0(B_R)$
the estimate below for the forms implies the corresponding estimate
for every even Dirichlet eigenvalue by the minimax principle:
\begin{align*}
 |Q_u(\zeta)-Q_{\tilde u}(\zeta)|
 &\le\int_{B_R}|W''(u)-\widetilde W''(\tilde u)|\zeta^2\,dz ,\\
 |\lambda_j(L_u)-\lambda_j(L_{\tilde u})|
 &\le\|W''(u)-\widetilde W''(\tilde u)\|_{L^\infty(B_R)} .
\end{align*}
In particular the eigenvalues depend continuously on the parameter.
Let $j=\ind(u)+1$. For each disk $B_R$ containing the supports of all
tests in an even negative subspace of dimension $j$ at $\tilde u$,
\begin{equation*}
 \lambda_j(L_u)\ge0>\lambda_j(L_{\tilde u}).
\end{equation*}
Thus the eigenvalue vanishes somewhere on the closed interval. Denote
the solution at this parameter by $u$ for the moment and choose an
even eigenfunction satisfying
\begin{equation*}
 v_R\in H^1_0(B_R),\qquad \|v_R\|_\infty=1,\qquad
 Q_u(v_R,\zeta)=0\quad\text{for all even }\zeta\in H^1_0(B_R).
\end{equation*}
Since $L_u$ commutes with reflection in each axis, we can replace
any test by its even part in the weak equation. Hence $L_uv_R=0$
in $B_R$.

As $R\to\infty$, we pass to a subsequence along which the parameters
converge. Lemma~\ref{outside} bounds $v_R$ away from zero in the
supremum norm on a fixed disk. For any $K\Subset\R^2$ and $p>2$,
this bound and interior estimates imply
\begin{align*}
 1&\le\max\{1,C\}\|v_R\|_{L^\infty(B_{R_0})},\\
 \|v_R\|_{W^{2,p}(K)}
 &\le C_{K,p}(1+\|W''(u)\|_\infty).
\end{align*}
Along a further subsequence $v_R\to v$ in $C^1$ on every compact
subset of $\R^2$. With $L_u$ now evaluated at the limiting parameter,
local uniform convergence of the coefficients implies
\begin{equation*}
 L_uv=0,\qquad v\ \text{even},\qquad
 0<\frac1{\max\{1,C\}}\le\|v\|_{L^\infty(B_{R_0})}\le\|v\|_\infty\le1 .
\end{equation*}

Finally, if the index varies in every neighborhood of $\lambda_0$,
lower semicontinuity and integrality provide a sequence
$\lambda\to\lambda_0$ with $\ind(\tilde u)>\ind(u)$. On each shrinking
segment we repeat the construction, choosing the radii of the disks
to tend to infinity. The intermediate parameters converge to
$\lambda_0$, so the same compactness argument produces a nonzero
bounded even Jacobi field there.
\end{proof}

\medskip\noindent\emph{The index under one linear constraint.}
We next determine how much the index can change near a parameter with
a nonzero bounded even Jacobi field. We begin with Green's identity
for bounded functions on the plane.

\begin{lemma}\label{pairing}
If $v,z$ are bounded smooth functions with $L_uv,L_uz\in L^1(\R^2)$,
then
\begin{equation}\label{pair}
 \int_{\R^2}vL_uz\,dx\,dy=\int_{\R^2}zL_uv\,dx\,dy .
\end{equation}
\end{lemma}

\begin{proof}
Let $\Psi$ be as in Lemma~\ref{outside}. We multiply the logarithmic
cutoff $\eta_R$ of Lemma~\ref{truncation} by a fixed smooth cutoff
vanishing near $B_{R_0}$ and equal to one outside $B_{2R_0}$. For the
product $\eta$ and $R>2R_0$, the exterior inequality implies
\begin{align*}
 &\int_{B_R\setminus B_{2R_0}}|\nabla v-v\nabla\log\Psi|^2\,dx\,dy\\
 &\quad\le\int_{\R^2}\Psi^2|\nabla(\eta v/\Psi)|^2\,dx\,dy\le Q_u(\eta v)\\
 &\quad=\int_{\R^2}\eta^2vL_uv\,dx\,dy+\int_{\R^2}v^2|\nabla\eta|^2\,dx\,dy\\
 &\quad\le\|v\|_\infty\|L_uv\|_1+C\|v\|_\infty^2 .
\end{align*}
Letting $R\to\infty$ and using the same estimate for $z$, we obtain
\begin{equation*}
 v\nabla z-z\nabla v
 =v(\nabla z-z\nabla\log\Psi)-z(\nabla v-v\nabla\log\Psi)
 \in L^2(\R^2).
\end{equation*}
Integration by parts with the original cutoff now shows that
\begin{align*}
 &\left|\int_{\R^2}\eta_R(vL_uz-zL_uv)\,dx\,dy\right|\\
 &\quad=\left|\int_{\R^2}\nabla\eta_R\cdot(v\nabla z-z\nabla v)\,dx\,dy\right|\\
 &\quad\le\left(\frac{2\pi}{\log R}\right)^{1/2}
          \|v\nabla z-z\nabla v\|_2\longrightarrow0 .
\end{align*}
Dominated convergence proves \eqref{pair}.
\end{proof}

The constraint below removes the bounded even kernel at $\lambda_0$.
Its contribution to the index at nearby parameters is determined by
the sign of a scalar.

\begin{lemma}\label{constraint}
Suppose $\ker_{L^\infty,\mathrm{ev}}L_u\ne\{0\}$ at $\lambda_0$.
Let $\partial_a u$ denote the derivative with respect to the center
for the potential fixed at $\lambda_0$. Let $g\in C^\infty_c(\R^2)$
be even with $\int g\,\partial_a u\,dz=1$.
For every $\lambda$ near $\lambda_0$ there are an even function $v$
and a scalar $c$ satisfying
\begin{equation*}
 L_{\tilde u}v=cg,\qquad \int gv\,dz=1,\qquad
 \|v\|_\infty+|c|\le C ,
\end{equation*}
where $C$ is independent of $\lambda$. They can be chosen so that
\begin{equation}\label{limit}
 v\longrightarrow\partial_a u\quad\text{in }C^1_{\rm loc}(\R^2),\qquad
 c\longrightarrow0\qquad\text{as }\lambda\to\lambda_0 .
\end{equation}
For these solutions,
\begin{equation}\label{formula}
 \ind(\tilde u)=\ind(u)+\mathbf 1_{\{c<0\}} .
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{center},
\begin{equation*}
 \ker_{L^\infty,\mathrm{ev}}L_u=\operatorname{span}\{\partial_a u\},
 \qquad \partial_a u(0,0)=1 ,
\end{equation*}
so $g$ can be chosen nonnegative and supported near the origin.
Consider first a bounded even solution of
\begin{equation}\label{con}
 L_uv=cg,\qquad \int gv\,dz=0 .
\end{equation}
By Lemma~\ref{pairing} and the normalization of $g$,
\begin{equation*}
 c=\int\partial_a u\, L_uv\,dz=\int vL_u\partial_a u\,dz=0 .
\end{equation*}
Hence $v$ belongs to the bounded even kernel, so
\begin{equation*}
 v=\left(\int gv\,dz\right)\partial_a u=0 .
\end{equation*}

\smallskip
\noindent\emph{A uniform estimate on disks.}
We first prove that for all $\lambda$ near $\lambda_0$ and all
sufficiently large $R$, every even solution $v\in H^1_0(B_R)$ of
$L_{\tilde u}v=cg$ satisfies
\begin{equation*}
 \|v\|_\infty+|c|\le C\left|\int gv\,dz\right|.
\end{equation*}
Choose $R_0$ as in Lemma~\ref{outside} large enough that
$\operatorname{supp}g\subset B_{R_0}$. Testing with $g$, we obtain
\begin{equation*}
 |c|\int g^2\,dz=\left|\int v L_{\tilde u}g\,dz\right|
 \le\|v\|_\infty
 \big(\|\Delta g\|_1+\|\widetilde W''\|_{L^\infty([-1,1])}\|g\|_1\big).
\end{equation*}
If the bound failed, we could choose $\lambda_j\to\lambda_0$ and
$R_j\to\infty$ and normalize the corresponding solutions to have
supremum norm one. The preceding inequality and Lemma~\ref{outside}
would then imply
\begin{align*}
 \|v_j\|_\infty&=1,\qquad |c_j|\le C,\qquad \int gv_j\,dz\to0,\\
 1&\le\max\{1,C\}\|v_j\|_{L^\infty(B_{R_0})} .
\end{align*}
By interior estimates, along a subsequence,
\begin{align*}
 c_j&\to c,\qquad v_j\to v\quad\text{in }C^1_{\rm loc}(\R^2),\\
 L_uv&=cg,\qquad \int gv\,dz=0,\qquad
 0<\|v\|_{L^\infty(B_{R_0})}\le\|v\|_\infty\le1 ,
\end{align*}
contrary to the uniqueness just proved for \eqref{con}.

\smallskip
\noindent\emph{The constrained index.}
Restrict the form to even functions in $H^1_0(B_R)$ satisfying
$\int gv\,dz=0$. By compactness of $H^1_0(B_R)\hookrightarrow L^2(B_R)$,
the associated operator has compact resolvent. If $v$ lies in the
kernel of the restricted form, projecting an arbitrary even test
$\zeta\in H^1_0(B_R)$ onto the constrained subspace gives
\begin{align*}
 0&=Q_{\tilde u}\left(v,\zeta-\frac{\int g\zeta\,dz}{\int g^2\,dz}g\right),\\
 Q_{\tilde u}(v,\zeta)&=\frac{Q_{\tilde u}(v,g)}{\int g^2\,dz}\int g\zeta\,dz,\\
 L_{\tilde u}v&=\frac{Q_{\tilde u}(v,g)}{\int g^2\,dz}g .
\end{align*}
By reflection, the equation holds against arbitrary tests. The
uniform bound and $\int gv\,dz=0$ imply $v=0$. Thus zero is excluded
from the constrained spectrum throughout a fixed parameter interval
about $\lambda_0$, independently of $R$. By the minimax principle
and continuity, the constrained eigenvalues satisfy
\begin{align*}
 |\lambda_j(L_{\tilde u})-\lambda_j(L_u)|
 &\le\|\widetilde W''(\tilde u)-W''(u)\|_{L^\infty(B_R)},\\
 \lambda_j(L_{\tilde u})\lambda_j(L_u)&>0 .
\end{align*}
Every test on a disk extends by zero to the plane, and every subspace
of compactly supported tests of finite dimension has support in some
disk. Hence the constrained even index is constant on this interval:
\begin{equation*}
 \lim_{R\to\infty}\#\{j:\lambda_j(L_{\tilde u})<0\}
 =\lim_{R\to\infty}\#\{j:\lambda_j(L_u)<0\} .
\end{equation*}

\smallskip
\noindent\emph{The normalized solution.}
On each such disk we seek an even solution of
\begin{equation*}
 L_{\tilde u}v_R=c_Rg,\qquad v_R|_{\partial B_R}=0,\qquad \int gv_R\,dz=1 .
\end{equation*}
By invertibility on the constrained subspace, there is a unique
$v_R-g/(\int g^2\,dz)$ in that subspace satisfying, for each even
$\zeta\in H^1_0(B_R)$ with $\int g\zeta\,dz=0$,
\begin{equation*}
 Q_{\tilde u}\left(v_R-\frac{g}{\int g^2\,dz},\zeta\right)
 =-\frac{Q_{\tilde u}(g,\zeta)}{\int g^2\,dz}.
\end{equation*}
The preceding projection argument implies the equation with
$c_R=Q_{\tilde u}(v_R,g)/(\int g^2\,dz)$. By the uniform estimate and
interior compactness, along a subsequence
as $R\to\infty$,
\begin{align*}
 \|v_R\|_\infty+|c_R|&\le C,\qquad
 v_R\to v\quad\text{in }C^1_{\rm loc}(\R^2),\qquad c_R\to c,\\
 L_{\tilde u}v&=cg,\qquad \int gv\,dz=1,\qquad \|v\|_\infty+|c|\le C .
\end{align*}
At $\lambda_0$, and also for any subsequential limit as
$\lambda\to\lambda_0$, we have
\begin{equation*}
 L_u(v-\partial_a u)=cg,\qquad \int g(v-\partial_a u)\,dz=1-1=0 .
\end{equation*}
By uniqueness in \eqref{con}, $v=\partial_a u$ and $c=0$ at the
base point. Since the uniform bounds ensure local compactness,
uniqueness of the limit also proves \eqref{limit}.

\smallskip
\noindent\emph{The sign of the additional direction.}
Let $\zeta$ be a compactly supported even test. We take $R$ large
enough that $\eta_R=1$ on the supports of $g$ and $\zeta$.
Lemma~\ref{truncation} and the equation for $v$ imply
\begin{align*}
 Q_{\tilde u}(\eta_R v)
 &=\int\eta_R^2 v L_{\tilde u}v\,dz+\int v^2|\nabla\eta_R|^2\,dz\\
 &=c\int g v\,dz+\int v^2|\nabla\eta_R|^2\,dz
   =c+O(1/\log R),\\
 Q_{\tilde u}(\zeta,\eta_Rv)&=\int\zeta L_{\tilde u}v\,dz=c\int g\zeta\,dz .
\end{align*}
Suppose $c<0$. On a maximal constrained even negative subspace
we may use the same $R$ for all $\zeta$, since the dimension is
finite. For $(\zeta,t)\ne(0,0)$ and sufficiently large $R$,
\begin{equation*}
 Q_{\tilde u}(\zeta+t\eta_Rv)
 =Q_{\tilde u}(\zeta)+t^2\big(c+O(1/\log R)\big)<0 .
\end{equation*}
The constrained even index is then one less than $\ind(\tilde u)$,
since the constraint has codimension one.

Suppose now that $c\ge0$. On the $L^2$ unit sphere of any even
negative subspace of finite dimension, the same identities imply
\begin{align*}
 &\int g\left(\zeta-\left(\int g\zeta\,dz\right)\eta_R v\right)\,dz=0,\\
 &Q_{\tilde u}\left(\zeta-\left(\int g\zeta\,dz\right)\eta_R v\right)\\
 &\quad= Q_{\tilde u}(\zeta)
    -\left(c-\int v^2|\nabla\eta_R|^2\,dz\right)\left(\int g\zeta\,dz\right)^2\\
 &\quad\le Q_{\tilde u}(\zeta)+O(1/\log R)<0
\end{align*}
uniformly for large $R$. This projection is injective on the negative
subspace, so the two indices agree. In particular the constrained even
index at $\lambda_0$ equals $\ind(u)$, since $c=0$ there. Its constancy
proves \eqref{formula}.
\end{proof}

\begin{corollary}\label{coefjump}
For every family satisfying the above continuity and decay hypotheses,
we have, for $\lambda$ near $\lambda_0$,
\begin{equation}\label{localindex}
 \ind(u)\le\ind(\tilde u)\le\ind(u)+1 .
\end{equation}
If the bounded even kernel at $\lambda_0$ is trivial, the index is
locally constant there. If the index varies in every neighborhood of
$\lambda_0$, then $\dim\ker_{L^\infty,\mathrm{ev}}L_u=1$.
\end{corollary}

\begin{proof}
For a trivial bounded even kernel, both conclusions follow from
Lemma~\ref{cross}. Otherwise, Proposition~\ref{center} implies
that this kernel is spanned by $\partial_a u$, and
Lemma~\ref{constraint} proves \eqref{localindex}.
\end{proof}

\medskip\noindent\emph{The sign of the angle derivative.}
When $W$ is fixed we can determine the sign of $c$ in
\eqref{formula} by pairing the constrained solution with a bounded
field obtained from $\partial_a u$ and the infinitesimal rotation.

\begin{proposition}\label{jump}
For fixed $W$ the index is locally constant wherever $\theta'(a)\ne0$.
If $\theta'(a_0)=0$, then $r'(a_0)\ne0$ and, near $a_0$,
\begin{equation*}
 \ind(u_a)=\ind(u_{a_0})+\mathbf 1_{\{r'(a_0)\theta'(a)<0\}} .
\end{equation*}
\end{proposition}

\begin{proof}
The first assertion follows from Proposition~\ref{center} and
Lemma~\ref{cross}. At a critical point, Lemma~\ref{ends} gives
\begin{equation*}
 r'(a_0)\ne0,\qquad
 \left.\partial_a u_a\right|_{a_0}
 =-r'(a_0)H'(n)+O(e^{-\kappa|z|})\qquad\text{on the first end}.
\end{equation*}
Let $g$ be as in Lemma~\ref{constraint} at $a_0$ and set
$u=u_a$. For $a$ near $a_0$, the bounded even function and the
scalar in that lemma satisfy
\begin{equation*}
 L_uv=cg,\qquad \int gv\,dz=1,\qquad
 \int g\,\left.\partial_a u\right|_{a_0}\,dz=1 .
\end{equation*}
The term proportional to $\ell H'(n)$ in $\partial_a u$ can be
cancelled by a rotation. In the first quadrant we choose a fixed
angular cutoff $\chi_1$ supported in the first cone and equal to one
on a smaller cone about the end for all nearby $a$. We multiply it by
a radial cutoff vanishing on a disk containing $\operatorname{supp}g$
and equal to one outside a larger disk. After odd reflection in each
axis, the product $\chi_1(xu_y-yu_x)$ is even. By the product rule,
\begin{align*}
 L_u(xu_y-yu_x)&=xL_u u_y-yL_u u_x-2u_{xy}+2u_{yx}=0,\\
 L_u\big(\chi_1(xu_y-yu_x)\big)
 &=-(\Delta\chi_1)(xu_y-yu_x)\\
 &\quad-2(\chi_1)_x(u_y+xu_{xy}-yu_{xx})\\
 &\quad-2(\chi_1)_y(xu_{yy}-u_x-yu_{xy}).
\end{align*}
For large $|z|$, where the angular cutoff varies in the first
quadrant, $|n|\ge\kappa|z|$. The same estimate holds after reflection.
Thus Lemma~\ref{ends} implies, uniformly for nearby $a$,
\begin{align*}
 |L_u\big(\chi_1(xu_y-yu_x)\big)|
 &\le C(1+|z|)e^{-\kappa|z|},\\
 xu_y-yu_x&=\ell H'(n)+O(e^{-\kappa|z|})
                       \qquad\text{on the first end}.
\end{align*}
In particular, on this end,
\begin{equation*}
 \partial_a u+\theta'(a)\chi_1(xu_y-yu_x)
 =-r'(a)H'(n)+O(e^{-\kappa|z|}) .
\end{equation*}
The field on the left is even and bounded and its image under $L_u$
is integrable. Since $g\chi_1=0$, Lemma~\ref{pairing} implies
\begin{equation}\label{sign}
 \begin{aligned}
 c\int g\,\partial_a u\,dz
 &=\int \big(\partial_a u+\theta'(a)\chi_1(xu_y-yu_x)\big)L_uv\,dz\\
 &=\theta'(a)\int v L_u\big(\chi_1(xu_y-yu_x)\big)\,dz .
 \end{aligned}
\end{equation}
The coefficient of $c$ on the left converges to
$\int g\,\left.\partial_a u\right|_{a_0}\,dz=1$. In the integral on
the right we use Lemma~\ref{constraint} and the uniform exponential
bound to pass to the limit by dominated convergence. Green's formula
at $a_0$ then applies on $B_R$, with $\partial_\nu\chi_1=0$ for large
$R$. Hence
\begin{align*}
 &\lim_{a\to a_0}\int v L_u\big(\chi_1(xu_y-yu_x)\big)\,dz\\
 &\quad=\int\left.\big[\partial_a u\, L_u\big(\chi_1(xu_y-yu_x)\big)\big]\right|_{a_0}\,dz\\
 &\quad=\lim_{R\to\infty}\int_{\partial B_R}
   \left.\chi_1\big[(xu_y-yu_x)\partial_\nu\partial_a u
      -\partial_a u\,\partial_\nu(xu_y-yu_x)\big]\right|_{a_0}\,ds .
\end{align*}
At $a_0$, the fields $\phi=-\partial_a u/r'(a_0)$ and
$\psi=\chi_1(xu_y-yu_x)$ satisfy the hypotheses of Lemma~\ref{flux}.
Both are even, so each quadrant contributes $\sigma r'(a_0)$ to the
limit. Since $r'(a_0)\ne0$, \eqref{sign} and Lemma~\ref{constraint}
imply
\begin{align*}
 c&=\theta'(a)\big(4\sigma r'(a_0)+o(1)\big),\\
 \ind(u_a)-\ind(u_{a_0})&=\mathbf 1_{\{c<0\}}
 =\mathbf 1_{\{r'(a_0)\theta'(a)<0\}} .
\end{align*}
\end{proof}

We can now bound the number of strict local extrema of the angle
from below in terms of the Morse index of the saddle.

\begin{corollary}\label{extrema}
For a polynomial double well, the angle has finitely many critical
points. At each such point
\begin{equation*}
 \ker_{L^\infty,\mathrm{ev}}L_{u_a}=\operatorname{span}\{\partial_a u_a\}.
\end{equation*}
If $\ind(u_0)\ge m$ for an integer $m\ge1$, then $\theta$ has at least
$m-1$ strict local extrema in each of $(-1,0)$ and $(0,1)$. If $m\ge2$,
there is an open interval of regular values on which each angle is
attained by at least three normalized solutions, pairwise inequivalent
under rigid motions and changes of sign.
\end{corollary}

\begin{proof}
By Propositions~\ref{center} and~\ref{analytic}, the angle
is nonconstant and real analytic, and the kernel at a critical point
is as stated. Proposition~\ref{small} confines the isolated critical
points to a compact subinterval of $(-1,1)$, so there are finitely many.
We choose $h>0$ so small that the closed intervals $[a-h,a+h]$
about the critical points $a\in(-1,0)$ are disjoint, contained in
$(-1+h,-h)$ and small enough for Proposition~\ref{jump} to apply.
For each such $a$,
\begin{align*}
 \ind(u_{a+h})-\ind(u_{a-h})
 &=\mathbf1_{\{r'(a)\theta'(a+h)<0\}}-
   \mathbf1_{\{r'(a)\theta'(a-h)<0\}}\\
 &\le\mathbf1_{\{\theta'(a-h)\theta'(a+h)<0\}} .
\end{align*}
By Proposition~\ref{jump} the index is constant on each intervening
interval. By Proposition~\ref{small} and Lemma~\ref{cross}, after
decreasing $h$ if necessary,
\begin{align*}
 \ind(u_{-1+h})&=1,\qquad \ind(u_{-h})\ge \ind(u_0)\ge m,\\
 m-1&\le \ind(u_{-h})-\ind(u_{-1+h})\\
 &=\sum_{\substack{-1<a<0\\\theta'(a)=0}}\big(\ind(u_{a+h})-\ind(u_{a-h})\big)\\
 &\le\sum_{\substack{-1<a<0\\\theta'(a)=0}}
       \mathbf1_{\{\theta'(a-h)\theta'(a+h)<0\}} .
\end{align*}
Each term counted on the right corresponds to a strict local extremum.
Indeed, $\theta'$ has constant nonzero sign on each of $(a-h,a)$
and $(a,a+h)$, and these signs differ. The reflection law in
Proposition~\ref{center} implies that $-a$ is also a strict
local extremum.

If $m\ge2$, at least one such change of sign occurs, so $\theta'<0$
on some interval. Choose $a_1<a_2$ in that interval. Since
$\theta(-1+)=0$ and $\theta(1-)=\pi/2$, every
$t\in(\theta(a_2),\theta(a_1))$ is attained in each of
$(-1,a_1)$, $(a_1,a_2)$ and $(a_2,1)$ by continuity.
Choose a smaller open interval omitting $\pi/4$ and the finitely
many critical values. For normalized solutions $u,\tilde u$ at an
angle $t$ in this interval, Lemma~\ref{axes} shows that a rigid
motion relating them up to sign must fix the origin. By
Proposition~\ref{center},
\begin{align*}
 \tilde u\ \text{congruent to }u
 &\quad\Longrightarrow\quad\tilde u(0)=u(0)
 \quad\Longrightarrow\quad\tilde u=u,\\
 \tilde u\ \text{congruent to }-u
 &\quad\Longrightarrow\quad\tilde u(0)=-u(0)
 \quad\Longrightarrow\quad t=\pi/2-t .
\end{align*}
The last equality contradicts $t\ne\pi/4$.
\end{proof}

\section{Jacobi fields and the direction of the gradient}\label{geometry}

For the standard Allen--Cahn equation we study the bounded Jacobi fields at the first possible zero of $\theta'$. In coordinates determined by the solution and its gradient, we prove a strict monotonicity formula for $\partial_a u/|\nabla u|$.

\subsection{The first critical point of the angle}

Suppose that the angle has a first critical point as $a$ increases
from $-1$ to $0$. We show that the Morse index is still one there.
The nodal domains of bounded Jacobi fields then determine the sign
of a determinant involving the two translations and the variation
of $u_a$ with respect to $a$.

\begin{lemma}\label{nodal}
Let $u$ be a normalized solution of Morse index one.
Every nonzero bounded Jacobi field $v$ has at most two nodal domains,
and $\nabla v\ne0$ wherever $v=0$.
\end{lemma}

\begin{proof}
Let us fix a compactly supported test function $\psi$ with $Q_u(\psi)<0$.
Since the Morse index is one, $Q_u$ is nonnegative on the space of
compactly supported functions $\zeta\in H^1(\R^2)$ satisfying
$Q_u(\zeta,\psi)=0$. Indeed, a negative direction in this space
would span, together with $\psi$, a plane on which $Q_u$ is negative
definite.

Suppose that $v$ has three distinct nodal domains $D_1,D_2,D_3$.
For each $R>1$ we choose $c_1,c_2$ with $c_1^2+c_2^2=1$ so that
\begin{equation*}
 v_R=\eta_R v(c_1\mathbf 1_{D_1}+c_2\mathbf 1_{D_2})
 \qquad\text{satisfies}\qquad Q_u(v_R,\psi)=0 .
\end{equation*}
This is a single homogeneous linear condition on the two coefficients.
By Lemma~\ref{truncation}, the two summands and their weak
gradients vanish almost everywhere outside their respective domains.
It follows that
\begin{equation*}
 Q_u(v_R)=\sum_{i=1}^2 c_i^2\int_{D_i}v^2|\nabla\eta_R|^2\,dx\,dy
 \le\frac{2\pi\|v\|_\infty^2}{\log R}.
\end{equation*}
For an arbitrary compactly supported test function $\zeta$, we subtract
its component along $\psi$ with respect to $Q_u$. The inequality of
Cauchy and Schwarz on the preceding space implies
\begin{align*}
 |Q_u(v_R,\zeta)|^2
 &=\left|Q_u\left(v_R,\zeta-\frac{Q_u(\zeta,\psi)}{Q_u(\psi)}\psi\right)\right|^2\\
 &\le Q_u(v_R)\left(Q_u(\zeta)-\frac{Q_u(\zeta,\psi)^2}{Q_u(\psi)}\right)
 \longrightarrow0 .
\end{align*}
After we pass to a subsequence, the coefficients converge to a unit
vector, again denoted by $(c_1,c_2)$. Since $\eta_R=1$ on each fixed
compact set for large $R$, we obtain
\begin{equation*}
 Q_u\big(v(c_1\mathbf 1_{D_1}+c_2\mathbf 1_{D_2}),\zeta\big)=0
 \qquad\text{for every }\zeta\in C^\infty_c(\R^2).
\end{equation*}
This weak solution vanishes on $D_3$. Unique continuation implies
$c_1=c_2=0$, a contradiction.

Suppose next that $v$ has a singular zero. By strong unique continuation,
its order $k$ is finite. Since $\Delta v=W''(u)v$, the first nonzero
homogeneous term in the Taylor expansion is harmonic. In polar
coordinates centered at the zero, there are constants $c_1,c_2$ with
$c_1^2+c_2^2>0$ such that
\begin{equation*}
 v(\rho\cos\beta,\rho\sin\beta)
 =\rho^k(c_1\cos k\beta+c_2\sin k\beta)+O(\rho^{k+1}),
 \qquad k\ge2 .
\end{equation*}
On four successive rays where the leading term has maximal absolute
value, the signs of $v$ alternate near the origin. Since there are at
most two nodal domains, we can join points of equal sign in pairs by
disjoint paths, one in each domain. We extend the paths along the rays
to a circle of radius smaller than their minimum distance from the
origin. Inversion in this circle produces disjoint paths in a disk
joining alternating boundary points, contrary to the Jordan curve
theorem.
\end{proof}

\begin{proposition}\label{jacdet}
If $\theta'$ vanishes in $(-1,0]$, then
\begin{equation*}
 a_*=\min\{a\in(-1,0]:\theta'(a)=0\}>-1,\qquad
 \theta'>0\quad\text{on }(-1,a_*).
\end{equation*}
The Morse index and the even Morse index of $u_a$ both equal one for
$-1<a\le a_*$. At $a=a_*$, let $u=u_a$ and take $\partial_a$ at
fixed $(x,y)$. Then
\begin{equation*}
 L_u\partial_a u=0,\qquad \|\partial_a u\|_\infty<\infty,\qquad
 \partial_a u(0,0)=1,
\end{equation*}
and
\begin{equation}\label{det}
 \det\begin{pmatrix}
 -u_x&u_y&\partial_a u\\
 -u_{xx}&u_{xy}&\partial_a u_x\\
 -u_{xy}&u_{yy}&\partial_a u_y
 \end{pmatrix}>0\qquad\text{in }\R^2 .
\end{equation}
\end{proposition}

\begin{proof}
By Propositions~\ref{small} and~\ref{center}, $\theta'>0$
and $\ind(u_a)=1$ near $-1$. Thus the first zero $a_*$ exists
under the stated hypothesis, and $\theta'>0$ on $(-1,a_*)$.
By Proposition~\ref{jump}, the even index is locally constant on
this interval, so it equals one throughout. At $a_*$ we use the
lower bound in Lemma~\ref{negative} and lower semicontinuity
from Lemma~\ref{cross} to obtain
\begin{equation*}
 1\le\ind(u_{a_*})\le\liminf_{a\uparrow a_*}\ind(u_a)=1 .
\end{equation*}
Proposition~\ref{center} shows that the two indices agree
and that $\partial_a u$ at $a_*$ is a bounded even Jacobi field with
$\partial_a u(0,0)=1$.

The three bounded Jacobi fields $-u_x,u_y,\partial_a u$ are linearly
independent by parity. If the determinant in \eqref{det} vanished
at some point, a nonzero linear combination of these fields would
vanish there together with its gradient, contrary to
Lemma~\ref{nodal}. By evenness and Lemma~\ref{axes}, the
determinant at the origin equals $-u_{xx}(0,0)u_{yy}(0,0)>0$.
Its sign is therefore positive throughout the plane.
\end{proof}

\subsection{Coordinates in the first quadrant}

We now set $W=W_0$. The function $P$ of
Lemma~\ref{hamlemma} and the direction of $\nabla u$ provide global
coordinates in the first quadrant. We shall use them to study $u$
along the level curves of $P$.

From here through Section~\ref{exclude} we take $u=u_a$ and
\begin{equation*}
 W(u)=W_0(u)=\tfrac14(1-u^2)^2,\qquad H(t)=\tanh(t/\sqrt2),\qquad
 \sigma=2\sqrt2/3 .
\end{equation*}
Statements involving $a_*$ assume the existence of the first critical
point in Proposition~\ref{jacdet}. All other estimates apply to every
normalized solution for this potential, subject to the indicated
restrictions on $a$. All terminating decimals below are exact.
We shall repeatedly use the identity
\begin{equation*}
 \frac2\sigma\int_{-1}^u\sqrt{2W(v)}\,dv
 =\frac32\left[v-\frac{v^3}3\right]_{-1}^u
 =1+\frac{3u-u^3}2=\frac{(1+u)^2(2-u)}2 .
\end{equation*}

In $Q=\{x>0,\ y>0\}$, let $\alpha$ denote the oriented angle from
the positive vertical axis to $\nabla u$. By \eqref{norm},
\begin{equation*}
 P=W(u)-\tfrac12|\nabla u|^2,\qquad
 \alpha=\arctan\frac{-u_x}{u_y},\qquad
 \frac{\nabla u}{|\nabla u|}=(-\sin\alpha,\cos\alpha).
\end{equation*}
Away from the origin we use any smooth local choice of the angle.

\begin{proposition}\label{coords}
The map $(P,\alpha)$ is a diffeomorphism from $Q$ onto
$(0,W(a))\times(0,\pi/2)$ with positive Jacobian. It extends smoothly
to the open positive axes, where the Jacobian remains positive and
$\alpha(x,0)=\pi/2$, $\alpha(0,y)=0$. On $\R^2\setminus\{0\}$,
\begin{align}
 0<P<W(a),\qquad
 \nabla P&=|\nabla u|^2(\alpha_y,-\alpha_x),\qquad
 \operatorname{div}\frac{\nabla P}{|\nabla u|^2}=0,\label{pc}\\
 \operatorname{div}\frac{\sqrt2\,\nabla u}{1-u^2}
 &=-\frac{4\sqrt2\,uP}{(1-u^2)^2}.\label{newdefs}
\end{align}
\end{proposition}

\begin{proof}
By Lemmas~\ref{axes} and~\ref{hamlemma}, $P>0$ and the origin
is the only critical point of $u$. Since $\Delta u=u^3-u$, we have
\begin{equation*}
 \operatorname{div}\frac{\sqrt2\,\nabla u}{1-u^2}
 =\frac{\sqrt2(u^3-u)}{1-u^2}+
   \frac{2\sqrt2\,u|\nabla u|^2}{(1-u^2)^2}
 =-\frac{4\sqrt2\,uP}{(1-u^2)^2}.
\end{equation*}
Differentiating the angle and using $\Delta u=W'(u)$, we obtain
\begin{align*}
 \nabla\alpha&=\frac{-u_y\nabla u_x+u_x\nabla u_y}{|\nabla u|^2},\\
 P_x&=u_xu_{yy}-u_yu_{xy}=|\nabla u|^2\alpha_y,\qquad
 P_y=u_yu_{xx}-u_xu_{xy}=-|\nabla u|^2\alpha_x .
\end{align*}
In particular, $\operatorname{div}(\nabla P/|\nabla u|^2)=0$.
By evenness and the signs in Lemma~\ref{axes},
\begin{align*}
 P_x(x,0)&=(u_xu_{yy})(x,0)<0,\qquad &\alpha(x,0)&=\pi/2 &&\text{for }x>0,\\
 P_y(0,y)&=(u_yu_{xx})(0,y)<0, &\alpha(0,y)&=0 &&\text{for }y>0.
\end{align*}
By Lemma~\ref{ends}, $P$ tends to zero at infinity, while
$P(0,0)=W(a)$. The maximum principle on
$B_R\setminus\overline B_\varepsilon$, followed by
$\varepsilon\downarrow0$ and $R\to\infty$, implies $P\le W(a)$.
Since $P$ decreases along the positive axes, the strong maximum
principle implies $P<W(a)$ away from the origin.

Let us fix $0<p_*<W(a)$ and $0<\alpha_*<\pi/2$.
For large $R$, we have
\begin{equation*}
 \max_{\overline Q\cap\partial B_R}P<p_*<
 \min_{\overline Q\cap\partial B_{1/R}}P .
\end{equation*}
We follow the image under $(P,\alpha)$ of the positively oriented
boundary of $Q\cap(B_R\setminus\overline B_{1/R})$. On the horizontal
axis, $P$ decreases at height $\pi/2$. The outer arc maps into
$\{P<p_*\}$. On the vertical axis, $P$ increases at height $0$,
and the inner arc maps into $\{P>p_*\}$. We can deform each image
arc to its chord in the corresponding half plane. The resulting
polygon winds once counterclockwise around $(p_*,\alpha_*)$.

To compute the local degree at a preimage, center the coordinates
$(x,y)$ there. Let $k\ge1$ be the order of vanishing of the
nonconstant real analytic function $P-p_*$. By \eqref{pc},
\begin{equation*}
 \Delta P=2\nabla\log|\nabla u|\cdot\nabla P=O(|(x,y)|^{k-1}).
\end{equation*}
Thus the leading homogeneous term of $P-p_*$ is harmonic.
Moreover, $\nabla\alpha=O(|(x,y)|^{k-1})$, so
$\alpha-\alpha_*=O(|(x,y)|^k)$. It follows that
\begin{align*}
 \nabla\big(|\nabla u|^2(\alpha-\alpha_*)\big)
 &=(-P_y,P_x)+(\alpha-\alpha_*)\nabla(|\nabla u|^2)\\
 &=(-P_y,P_x)+O(|(x,y)|^k).
\end{align*}
The leading terms are therefore harmonic conjugates. For some
$c\in\mathbb C\setminus\{0\}$ we have
\begin{equation*}
 P-p_*+i|\nabla u|^2(\alpha-\alpha_*)
 =c(x+iy)^k+O(|(x,y)|^{k+1}).
\end{equation*}
This expansion isolates the preimage, and on a sufficiently small
circle the winding number is $k$. Multiplication of the imaginary
part by the positive factor $|\nabla u|^2$ leaves the winding number
unchanged. Hence the local degree of $(P,\alpha)$ is $k$.

All preimages lie in a compact subset of the truncated quadrant.
Their local degrees sum to one, so there is exactly one preimage
and $k=1$ there. By \eqref{pc},
\begin{equation*}
 \det D(P,\alpha)=\frac{P_x^2+P_y^2}{|\nabla u|^2}>0 .
\end{equation*}
The same formula on the positive horizontal and vertical axes gives,
respectively, $u_{yy}(x,0)^2>0$ and $u_{xx}(0,y)^2>0$.
\end{proof}

\subsection{Estimates at infinity}

We study the behavior of $u$ as $P\downarrow0$ and, at $a=a_*$,
estimate $\partial_a u/|\nabla u|$. Far from the ends,
$|\nabla u|$ tends to zero. To estimate the quotient there, we bound
the derivatives of $u$ from above and below in two sectors.

Let $R=(x^2+y^2)^{1/2}$ and $n=-x\sin\theta+y\cos\theta-r$.
All constants below may depend on the fixed solution. By
Lemma~\ref{ends}, in the closed first quadrant we have
\begin{equation*}
 u=H(n)+O(e^{-cR}),\qquad
 \partial_a u=-r'(a_*)H'(n)+O(e^{-cR})\quad\text{at }a=a_* .
\end{equation*}
The first estimate holds for every $a$. Both estimates hold with
derivatives and extend to the other quadrants by reflection. Even in
the coordinates $(P,\alpha)$, we always take $\partial_a$ at fixed
$(x,y)$ before evaluating the derivative at the corresponding point.

\begin{lemma}\label{farlemma}
In the closed first quadrant, for $R$ sufficiently large,
\begin{equation}\label{tailsP}
 \begin{gathered}
 C^{-1}e^{-CR}\le P\le Ce^{-cR},\qquad
 \big|\nabla\log|\nabla u|\big|+|\nabla\log P|\le C,\\
 \left|D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)\right|
 \le C\frac{P}{2W(u)}\le C\frac{P}{W(u)+|\nabla u|^2/2} .
 \end{gathered}
\end{equation}
If $a=a_*$, then
\begin{equation}\label{tailsF}
 \frac{\partial_a u}{|\nabla u|}
 =-r'(a_*)\max\left\{\frac{\sin\alpha}{\sin\theta},
              \frac{\cos\alpha}{\cos\theta}\right\}+O(e^{-cR}) .
\end{equation}
In the coordinates $(P,\alpha)$,
\begin{equation}\label{tailsu}
 \lim_{P\downarrow0} u(P,\alpha)=
 \begin{cases}
 1&0\le\alpha<\theta,\\
 -1&\theta<\alpha\le\pi/2 .
 \end{cases}
\end{equation}
The convergence is uniform on closed subintervals avoiding $\theta$.
Finally,
\begin{equation*}
 \liminf_{y\cos\theta-|x|\sin\theta-r\to+\infty}
 \frac{\sqrt2\,u_y}{1-u^2}\ge\cos\theta .
\end{equation*}
\end{lemma}

\begin{proof}
Since $H'^2=2W(H)$, Lemma~\ref{ends} implies
$2P=2W(H(n))-H'(n)^2+O(e^{-cR})=O(e^{-cR})$.
In what follows, all terms involving $\partial_a u$ are understood
only at $a=a_*$.

\medskip\noindent\emph{Estimates away from the ends.}
Let us consider the right and upper sectors, respectively,
\begin{equation*}
 x\sin\theta-|y|\cos\theta+r\ge L,\qquad
 y\cos\theta-|x|\sin\theta-r\ge L .
\end{equation*}
For both sectors we choose $0<\varepsilon_0<\sqrt2$ below the decay rate
in Lemma~\ref{ends} and set $\kappa=\sqrt2-\varepsilon_0$. Then
\begin{align*}
 \kappa^2+2\kappa\varepsilon_0\max\{\sin\theta,\cos\theta\}+\varepsilon_0^2
 &=2-2\kappa\varepsilon_0(1-\max\{\sin\theta,\cos\theta\})<2 .
\end{align*}
Since $u$ tends uniformly to the corresponding well away from the
ends, we can choose $L>|r|+1$ so large that
\begin{equation*}
 3u^2-1>\kappa^2+2\kappa\varepsilon_0\max\{\sin\theta,\cos\theta\}
              +\varepsilon_0^2
\end{equation*}
in both sectors. In the right sector, direct differentiation gives
\begin{align*}
 L_u(e^{-\sqrt2(x\sin\theta\mp y\cos\theta+r)})
 &=3(u^2-1)e^{-\sqrt2(x\sin\theta\mp y\cos\theta+r)}\le0,\\
 L_u(e^{-\varepsilon_0x-\kappa(x\sin\theta\mp y\cos\theta+r)})
 &=\big(3u^2-1-\kappa^2-2\kappa\varepsilon_0\sin\theta-\varepsilon_0^2\big)\\
 &\quad\cdot e^{-\varepsilon_0x-\kappa(x\sin\theta\mp y\cos\theta+r)}\ge0 .
\end{align*}
On the boundary $x\sin\theta-|y|\cos\theta+r=L$, the estimates of
Lemma~\ref{ends} and the evenness of $H'$ imply, as $R\to\infty$,
\begin{align*}
 -u_x&=\sin\theta\,H'(L)+O(e^{-cR})>0,\\
 \partial_a u-\frac{r'(a_*)}{\sin\theta}u_x
 &=-r'(a_*)H'(L)+r'(a_*)H'(L)+O(e^{-cR})=O(e^{-cR}) .
\end{align*}
Since $-u_x>0$ also on compact portions of this boundary, a small
positive multiple of the sum of the two subsolutions is bounded
above there by $-u_x$. A sufficiently large multiple of the sum of
the two supersolutions bounds $|\partial_a u-r'(a_*)u_x/\sin\theta|$, since $\varepsilon_0$ is below the decay rate.
To apply the maximum principle on the unbounded sector, we choose
$0<\gamma^2<\inf(3u^2-1)$ in this sector. Then
\begin{equation*}
 L_u(\cosh(\gamma x)+\cosh(\gamma y))
 =(3u^2-1-\gamma^2)(\cosh(\gamma x)+\cosh(\gamma y))>0 .
\end{equation*}
We add $\varepsilon(\cosh(\gamma x)+\cosh(\gamma y))$ to each
supersolution. All the functions under consideration are bounded
before this addition, so the inequalities hold on the outer arc of
each sufficiently large truncation. The maximum principle and then
the limit $\varepsilon\downarrow0$ imply
\begin{align*}
 -u_x&\ge c_L\sum_\pm e^{-\sqrt2(x\sin\theta\mp y\cos\theta+r)},\\
 \left|\partial_a u-\frac{r'(a_*)}{\sin\theta}u_x\right|
 &\le C_L e^{-\varepsilon_0 x}\sum_\pm e^{-\kappa(x\sin\theta\mp y\cos\theta+r)} .
\end{align*}
On the part of this sector with $y\ge0$, evenness and the estimates
on the end imply
\begin{align*}
 L_u\left(\frac{u_y}{\cos\theta}+\frac{u_x}{\sin\theta}\right)&=0,\\
 \frac{u_y}{\cos\theta}+\frac{u_x}{\sin\theta}
 &=\begin{cases}
 u_x/\sin\theta<0 & \text{on }y=0,\\
 O(e^{-cR}) & \text{on }x\sin\theta-y\cos\theta+r=L.
 \end{cases}
\end{align*}
Using the supersolution with the minus sign, we obtain
\begin{equation*}
 \frac{u_y}{\cos\theta}+\frac{u_x}{\sin\theta}
 \le C_L e^{-\varepsilon_0 x-\kappa(x\sin\theta-y\cos\theta+r)} .
\end{equation*}
We divide by $-u_x$ and use its lower bound. Since
$x\sin\theta-y\cos\theta+r\le x\sin\theta+r$ and $x\ge cR$
in this sector for large $R$, we find
\begin{align*}
 &\left|\frac{\partial_a u}{-u_x}+\frac{r'(a_*)}{\sin\theta}\right|
 +\left(\frac{u_y}{(-u_x)\cos\theta}-\frac1{\sin\theta}\right)_+\\
 &\qquad\le C_L e^{-\varepsilon_0 x+\varepsilon_0(x\sin\theta-y\cos\theta+r)}
 \le C e^{-\varepsilon_0(1-\sin\theta)x}\le Ce^{-cR}.
\end{align*}
Multiplication by $-u_x/|\nabla u|=\sin\alpha$ gives
\begin{equation*}
 \left|\frac{\partial_a u}{|\nabla u|}+r'(a_*)\frac{\sin\alpha}{\sin\theta}\right|
 +\left(\frac{\cos\alpha}{\cos\theta}
          -\frac{\sin\alpha}{\sin\theta}\right)_+\le Ce^{-cR}.
\end{equation*}
Thus \eqref{tailsF} holds here, and
\begin{equation*}
 \sin(\theta-\alpha)=\sin\theta\cos\theta
 \left(\frac{\cos\alpha}{\cos\theta}-\frac{\sin\alpha}{\sin\theta}\right)
 \le Ce^{-cR},\qquad \alpha\ge\theta-Ce^{-cR}.
\end{equation*}

In the upper sector we use $u_y$ in place of $-u_x$. On its
boundary, $u_y=\cos\theta\,H'(L)+O(e^{-cR})$ is positive and
$\partial_a u+r'(a_*)u_y/\cos\theta=O(e^{-cR})$. For $x\ge0$
we also use the Jacobi field with boundary values
\begin{equation*}
 \frac{-u_x}{\sin\theta}-\frac{u_y}{\cos\theta}
 =\begin{cases}
 -u_y/\cos\theta<0 &\text{on }x=0,\\
 O(e^{-cR}) &\text{on }y\cos\theta-x\sin\theta-r=L .
 \end{cases}
\end{equation*}
The subsolutions are now $e^{-\sqrt2(y\cos\theta\mp x\sin\theta-r)}$.
Our choice of $L$ ensures that
\begin{align*}
 &L_u\big(e^{-\varepsilon_0y-\kappa(y\cos\theta\mp x\sin\theta-r)}\big)\\
 &\quad=(3u^2-1-\kappa^2-2\kappa\varepsilon_0\cos\theta-\varepsilon_0^2)
 e^{-\varepsilon_0y-\kappa(y\cos\theta\mp x\sin\theta-r)}\ge0.
\end{align*}
The maximum principle on the whole sector for the first two fields
and on its portion with $x\ge0$ for the third gives
\begin{align*}
 &u_y\ge c_L\sum_\pm e^{-\sqrt2(y\cos\theta\mp x\sin\theta-r)},\\
 &\left|\partial_a u+\frac{r'(a_*)u_y}{\cos\theta}\right|
 +\left(\frac{-u_x}{\sin\theta}-\frac{u_y}{\cos\theta}\right)_+\\
 &\qquad\le C_L e^{-\varepsilon_0 y}\sum_\pm e^{-\kappa(y\cos\theta\mp x\sin\theta-r)}
 \quad\text{for }x\ge0 .
\end{align*}
For $x\ge0$ we divide by $|\nabla u|\ge u_y$ and use the first
estimate to obtain
\begin{align*}
 &\left|\frac{\partial_a u}{|\nabla u|}+r'(a_*)\frac{\cos\alpha}{\cos\theta}\right|
 +\left(\frac{\sin\alpha}{\sin\theta}-\frac{\cos\alpha}{\cos\theta}\right)_+\\
 &\qquad\le C e^{-\varepsilon_0(1-\cos\theta)y}\le Ce^{-cR},\\
 &\sin(\alpha-\theta)=\sin\theta\cos\theta
 \left(\frac{\sin\alpha}{\sin\theta}-\frac{\cos\alpha}{\cos\theta}\right)
 \le Ce^{-cR}.
\end{align*}
On the strip $|n|\le L$ in the closed first quadrant, $H'(n)\ge H'(L)>0$,
so Lemma~\ref{ends} implies
\begin{equation*}
 |\nabla u|=H'(n)+O(e^{-cR}),\qquad
 \alpha=\theta+O(e^{-cR}),\qquad
 \frac{\partial_a u}{|\nabla u|}=-r'(a_*)+O(e^{-cR}).
\end{equation*}
Together with the two sector estimates this proves \eqref{tailsF}.
As $P\downarrow0$ we have $R\to\infty$ by strict positivity of $P$.
Fix $\varepsilon>0$. If $\alpha\le\theta-\varepsilon$, the right
sector is excluded for small $P$. If $\alpha\ge\theta+\varepsilon$,
the upper sector is excluded instead. In either case the strip
$|n|\le L$ is excluded for every fixed $L$ once $P$ is sufficiently
small. Thus, uniformly in the indicated ranges,
\begin{align*}
 \alpha\le\theta-\varepsilon&\ \Longrightarrow\
 n\to+\infty\ \Longrightarrow\ u\to1,\\
 \alpha\ge\theta+\varepsilon&\ \Longrightarrow\
 n\to-\infty\ \Longrightarrow\ u\to-1 .
\end{align*}

\medskip\noindent\emph{Logarithmic derivatives.}
To prove \eqref{tailsP}, we first bound $|D^2u|$ by a multiple
of $|\nabla u|$. By reflection, the bounds in the sectors and on
the strip imply, for large $R$,
\begin{align*}
 |u_y|&\le C(-u_x)\quad&&\text{if }x\sin\theta-|y|\cos\theta+r\ge L-2,\\
 |u_x|&\le C u_y &&\text{if }y\cos\theta-|x|\sin\theta-r\ge L-2.
\end{align*}
These bounds apply throughout $B_1(x,y)$ for points in the original
sectors. We use interior estimates for the Jacobi fields $u_x,u_y$
and Harnack's inequality for the positive field in each sector to obtain
\begin{align*}
 |D^2u(x,y)|&\le C\sup_{B_1(x,y)}(|u_x|+|u_y|)\\
 &\le\begin{cases}
 C\sup_{B_1(x,y)}(-u_x)\le C(-u_x(x,y)) &\text{in the right sector},\\
 C\sup_{B_1(x,y)}u_y\le C u_y(x,y)&\text{in the upper sector}.
 \end{cases}
\end{align*}
On $|n|\le L$ we have $|\nabla u|\ge H'(L)/2$. Hence
\begin{align*}
 \big|\nabla\log|\nabla u|\big|
 &=\frac{|D^2u\,\nabla u|}{|\nabla u|^2}
 \le\frac{|D^2u|}{|\nabla u|}\le C,\\
 \Delta P&=2\nabla\log|\nabla u|\cdot\nabla P,\qquad
 \frac{\sup_{B_2}|\nabla u|}{\inf_{B_2}|\nabla u|}\le e^{4C}
\end{align*}
on balls $B_2$ sufficiently far from the origin. The equation for
$P$ follows from \eqref{pc} and its coefficients are now bounded.
By the interior gradient estimate and Harnack's inequality for the
positive solution $P$,
\begin{equation*}
 |\nabla P(x,y)|\le C\sup_{B_1(x,y)}P\le CP(x,y).
\end{equation*}
For $|\omega|=1$ we integrate along the ray from a fixed sufficiently
large radius $R_0$ to $R\ge R_0$. We obtain
\begin{align*}
 \log P(R\omega)&=\log P(R_0\omega)+\int_{R_0}^R\omega\cdot\nabla\log P(s\omega)\,ds\\
 &\ge\min_{\partial B_{R_0}}\log P-C(R-R_0),\qquad
 P(R\omega)\ge C^{-1}e^{-CR}.
\end{align*}

\medskip\noindent\emph{The derivative of $\sqrt2\,\nabla u/(1-u^2)$.}
The matrix of derivatives is symmetric. Since
$|\nabla u|^2/(1-u^2)^2=1/2-P/(2W(u))$ and $P>0$,
the logarithmic derivative bound implies
\begin{align*}
 D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)
 &=\frac{\sqrt2\,D^2u}{1-u^2}
 +\frac{2\sqrt2\,u\,\nabla u\otimes\nabla u}{(1-u^2)^2},\\
 D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)\frac{\sqrt2\,\nabla u}{1-u^2}
 &=\nabla\left(\frac{|\nabla u|^2}{(1-u^2)^2}\right)
 =-\nabla\left(\frac{P}{2W(u)}\right),\\
 |\nabla\log(1-u^2)|&=\frac{2|u||\nabla u|}{1-u^2}\le\sqrt2,\\
 \left|\nabla\left(\frac{P}{2W(u)}\right)\right|
 &\le\frac{P}{2W(u)}\big(|\nabla\log P|+2|\nabla\log(1-u^2)|\big)
 \le C\frac{P}{2W(u)} .
\end{align*}
Suppose first that $\sqrt2\,|\nabla u|/(1-u^2)\ge1/2$. In an
orthonormal basis with first vector $\nabla u/|\nabla u|$, we can
bound the symmetric matrix in terms of its first column and its trace.
By \eqref{newdefs} of Proposition~\ref{coords},
\begin{align*}
 \left|D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)\right|^2
 &\le3\left|D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)
                     \frac{\nabla u}{|\nabla u|}\right|^2
 +2\left|\operatorname{div}\frac{\sqrt2\,\nabla u}{1-u^2}\right|^2\\
 &\le12\left|\nabla\left(\frac{P}{2W(u)}\right)\right|^2
 +\frac{4u^2P^2}{W(u)^2}\le C\frac{P^2}{W(u)^2}.
\end{align*}
If $\sqrt2\,|\nabla u|/(1-u^2)<1/2$, we use
$|D^2u|\le C|\nabla u|$ directly. In this case,
\begin{align*}
 \left|D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)\right|
 &\le\frac{\sqrt2\,|D^2u|}{1-u^2}
 +\frac{2\sqrt2\,|u||\nabla u|^2}{(1-u^2)^2}\le C,\\
 \frac{P}{2W(u)}&=\frac12-\frac{|\nabla u|^2}{(1-u^2)^2}>\frac38 .
\end{align*}
In both cases $0<W(u)+|\nabla u|^2/2=2W(u)-P\le2W(u)$, proving
\eqref{tailsP}.

\medskip\noindent\emph{The vertical derivative.}
For the last assertion we use $L_u u_y=0$ and $\Delta u=u^3-u$
to compute
\begin{align*}
 &L_u\left(\frac{1-u^2}{\sqrt2}\cos\theta-u_y\right)\\
 &\quad=\left(\sqrt2\,|\nabla u|^2+\sqrt2\,u(u^3-u)
 +(3u^2-1)\frac{1-u^2}{\sqrt2}\right)\cos\theta\\
 &\quad=\sqrt2\left(|\nabla u|^2-\frac{(1-u^2)^2}2\right)\cos\theta
 =-2\sqrt2\,P\cos\theta<0 .
\end{align*}
On $y\cos\theta-|x|\sin\theta-r=L$, Lemma~\ref{ends} implies
\begin{align*}
 \frac{1-u^2}{\sqrt2}\cos\theta-u_y
 &=\left(\frac{1-H(L)^2}{\sqrt2}-H'(L)\right)\cos\theta+O(e^{-cR})
 =O(e^{-cR}).
\end{align*}
We apply the maximum principle with the supersolutions in the upper
sector and then divide by the lower bound for $u_y$ obtained there.
This proves the last assertion, since
\begin{align*}
 \frac{1-u^2}{\sqrt2}\cos\theta-u_y
 &\le C_L e^{-\varepsilon_0 y}
 \sum_\pm e^{-\kappa(y\cos\theta\mp x\sin\theta-r)},\\
 \frac{(1-u^2)\cos\theta}{\sqrt2\,u_y}-1
 &\le C e^{-\varepsilon_0(1-\cos\theta)y}\le Ce^{-cR},\\
 \frac{\sqrt2\,u_y}{1-u^2}&\ge\frac{\cos\theta}{1+Ce^{-cR}} .
\end{align*}
\end{proof}

\subsection{Monotonicity along the level curves of \texorpdfstring{$P$}{P}}

In the coordinates of Proposition~\ref{coords}, we show
that $u(P,\alpha)$ decreases strictly with $\alpha$ for each fixed
$P$. This leads to a lower bound for the vertical derivative on
$\{u\ge0,\ y>0\}$ and to estimates of the center value for small
angles. Subscripts $P,\alpha$ denote derivatives in these coordinates,
while $\nabla u=(u_x,u_y)$.

\begin{lemma}\label{leveleq}
The even extension of $u$ in $\alpha$ with period $\pi$ is smooth
and satisfies $u_\alpha(P,0)=u_\alpha(P,\pi/2)=0$. For $0<P<W(a)$,
\begin{equation}\label{ST}
 \partial_{PP}\int_0^{u(P,\alpha)}\sqrt{2W(v)-2P}\,dv
 +(\partial_{\alpha\alpha}+1)
 \int_0^{u(P,\alpha)}\frac{1}{(2W(v)-2P)^{3/2}}\,dv=0 .
\end{equation}
\end{lemma}
\begin{proof}
Reflection across the open axes gives a smooth extension with
\begin{align*}
 u(P,-\alpha)&=u(P,\alpha)=u(P,\pi-\alpha)=u(P,\alpha+\pi),\\
 u_\alpha(P,0)&=u_\alpha(P,\pi/2)=0 .
\end{align*}
By Proposition~\ref{coords},
\begin{align*}
 \nabla P\cdot\nabla\alpha&=0,\qquad
 |\nabla\alpha|=|\nabla u|^{-2}|\nabla P|,\\
 \nabla u&=u_P\nabla P+u_\alpha\nabla\alpha,\qquad
 \frac{|\nabla u|^2}{|\nabla P|^2}=u_P^2+\frac{u_\alpha^2}{|\nabla u|^4}.
\end{align*}
We use the Jacobian to express $\Delta u$ in divergence form in the
new coordinates. Since $\Delta u=W'(u)$,
\begin{align*}
 dx\,dy&=\frac{|\nabla u|^2}{|\nabla P|^2}\,dP\,d\alpha,\\
 \frac{|\nabla u|^2}{|\nabla P|^2}\Delta u
 &=\partial_P\left(\frac{|\nabla u|^2}{|\nabla P|^2}\nabla P\cdot\nabla u\right)
  +\partial_\alpha\left(\frac{|\nabla u|^2}{|\nabla P|^2}\nabla\alpha\cdot\nabla u\right)\\
 &=\partial_P(|\nabla u|^2u_P)+\partial_\alpha(|\nabla u|^{-2}u_\alpha)\\
 &=W'(u)\left(u_P^2+|\nabla u|^{-4}u_\alpha^2\right).
\end{align*}
To expand the derivatives we use
\begin{align*}
 \partial_P(|\nabla u|^2)&=\partial_P(2W(u)-2P)=2W'(u)u_P-2,\\
 \partial_\alpha(|\nabla u|^{-2})&=-2W'(u)|\nabla u|^{-4}u_\alpha .
\end{align*}
Substitution gives
\begin{equation}\label{ueq}
 |\nabla u|^2u_{PP}-2u_P+W'(u)u_P^2
 +|\nabla u|^{-2}u_{\alpha\alpha}-3W'(u)|\nabla u|^{-4}u_\alpha^2=0 .
\end{equation}
Since $W$ is even and decreases on $(0,1)$, every $v$ between
$0$ and $u(P,\alpha)$ satisfies
\begin{equation*}
 2W(v)-2P\ge2W(u)-2P=|\nabla u|^2>0 .
\end{equation*}
We may therefore differentiate under the integral sign to obtain
\begin{align*}
 \partial_P\int_0^u \sqrt{2W(v)-2P}\,dv
 &=|\nabla u|u_P-\int_0^u\frac{1}{\sqrt{2W(v)-2P}}\,dv,\\
 \partial_{PP}\int_0^u \sqrt{2W(v)-2P}\,dv
 &=|\nabla u|u_{PP}+\frac{W'(u)u_P^2-2u_P}{|\nabla u|}
 -\int_0^u\frac{1}{(2W(v)-2P)^{3/2}}\,dv,\\
 \partial_{\alpha\alpha}\int_0^u\frac{1}{(2W(v)-2P)^{3/2}}\,dv
 &=\partial_\alpha\left(\frac{u_\alpha}{|\nabla u|^3}\right)
 =\frac{u_{\alpha\alpha}}{|\nabla u|^3}
 -\frac{3W'(u)u_\alpha^2}{|\nabla u|^5}.
\end{align*}
We add the last two identities. By \eqref{ueq}, the terms outside
the integrals cancel, which proves \eqref{ST}.
\end{proof}

The two integrands in \eqref{ST} are positive. This allows us to
compare the values of $u$ at different angles on the same level of $P$.

\begin{proposition}\label{levels}
For each fixed $P\in(0,W(a))$,
\begin{equation}\label{strict}
 u_\alpha(P,\alpha)<0\qquad\text{for }0<\alpha<\pi/2 .
\end{equation}
From any point in $\overline Q\setminus\{0\}$ the level curve of $u$
oriented by $(u_y,-u_x)/|\nabla u|$ continues to infinity in $Q$.
Along this curve $P$ decreases strictly, and the portion in $B_R$
has length at most $\sqrt2\,R$.
\end{proposition}

\begin{proof}
\emph{Monotonicity in the angle.}
Let us fix $0<h<\pi/2$. To subtract \eqref{ST} at $\alpha+h$
and $\alpha-h$, we consider the two differences of integrals
\begin{align*}
 F_h(P,\alpha)&=\int_{u(P,\alpha-h)}^{u(P,\alpha+h)}
                  \sqrt{2W(v)-2P}\,dv,\\
 G_h(P,\alpha)&=\int_{u(P,\alpha-h)}^{u(P,\alpha+h)}
                  \frac{1}{(2W(v)-2P)^{3/2}}\,dv .
\end{align*}
Both have the sign of $u(P,\alpha+h)-u(P,\alpha-h)$.
Lemma~\ref{leveleq} implies
\begin{equation*}
 \partial_{PP}F_h+(\partial_{\alpha\alpha}+1)G_h=0 .
\end{equation*}
Since $\{F_h>0\}=\{G_h>0\}$, we can apply Kato's inequality in
each variable separately. In the sense of distributions,
\begin{align*}
 \partial_{PP}(F_h)_++(\partial_{\alpha\alpha}+1)(G_h)_+
 &\ge\mathbf 1_{\{F_h>0\}}
 \big(\partial_{PP}F_h+(\partial_{\alpha\alpha}+1)G_h\big)=0 .
\end{align*}

We test this inequality in $\alpha$ against $\sin(2\alpha)$.
To justify integration up to $0$ and $\pi/2$, let $P$ vary in a
compact subinterval of $(0,W(a))$. By reflection and smoothness,
\begin{equation*}
 |G_h(P,\alpha)|\le C|u(P,\alpha+h)-u(P,\alpha-h)|
 \le C\min\{\alpha,\pi/2-\alpha\}.
\end{equation*}
We use a smooth cutoff within distance $\varepsilon$ of the two
ends of the interval, with derivatives of orders one and two bounded
by $C/\varepsilon$ and $C/\varepsilon^2$, respectively. Since
$\sin(2\alpha)$ vanishes at both ends, the error is bounded by
\begin{equation*}
 \frac C\varepsilon\left(\int_0^\varepsilon+
 \int_{\pi/2-\varepsilon}^{\pi/2}\right)|G_h(P,\alpha)|\,d\alpha
 \le\frac{2C}{\varepsilon}\int_0^\varepsilon\alpha\,d\alpha
 =C\varepsilon .
\end{equation*}
As $-(\partial_{\alpha\alpha}+1)\sin(2\alpha)=3\sin(2\alpha)$,
we obtain
\begin{equation*}
 \frac{d^2}{dP^2}\int_0^{\pi/2}(F_h)_+\sin(2\alpha)\,d\alpha
 \ge3\int_0^{\pi/2}(G_h)_+\sin(2\alpha)\,d\alpha\ge0 .
\end{equation*}
Thus the integral on the left is convex in $P$.

We next compute its two boundary values. By \eqref{pc} and
Lemma~\ref{farlemma}, $\sup_{|(x,y)|\ge\varepsilon}P<W(a)$ for
every $\varepsilon>0$. Hence $u(P,\alpha)\to a$ uniformly in
$\alpha$ as $P\uparrow W(a)$. At the other end, reflection and
\eqref{tailsu} imply
\begin{equation*}
 \lim_{P\downarrow0}u(P,\alpha)=
 \begin{cases}
 1 &\text{if }\operatorname{dist}(\alpha,\pi\mathbb Z)<\theta,\\
 -1 &\text{if }\operatorname{dist}(\alpha,\pi\mathbb Z)>\theta .
 \end{cases}
\end{equation*}
For $0<\alpha,h<\pi/2$ we have
\begin{equation*}
 \operatorname{dist}(\alpha+h,\pi\mathbb Z)
 =\min\{\alpha+h,\pi-\alpha-h\}\ge|\alpha-h|
 =\operatorname{dist}(\alpha-h,\pi\mathbb Z).
\end{equation*}
It follows that $(u(P,\alpha+h)-u(P,\alpha-h))_+\to0$ for almost
every $\alpha$ as $P\downarrow0$. Since
\begin{equation*}
 0\le(F_h)_+\le\frac{(u(P,\alpha+h)-u(P,\alpha-h))_+}{\sqrt2}
 \le\sqrt2 ,
\end{equation*}
bounded convergence shows that the convex integral tends to zero
at both ends of $(0,W(a))$. Being nonnegative, it vanishes throughout.
By continuity and the positivity of $\sin(2\alpha)$ in the interior,
$F_h\le0$. Consequently $u(P,\alpha+h)\le u(P,\alpha-h)$, and we
obtain $u_\alpha\le0$ by letting $h\downarrow0$.

To prove strict monotonicity, we differentiate \eqref{ST} with
respect to $\alpha$. The nonnegative function $-|\nabla u|u_\alpha$
satisfies
\begin{equation*}
 \partial_{PP}(-|\nabla u|u_\alpha)
 +(\partial_{\alpha\alpha}+1)\big[|\nabla u|^{-4}(-|\nabla u|u_\alpha)\big]=0 .
\end{equation*}
On compact substrips of $0<P<W(a)$, $|\nabla u|$ is bounded above
and away from zero. By Harnack's inequality, an interior zero of $u_\alpha$ would
imply $u_\alpha\equiv0$. This
contradicts \eqref{tailsu}, since for $0<\beta<\theta<\gamma<\pi/2$
we have
\begin{equation*}
 \lim_{P\downarrow0}\big(u(P,\beta)-u(P,\gamma)\big)=2 .
\end{equation*}

\medskip\noindent\emph{The level curves of $u$.}
Starting from any point in $\overline Q\setminus\{0\}$, we follow
the vector field $(u_y,-u_x)/|\nabla u|$ and denote arclength by $s$.
By \eqref{norm} and evenness, the vector is $(0,1)$ on the positive
horizontal axis and $(1,0)$ on the positive vertical axis. Thus a
curve starting on either axis enters $Q$. In $Q$ both coordinates
increase, and the vector field is smooth and has unit length.
The curve therefore continues for all $s\ge0$. By \eqref{pc} and
the orthogonality of $\nabla P$ and $\nabla\alpha$, we have in $Q$
\begin{align*}
 \left(\frac{dx}{ds},\frac{dy}{ds}\right)
 &=\frac{(u_y,-u_x)}{|\nabla u|}=(\cos\alpha,\sin\alpha),\qquad
 \frac{du}{ds}=0,\\
 \frac{dP}{ds}&=\frac{u_yP_x-u_xP_y}{|\nabla u|}
 =|\nabla u|\,\nabla u\cdot\nabla\alpha
 =|\nabla u|\,|\nabla\alpha|^2u_\alpha<0 .
\end{align*}
Finally, $\cos\alpha+\sin\alpha\ge1$, so
\begin{equation*}
 x(0)+y(0)+s\le x(s)+y(s)\le\sqrt2\sqrt{x(s)^2+y(s)^2}.
\end{equation*}
The curve tends to infinity, and its length inside $B_R$ is at
most $\sqrt2\,R$.
\end{proof}

We next estimate the direction of $\nabla u$ on the nodal set.
The minimum principle will then extend the resulting lower bound
for $\sqrt2\,u_y/(1-u^2)$ to the region above it.

\begin{lemma}\label{upper}
If $a<0$ and $4\sin\theta\le a^3-3a$, then on $\{u\ge0,\ y>0\}$,
\begin{equation}\label{g}
 \frac{\sqrt2\,u_y}{1-u^2}\ge
 \sqrt{\min\left\{1-(1-a^2)^2,\ 1-\frac{16\sin^2\theta}{(a^3-3a)^2}\right\}} .
\end{equation}
\end{lemma}

\begin{proof}
We differentiate \eqref{ST} in $\alpha$ and integrate against
$\sin\alpha$. By Lemma~\ref{leveleq} and
Proposition~\ref{levels}, $u_\alpha$ vanishes at $0$ and
$\pi/2$ and is negative in between. Hence
$u_{\alpha\alpha}(P,\pi/2)\ge0$, and integration by parts gives
\begin{align*}
 &\frac{d^2}{dP^2}
 \int_0^{\pi/2}(-|\nabla u|u_\alpha)\sin\alpha\,d\alpha\\
 &\quad=\int_0^{\pi/2}\sin\alpha\,(\partial_{\alpha\alpha}+1)
 \left(\frac{u_\alpha}{|\nabla u|^3}\right)\,d\alpha\\
 &\quad=\left[\sin\alpha\,\partial_\alpha\left(\frac{u_\alpha}{|\nabla u|^3}\right)
 -\cos\alpha\,\frac{u_\alpha}{|\nabla u|^3}\right]_0^{\pi/2}
 =\frac{u_{\alpha\alpha}(P,\pi/2)}{|\nabla u(P,\pi/2)|^3}\ge0 .
\end{align*}
To evaluate the integral at the two ends of the interval in $P$,
we integrate by parts once more. By Lemma~\ref{farlemma} and the
uniform convergence to $a$ as $P\uparrow W(a)$, bounded convergence
gives
\begin{align*}
 &\int_0^{\pi/2}(-|\nabla u|u_\alpha)\sin\alpha\,d\alpha
 =\int_0^{\pi/2}\cos\alpha\int_{u(P,\pi/2)}^{u(P,\alpha)}
 \sqrt{2W(v)-2P}\,dv\,d\alpha\\
 &\quad\longrightarrow
 \begin{cases}
 \displaystyle\int_0^\theta\cos\alpha\,d\alpha
 \int_{-1}^1\frac{1-v^2}{\sqrt2}\,dv=\sigma\sin\theta &\text{as }P\downarrow0,\\[4pt]
 0 &\text{as }P\uparrow W(a).
 \end{cases}
\end{align*}
By convexity,
\begin{equation*}
 \int_0^{\pi/2}\sin\alpha\,(-|\nabla u|u_\alpha)\,d\alpha
 \le\sigma\left(1-\frac{P}{W(a)}\right)\sin\theta .
\end{equation*}
Suppose that $u(P,\alpha_*)=0$. Since $\alpha=\pi/2$ corresponds
to the positive horizontal axis, \eqref{norm} implies
$u(P,\pi/2)\le a<0$. Using \eqref{strict} and $W(v)\ge W(a)$
on $[a,0]$, we obtain the lower bound
\begin{align*}
 \int_0^{\pi/2}\sin\alpha\,(-|\nabla u|u_\alpha)\,d\alpha
 &\ge\sin\alpha_*\int_{\alpha_*}^{\pi/2}(-|\nabla u|u_\alpha)\,d\alpha\\
 &=\sin\alpha_*\int_{u(P,\pi/2)}^0\sqrt{2W(v)-2P}\,dv\\
 &\ge\sin\alpha_*\sqrt{1-\frac{P}{W(a)}}\int_a^0\frac{1-v^2}{\sqrt2}\,dv\\
 &=\frac{\sigma(a^3-3a)}4\sin\alpha_*\sqrt{1-\frac{P}{W(a)}} .
\end{align*}
Combining the two bounds, we obtain
\begin{equation}\label{zero}
 \sin\alpha_*\le\frac{4\sin\theta}{a^3-3a}\sqrt{1-\frac P{W(a)}} .
\end{equation}
On $\{u=0,\ y>0\}$, by reflection and \eqref{zero},
\begin{align*}
 \left(\frac{\sqrt2\,u_y}{1-u^2}\right)^2
 &=(1-4P)\cos^2\alpha_*\\
 &\ge (1-4P)\left[1-\frac{16\sin^2\theta}{(a^3-3a)^2}
 \left(1-\frac P{W(a)}\right)\right]\\
 &=\left(1-\frac P{W(a)}\right)
 \left(1-\frac{16\sin^2\theta}{(a^3-3a)^2}\right)
 +\frac P{W(a)}(1-4W(a))\\
 &\quad+\frac{64P\sin^2\theta}{(a^3-3a)^2}\left(1-\frac P{W(a)}\right).
\end{align*}
Since $4W(a)=(1-a^2)^2$, the first two terms on the right form a
convex combination of the two numbers under the minimum in
\eqref{g}, and the last term is nonnegative.
At infinity we use Lemma~\ref{farlemma} in the upper sector and
the estimates on the strip. Since $a^3-3a\le2$, we have
\begin{align*}
 \liminf_{\substack{R\to\infty\\ u\ge0,\ y>0}}\frac{\sqrt2\,u_y}{1-u^2}
 &\ge\cos\theta,\qquad
 \cos^2\theta=1-\sin^2\theta\ge1-\frac{16\sin^2\theta}{(a^3-3a)^2}.
\end{align*}
It remains to exclude a smaller interior value. By \eqref{newdefs}
in Proposition~\ref{coords},
\begin{align*}
 \partial_y\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)
 &=\nabla\left(\frac{\sqrt2\,u_y}{1-u^2}\right),\\
 \Delta\left(\frac{\sqrt2\,u_y}{1-u^2}\right)
 &=\partial_y\operatorname{div}\frac{\sqrt2\,\nabla u}{1-u^2}
 =-\sqrt2\,\partial_y\left[u\left(1-\frac{2|\nabla u|^2}{(1-u^2)^2}\right)\right]\\
 &=-\frac{4\sqrt2\,u_yP}{(1-u^2)^2}
 +\frac{4u}{1-u^2}\nabla u\cdot\nabla\left(\frac{\sqrt2\,u_y}{1-u^2}\right).
\end{align*}
Since $u_yP>0$ for $y>0$, the minimum principle gives \eqref{g}.
\end{proof}

The identity on the vertical axis in Lemma~\ref{hamlemma} relates
the center value to $\cos\theta$. We use \eqref{g} to estimate
the error in replacing $u_y$ there by $(1-u^2)/\sqrt2$.

\begin{lemma}\label{fixeda}
For any normalized solution of the standard Allen--Cahn equation,
\begin{align*}
 a\le-0.92&\quad\Longrightarrow\quad
 \frac{(1+a)^2(2-a)}2<2.4\sin^2\theta,\\
 a\le-0.75&\quad\Longrightarrow\quad
 \frac{(1+a)^2(2-a)}2<4\sin^2\theta .
\end{align*}
\end{lemma}

\begin{proof}
Along the positive vertical axis, $u$ increases from $a$ to $1$.
We complete the square in the identity of Lemma~\ref{hamlemma} and
use $u$ as the variable of integration. In the resulting integrals,
$u_y$ is evaluated on this axis at the corresponding value of $u$.
We obtain
\begin{align*}
 \sigma\cos\theta
 &=\int_0^\infty\left(\tfrac12 u_y^2+\frac{(1-u^2)^2}4\right)(0,y)\,dy\\
 &=\int_0^\infty\left(\frac{1-u^2}{\sqrt2}\,u_y
 +\frac{(1-u^2-\sqrt2\,u_y)^2}4\right)(0,y)\,dy\\
 &=\int_a^1\frac{1-u^2}{\sqrt2}\,du
 +\frac14\int_a^1\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du\\
 &=\frac{\sigma}{4}(1-a)^2(2+a)
 +\frac14\int_a^1\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du .
\end{align*}
Thus
\begin{equation}\label{centerid}
 \frac{2\sin^2\theta}{1+\cos\theta}=2(1-\cos\theta)
 =\frac{(1+a)^2(2-a)}2
 -\frac1{2\sigma}\int_a^1\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du .
\end{equation}

Suppose, to the contrary, that one of the assertions is false.
Since $(1+a)^2(2-a)$ increases for $-1<a<1$, one of the following
two alternatives holds:
\begin{equation}\label{centertest}
 \begin{aligned}
 a\le-0.92,\qquad 4.8\sin^2\theta&\le (1+a)^2(2-a)\le0.08^2\cdot2.92,\\
 a\le-0.75,\qquad 8\sin^2\theta&\le (1+a)^2(2-a)\le0.25^2\cdot2.75 .
 \end{aligned}
\end{equation}
In either case $a^2-a-1>0$, so $2-a<(1-a)^2$. It follows that
\begin{align*}
 \cos\theta&\ge\sqrt{1-0.25^2\cdot2.75/8}>0.98,\\
 a^3-3a&=2-(1+a)^2(2-a)\ge 2-0.25^2\cdot2.75=1.828125,\\
 \frac{16\sin^2\theta}{(a^3-3a)^2}
 &\le\frac{4(1+a)^2(2-a)}{1.2\cdot1.828125^2}
 <(1+a)^2(2-a)\\
 &\le (1+a)^2(1-a)^2=(1-a^2)^2.
\end{align*}
In particular $4\sin\theta<a^3-3a$, and the first term under the
minimum in \eqref{g} is the smaller one. We apply
Lemma~\ref{upper} for $u\ge0$. For $u\le0$ we use
$u_x(0,y)=0$ and $P(0,y)\le W(a)$. On the positive vertical axis
this gives
\begin{align*}
 \frac{\sqrt2\,u_y}{1-u^2}&\ge\sqrt{1-(1-a^2)^2} &&\text{for }0\le u<1,\\
 \frac{\sqrt2\,u_y}{1-u^2}&=\sqrt{1-\frac{4P}{(1-u^2)^2}}
 \ge\sqrt{1-\frac{(1-a^2)^2}{(1-u^2)^2}} &&\text{for }a<u\le0 .
\end{align*}
Both lower bounds lead to upper bounds for the integral in
\eqref{centerid}. Indeed, $P>0$ implies
$0<\sqrt2\,u_y\le1-u^2$ on this axis, so at fixed $u$ we have
\begin{equation*}
 \frac{\partial}{\partial u_y}\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}
 =2-\frac{(1-u^2)^2}{u_y^2}\le0 .
\end{equation*}
For $0\le u<1$ we use the first bound and
$\sqrt2\int_0^1(1-u^2)\,du=\sigma$ to obtain
\begin{equation}\label{Rplus}
 \begin{aligned}
 &\frac{2}{\sigma(1+a)^2(2-a)}\int_0^1\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du\\
 &\quad\le\frac{2(1-\sqrt{1-(1-a^2)^2})^2}{(1+a)^2(2-a)\sqrt{1-(1-a^2)^2}}\\
 &\quad=\frac{2(1+a)^2(1-a)^4}
 {(2-a)\sqrt{1-(1-a^2)^2}(1+\sqrt{1-(1-a^2)^2})^2}.
 \end{aligned}
\end{equation}
For $a<u<0$ we set $1-u^2=(1-a^2)\cosh s$ with $s\ge0$.
The second bound then takes the following form:
\begin{align*}
 \frac{\sqrt2\,u_y}{1-u^2}&\ge\tanh s,\qquad
 du=\frac{(1-a^2)\sinh s}{2\sqrt{1-(1-a^2)\cosh s}}\,ds,\\
 \cosh s\,\sinh s\,\frac{(1-\tanh s)^2}{\tanh s}
 &=(\cosh s-\sinh s)^2=e^{-2s}.
\end{align*}
Consequently
\begin{align*}
 &\frac{2}{\sigma(1+a)^2(2-a)}
 \int_a^0\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du\\
 &\qquad\le\frac{2\sqrt2}{\sigma(1+a)^2(2-a)}
 \int_a^0(1-u^2)\frac{(1-\tanh s)^2}{\tanh s}\,du\\
 &\qquad=\frac{\sqrt2\,(1-a)^2}{\sigma(2-a)}
 \int_0^{\operatorname{arcosh}(1/(1-a^2))}
 \frac{e^{-2s}}{\sqrt{1-(1-a^2)\cosh s}}\,ds .
\end{align*}
To remove the singularity at the upper limit, let $\rho=e^{-\operatorname{arcosh}(1/(1-a^2))}$ and set
$e^{-s}=\rho+(1-\rho)\xi^2$ for $0\le\xi\le1$. Then
\begin{align*}
 \rho&=\frac{1-a^2}{1+\sqrt{1-(1-a^2)^2}}
 \le\frac{1-a^2}{1+|a|}=1+a,\qquad 1-a^2=\frac{2\rho}{1+\rho^2},\\
 1-(1-a^2)\cosh s
 &=\frac{(e^{-s}-\rho)(1-\rho e^{-s})}{e^{-s}(1+\rho^2)},\\
 ds&=-2(1-\rho)\xi e^s\,d\xi .
\end{align*}
Since $1-\rho e^{-s}\ge1-\rho$, we obtain
\begin{align*}
 &\int_0^{\operatorname{arcosh}(1/(1-a^2))}
 \frac{e^{-2s}}{\sqrt{1-(1-a^2)\cosh s}}\,ds
 \\ &\qquad=2\sqrt{1+\rho^2}\int_0^1
 \big(\rho+(1-\rho)\xi^2\big)^{3/2}\sqrt{\frac{1-\rho}{1-\rho(\rho+(1-\rho)\xi^2)}}\,d\xi\\
 &\qquad\le2\sqrt{1+\rho^2}\int_0^1(\rho+(1-\rho)\xi^2)^{3/2}\,d\xi .
\end{align*}
By the inequality of Cauchy and Schwarz,
\begin{align*}
 &\left(\int_0^1(\rho+(1-\rho)\xi^2)^{3/2}\,d\xi\right)^2\\
 &\quad\le\int_0^1(\rho+(1-\rho)\xi^2)\,d\xi
 \int_0^1(\rho+(1-\rho)\xi^2)^2\,d\xi\\
 &\quad=\left(\rho+\frac{1-\rho}3\right)
 \left(\rho^2+\frac{2\rho(1-\rho)}3+\frac{(1-\rho)^2}5\right)
 =\frac{(1+2\rho)(3+4\rho+8\rho^2)}{45}.
\end{align*}
Since $\sigma=2\sqrt2/3$ and $\rho\le1+a$,
\begin{equation}\label{Rminus}
 \begin{aligned}
 &\frac{2}{\sigma(1+a)^2(2-a)}\int_a^0\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du\\
 &\quad\le\frac{3(1-a)^2}{2-a}
 \sqrt{\frac{(1+(1+a)^2)(3+2a)(3+4(1+a)+8(1+a)^2)}{45}} .
 \end{aligned}
\end{equation}
We now check that for $0<1+a\le0.25$ the right sides of \eqref{Rplus} and
\eqref{Rminus} increase with $a$. In the last expression
in \eqref{Rplus} the numerator increases and the denominator
decreases, since
\begin{align*}
 \frac{d}{da}\big((1+a)^2(1-a)^4\big)
 &=-2(1+a)(1-a)^3(1+3a)>0,\\
 \frac{d}{da}\sqrt{1-(1-a^2)^2}
 &=\frac{2a(1-a^2)}{\sqrt{1-(1-a^2)^2}}<0 .
\end{align*}
For \eqref{Rminus} the logarithmic derivative satisfies
\begin{align*}
 &-\frac2{1-a}+\frac1{2-a}+\frac{1+a}{1+(1+a)^2}
 +\frac1{3+2a}+\frac{2+8(1+a)}{3+4(1+a)+8(1+a)^2}\\
 &\quad\ge-\frac{20}{17}+\frac13+\frac1{1.6}+\frac2{4.92}>0 .
\end{align*}
We evaluate these bounds at $a=-0.92$ and $a=-0.75$, using
\begin{equation*}
 1-(1-0.92^2)^2>0.9881^2,\qquad 1-(1-0.75^2)^2>0.8992^2 .
\end{equation*}
Adding \eqref{Rplus} and \eqref{Rminus}, we obtain
\begin{align*}
 &\frac{2}{\sigma(1+a)^2(2-a)}
 \int_a^1\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du\\
 &\quad<\begin{cases}
 0.016+1.121=1.137 &\text{if }a\le-0.92,\\
 0.132+1.334=1.466 &\text{if }a\le-0.75.
 \end{cases}
\end{align*}
By \eqref{centerid} and $\cos\theta>0.98$,
\begin{align*}
 &\frac{(1+a)^2(2-a)}{4\sin^2\theta}\\
 &\quad=\left[(1+\cos\theta)\left(1-\frac1{\sigma(1+a)^2(2-a)}
      \int_a^1\frac{(1-u^2-\sqrt2\,u_y)^2}{u_y}\,du\right)\right]^{-1}\\
 &\quad<\begin{cases}
 [1.98(1-1.137/2)]^{-1}<1.18<1.2 &\text{if }a\le-0.92,\\
 [1.98(1-1.466/2)]^{-1}<1.90<2 &\text{if }a\le-0.75.
 \end{cases}
\end{align*}
Both alternatives in \eqref{centertest} are impossible.
\end{proof}

Up to the first critical point, the monotonicity of $\theta(a)$
allows us to replace the conditions on $a$ in
Lemma~\ref{fixeda} by conditions on the angle.

\begin{proposition}\label{bounda}
For $-1<a\le a_*$,
\begin{equation}\label{centerbds}
 \begin{aligned}
 2\sin^2\theta\le0.006&\quad\Longrightarrow\quad a<-0.92,\quad
 \frac{(1+a)^2(2-a)}2<2.4\sin^2\theta,\\
 2\sin^2\theta\le0.04&\quad\Longrightarrow\quad a<-0.75,\quad
 \frac{(1+a)^2(2-a)}2<4\sin^2\theta .
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
By Proposition~\ref{center}, $2\sin^2\theta(a)$ tends to zero
as $a\downarrow-1$ and equals one at $a=0$. By
Proposition~\ref{jacdet}, it is strictly increasing on $(-1,a_*]$,
since
\begin{equation*}
 \frac{d}{da}(2\sin^2\theta(a))
 =4\sin\theta\cos\theta\,\theta'(a)>0\qquad\text{for }-1<a<a_* .
\end{equation*}
In particular $2\sin^2\theta(a)\le0.04$ implies $a<0$ in this
interval. Using Lemma~\ref{fixeda} at $-0.92$ and $-0.75$,
respectively, we obtain
\begin{align*}
 a\ge-0.92&\ \Longrightarrow\
 2\sin^2\theta(a)\ge 2\sin^2\theta(-0.92)
 >\frac{0.08^2\cdot 2.92}{2.4}>0.006,\\
 a\ge-0.75&\ \Longrightarrow\
 2\sin^2\theta(a)\ge 2\sin^2\theta(-0.75)
 >\frac{0.25^2\cdot 2.75}{4}>0.04 .
\end{align*}
Thus each bound on the angle in \eqref{centerbds} places $a$
in the corresponding range of Lemma~\ref{fixeda}. A
second application of that lemma at $a$ completes the proof.
\end{proof}

\section{The angle map for the standard Allen--Cahn equation}\label{standard}

We use the stress tensor to turn the monotonicity formula of Section~\ref{geometry} into a positive solution of an auxiliary linear equation. Estimates on the original plane and Green's identity will rule out such a solution and complete the proof of Theorem~\ref{main}.

\subsection{Coordinates from the stress tensor and a positive solution}

We continue to assume that $W=W_0$. Two integrals of the stress tensor
define coordinates $(X,Y)$ in which the gradient of $(3u-u^3)/2$
has norm less than one. If $\theta'$ has a first zero $a_*$ in
$(-1,0]$, we use the variation of these coordinates to construct a
positive solution of an auxiliary linear equation. Green's identity
then reduces the proof of Theorem~\ref{main} to finding a function
that satisfies three inequalities in the upper half plane.

Following Smyrnelis \cite[Section 4]{Smyrnelis}, we integrate the
stress tensor of a normalized solution $u$. We choose the constants
of integration so that $X(0,y)=Y(x,0)=0$:
\begin{align}
 X(x,y)&=\frac{2}{\sigma}\int_0^x(P+u_x^2)(s,y)\,ds,\notag\\
 Y(x,y)&=\frac{2}{\sigma}\int_0^y(P+u_y^2)(x,s)\,ds.
 \label{stressXY}
\end{align}
For $-1\le t\le1$, let us denote the normalized primitive by
\begin{equation*}
 F(t)=\frac{2}{\sigma}\int_{-1}^t\sqrt{2W(v)}\,dv
     =\frac{(1+t)^2(2-t)}2=1+\frac{3t-t^3}2.
\end{equation*}
In particular, $F(-t)=2-F(t)$.

\begin{lemma}\label{stress}
On $\R^2$ we have
\begin{align*}
 \tfrac\sigma2 D(X,Y)&=P I+\nabla u\otimes\nabla u,\qquad
 \tfrac\sigma2\Delta(X,Y)=2W'(u)\nabla u,\\
 \tfrac\sigma2 D(X,Y)\nabla u&=(2W(u)-P)\nabla u,\qquad
 \tfrac{\sigma^2}4|D(X,Y)|^2=P^2+(2W(u)-P)^2,\\
 \operatorname{sgn}X&=\operatorname{sgn}x,\quad
 \operatorname{sgn}Y=\operatorname{sgn}y,\quad
 |X|\le2\sin\theta,\quad |Y|\le2\cos\theta .
\end{align*}
As $R\to\infty$ in the closed first quadrant,
\begin{equation}\label{edge}
 X=F(-u)\sin\theta+O(e^{-cR}),\qquad
 Y=F(u)\cos\theta+O(e^{-cR}).
\end{equation}
\end{lemma}

\begin{proof}
By the two divergence identities in Lemma~\ref{hamlemma} and the
symmetries of $u$, differentiation of \eqref{stressXY} gives
\begin{equation*}
 \frac{\sigma}{2}X_y=u_xu_y=\frac{\sigma}{2}Y_x,\qquad
 \frac{\sigma}{2}D(X,Y)=P I+\nabla u\otimes\nabla u .
\end{equation*}
The eigenvalues of $\tfrac{\sigma}{2}D(X,Y)$ are $P$ and
$P+|\nabla u|^2=2W(u)-P$, the latter corresponding to $\nabla u$
wherever $\nabla u\ne0$. This proves the two identities for
$D(X,Y)\nabla u$ and $|D(X,Y)|^2$. Taking the divergence
of each row and using $\Delta u=W'(u)$, we obtain
\begin{equation*}
 \frac{\sigma}{2}\Delta(X,Y)
 =\nabla P+D^2u\,\nabla u+(\Delta u)\nabla u=2W'(u)\nabla u.
\end{equation*}
Since $P>0$, both $X_x$ and $Y_y$ are positive. By Lemma~\ref{hamlemma},
$X(+\infty,y)=2\sin\theta$ and $Y(x,+\infty)=2\cos\theta$.
The signs and bounds follow by symmetry.

To prove \eqref{edge}, we use Lemma~\ref{ends} in the closed
first quadrant. With $n=-x\sin\theta+y\cos\theta-r$, we have
\begin{align*}
 |u-H(n)|+|\nabla u-H'(n)(-\sin\theta,\cos\theta)|&\le Ce^{-cR},\\
 \left|P+u_x^2-\sin^2\theta\,H'(n)^2\right|
 +\left|P+u_y^2-\cos^2\theta\,H'(n)^2\right|&\le Ce^{-cR}.
\end{align*}
The errors remain exponentially small after integration since
\begin{equation*}
 \int_x^\infty e^{-c\sqrt{s^2+y^2}}\,ds
 \le \frac{\sqrt2}{c}e^{-c(x+y)/\sqrt2},
\end{equation*}
and the same bound holds with $x$ and $y$ interchanged. Using
$H'=(1-H^2)/\sqrt2$ and $\sigma=2\sqrt2/3$, we find
\begin{align*}
 2\sin\theta-X
 &=\frac{2\sin\theta}{\sigma}\int_{-\infty}^n H'(s)^2\,ds+O(e^{-c'R})
 =F(u)\sin\theta+O(e^{-c'R}),\\
 2\cos\theta-Y
 &=\frac{2\cos\theta}{\sigma}\int_n^\infty H'(s)^2\,ds+O(e^{-c'R})
 =F(-u)\cos\theta+O(e^{-c'R}).
\end{align*}
This proves \eqref{edge}.
\end{proof}

We next bound $X^2+Y^2$ and $Y$ from below in terms of $F(u)$.

\begin{lemma}\label{bounds}
The map $(X,Y)$ is a diffeomorphism of $\R^2$ onto a convex domain.
In these coordinates,
\begin{equation*}
 \nabla_{X,Y}F(u)=\frac{(1-u^2)\nabla u}{\sqrt2\,(2W(u)-P)},\qquad
 |\nabla_{X,Y}F(u)|^2=1-\frac{P^2}{(2W(u)-P)^2}.
\end{equation*}
On $\R^2$,
\begin{equation}\label{radius}
 X^2+Y^2\ge\max\{0,F(u)^2-4\sin^2\theta,F(-u)^2-4\cos^2\theta\}.
\end{equation}
For $y\ge0$,
\begin{equation}\label{Ylower}
 Y\ge F(u)-F(a).
\end{equation}
\end{lemma}

\begin{proof}
The matrix $D(X,Y)$ is positive definite. To see that the map is
injective, let $b\in\R^2$, $|\omega|=1$ and $R>0$. By
Lemma~\ref{stress},
\begin{align*}
 &\frac{\sigma}{2}\big((X,Y)(b+R\omega)-(X,Y)(b)\big)\cdot\omega\\
 &\quad=\int_0^R\big[P+(\nabla u\cdot\omega)^2\big](b+s\omega)\,ds
 \ge\min\{R,1\}\min_{\overline B_1(b)}P>0 .
\end{align*}
As $|(X,Y)|\le2$, for $|z-b|\ge1$ it follows that
\begin{align*}
 \big((X,Y)(z)-(X,Y)(b)\big)\cdot z
 &\ge\frac{2|z-b|}{\sigma}\min_{\overline B_1(b)}P-4|b|
 \xrightarrow{|z|\to\infty}+\infty .
\end{align*}
Now fix $b,c\in\R^2$. To prove convexity we seek a point $z(s)$ with
\begin{equation*}
 (X,Y)(z(s))=(1-s)(X,Y)(b)+s(X,Y)(c),\qquad 0\le s\le1 .
\end{equation*}
For any such point, the convex combination of the preceding scalar
products for $b$ and $c$, with weights $1-s$ and $s$, is zero.
Thus $|z(s)|$ is bounded uniformly in $s$ by a constant depending
on $b,c$. The set of $s$ for which a solution exists is therefore
closed in $[0,1]$. It contains $0$ and is open in $[0,1]$ by the
inverse function theorem, which proves the assertion.

Since $D(X,Y)$ is symmetric and $\nabla u$ is an eigenvector away
from the origin, the chain rule and Lemma~\ref{stress} imply
\begin{equation*}
 D(X,Y)\nabla_{X,Y}F(u)=\nabla F(u)=\tfrac32(1-u^2)\nabla u,\qquad
 \nabla_{X,Y}F(u)=\frac{(1-u^2)\nabla u}{\sqrt2\,(2W(u)-P)} .
\end{equation*}
The identities hold also at the origin. Squaring the last expression
and using $|\nabla u|^2=2W(u)-2P$, we obtain the stated formula
for the squared norm. In particular, $|\nabla_{X,Y}F(u)|<1$.
Integration along the segment from $(X,Y)(b)$ to $(X,Y)(c)$ shows that
\begin{equation*}
 |F(u(c))-F(u(b))|^2\le (X(c)-X(b))^2+(Y(c)-Y(b))^2.
\end{equation*}
Let $b=(x,y)$ lie in the closed first quadrant. As $c$ tends to
infinity along the positive horizontal and vertical axes, $u(c)$ tends
to $-1$ and $1$, respectively. By Lemma~\ref{stress},
\begin{equation*}
 F(u)^2\le (X-2\sin\theta)^2+Y^2,\qquad
 F(-u)^2\le X^2+(Y-2\cos\theta)^2.
\end{equation*}
Here $X,Y\ge0$, so \eqref{radius} follows in the first quadrant
and hence on the plane by reflection.

For \eqref{Ylower}, take $b=0$ and $c=(x,y)$ with $y\ge0$.
For $s>0$, the first coordinate of $z(s)$ has the sign of $X(x,y)$
and the second is nonnegative. Thus $u_x(z(s))X(x,y)\le0$. Since the
second component of $\nabla_{X,Y}F(u)$ is at most one and $Y(x,y)\ge0$,
\begin{equation*}
 F(u)-F(a)=\int_0^1 \big[\nabla_{X,Y}F(u)\big]_{z(s)}
                          \cdot(X,Y)(x,y)\,ds\le Y(x,y).
\end{equation*}
\end{proof}

\medskip\noindent\emph{The auxiliary equation.}
We return to the variables $(x,y)$. Since $P>0$ on $\R^2$, the
operator
\begin{equation*}
 \mathcal L=\Delta+1-3u^2+2\Delta\log P
\end{equation*}
has smooth coefficients. The following identities will allow us to
apply $\mathcal L$ to functions of the form $v/P$.

\begin{lemma}\label{operator}
For $v\in C^2(\R^2)$,
\begin{align}
 \Delta P&=2\det D^2u,\qquad 2D^2u\,\nabla P=\Delta P\,\nabla u,\notag\\
 2|\nabla P|^2&=2(u^3-u)\nabla P\cdot\nabla u-|\nabla u|^2\Delta P,\label{graph}\\
 P^2\mathcal L(v/P)&=P(\Delta+1-3u^2)v-2\nabla P\cdot\nabla v+v\Delta P .
 \label{linear}
\end{align}
\end{lemma}
\begin{proof}
The first two identities are part of Lemma~\ref{hamlemma}.
Taking the scalar product of $\nabla P=(\Delta u\,I-D^2u)\nabla u$
with $\nabla P$ proves \eqref{graph}:
\begin{align*}
 |\nabla P|^2
 &=(u^3-u)\nabla u\cdot\nabla P-\nabla u\cdot D^2u\,\nabla P\\
 &=(u^3-u)\nabla u\cdot\nabla P-\tfrac12|\nabla u|^2\Delta P .
\end{align*}
The quotient formula follows by adding $P(1-3u^2)v$ to the sum of
\begin{align*}
 P^2\Delta(v/P)&=P\Delta v-2\nabla P\cdot\nabla v-v\Delta P
                   +2v|\nabla P|^2/P,\\
 2Pv\Delta\log P&=2v\Delta P-2v|\nabla P|^2/P .
\end{align*}
\end{proof}

Suppose now that $a_*$ is the first zero of $\theta'$ in $(-1,0]$.
We differentiate at fixed $(x,y)$ and evaluate the derivatives at
$a=a_*$. To relate the variation of $(X,Y)$ to the Jacobi field
$\partial_a u$, we introduce the vector field
\begin{equation*}
 V=\frac{\sigma}{2}\partial_a(X,Y)-(\partial_a u)\nabla u.
\end{equation*}

\begin{proposition}\label{possol}
At $a=a_*$, the function
\begin{equation*}
 \xi=\partial_a u-\frac{V\cdot\nabla u}{P}
\end{equation*}
is even in both variables and satisfies
\begin{equation*}
 \xi>0,\qquad \xi(0,0)=1,\qquad \mathcal L\xi=0,\qquad
 |\xi|+|\nabla\xi|\le C(1-u^2)e^{-cR}\qquad\text{in }\R^2 .
\end{equation*}
\end{proposition}

\begin{proof}
\emph{The variation of the coordinates.}
We differentiate \eqref{stressXY} and integrate by parts. Since $u_x(0,y)=u_y(x,0)=0$
and $\Delta u=u^3-u$, the two components of $V$ are
\begin{align*}
 V_1&=\int_0^x(u_{yy}\partial_a u-u_y\partial_a u_y)(s,y)\,ds,\\
 V_2&=\int_0^y(u_{xx}\partial_a u-u_x\partial_a u_x)(x,s)\,ds.
\end{align*}
These formulas show that $\xi$ is even in each variable and that
$\xi(0,0)=\partial_a u(0,0)=1$. Differentiating the matrix identity
of Lemma~\ref{stress} with respect to $a$ and subtracting
$D((\partial_a u)\nabla u)$, we find
\begin{equation}\label{Dder}
 DV
 =\begin{pmatrix}
  u_{yy}\partial_a u-u_y\partial_a u_y & u_y\partial_a u_x-u_{xy}\partial_a u\\
  u_x\partial_a u_y-u_{xy}\partial_a u & u_{xx}\partial_a u-u_x\partial_a u_x
 \end{pmatrix}.
\end{equation}
At $a_*$ we have $\theta'(a_*)=0$. The leading terms in every entry
of $DV$ cancel by Lemma~\ref{ends}. Indeed, in the closed first
quadrant, for $i,j\in\{x,y\}$,
\begin{align*}
 u_j\partial_a u_i-u_{ij}\partial_a u
 &=-r'(a_*)\big(H'H''-H''H'\big)(n)\,\partial_i n\,\partial_j n+O(e^{-cR})
 =O(e^{-cR}).
\end{align*}
By reflection, the same estimate holds on the plane. Since $V(-z)=-V(z)$,
integration along a semicircle of radius $R=|z|$ shows that
\begin{equation*}
 2|V(z)|\le\pi R\sup_{\partial B_R}|DV|\le CR e^{-cR}.
\end{equation*}
We shall also use the following consequence of \eqref{Dder}:
\begin{equation*}
 (DV)^T\nabla u=(\partial_a u)\binom{u_xu_{yy}-u_yu_{xy}}{u_yu_{xx}-u_xu_{xy}}
 =(\partial_a u)\nabla P.
\end{equation*}

\smallskip
\noindent\emph{Positivity and decay.}
In the closed first quadrant away from the origin, we fix $\alpha$
and vary $P$. By Proposition~\ref{coords},
$\partial_P=|\nabla P|^{-2}\nabla P\cdot\nabla$ and
$\nabla u/|\nabla u|=(-\sin\alpha,\cos\alpha)$ is constant along this
curve. Hence
\begin{equation*}
 \partial_P\left(V\cdot\frac{\nabla u}{|\nabla u|}\right)
 =\frac{\nabla P\cdot(DV)^T\nabla u}{|\nabla P|^2|\nabla u|}
 =\frac{\partial_a u}{|\nabla u|}.
\end{equation*}
As $P\downarrow0$, we have $R\to\infty$, $V\to0$, and the quotient
on the right is bounded by Lemma~\ref{farlemma}. We may therefore
integrate from $0$ to $P$ to obtain
\begin{equation*}
 V\cdot\frac{\nabla u}{|\nabla u|}
 =\int_0^P\left(\frac{\partial_a u}{|\nabla u|}\right)(v,\alpha)\,dv.
\end{equation*}

The sign of the determinant in Proposition~\ref{jacdet} implies
that this integrand is strictly increasing in $v$. Indeed, we expand
the determinant along its last column and use
$D^2u\,\nabla P=(\det D^2u)\nabla u$ from Lemma~\ref{operator}:
\begin{align}
 0&<\det\begin{pmatrix}
 -u_x&u_y&\partial_a u\\ -u_{xx}&u_{xy}&\partial_a u_x\\-u_{xy}&u_{yy}&\partial_a u_y
 \end{pmatrix}\notag\\
 &=(\partial_a u_x)(u_xu_{yy}-u_yu_{xy})+(\partial_a u_y)(u_yu_{xx}-u_xu_{xy})
     -(\partial_a u)(u_{xx}u_{yy}-u_{xy}^2)\notag\\
 &=\nabla P\cdot\nabla\partial_a u
      -\frac{\partial_a u}{|\nabla u|^2}\nabla P\cdot D^2u\,\nabla u
 =|\nabla u|\,|\nabla P|^2\,\partial_P\left(\frac{\partial_a u}{|\nabla u|}\right).
 \label{FP}
\end{align}
Thus the quotient at $P$ is strictly larger than its mean on $(0,P)$.
By \eqref{FP} and the definition of $\xi$,
\begin{align}
 \xi&=\partial_a u-\frac{|\nabla u|}{P}
         \int_0^P\left(\frac{\partial_a u}{|\nabla u|}\right)(v,\alpha)\,dv\notag\\
 &=\frac{|\nabla u|}P\int_0^P\left[
  \left(\frac{\partial_a u}{|\nabla u|}\right)(P,\alpha)
       -\left(\frac{\partial_a u}{|\nabla u|}\right)(v,\alpha)
 \right]\,dv>0 .\label{average}
\end{align}
This proves positivity everywhere by evenness and the value at the
origin. To estimate the difference in \eqref{average}, we use both
bounds on $P$ and the expansion for $\partial_a u/|\nabla u|$ from
Lemma~\ref{farlemma}. At the point with coordinates $(v,\alpha)$,
for small $v>0$,
\begin{align*}
 C_0^{-1}e^{-C_0 R}\le v
 &\quad\Longrightarrow\quad e^{-c_0 R}\le(C_0 v)^{c_0/C_0},\\
 \left|\left(\frac{\partial_a u}{|\nabla u|}\right)(v,\alpha)
 +r'(a_*)\max\left\{\frac{\sin\alpha}{\sin\theta},
                     \frac{\cos\alpha}{\cos\theta}\right\}\right|
 &\le C v^{c_0/C_0}.
\end{align*}
The leading term depends only on $\alpha$, so it cancels in
\eqref{average}. Since $\sqrt2|\nabla u|\le1-u^2$ and
$P\le Ce^{-cR}$, for $R$ large we conclude that
\begin{align}
 0<\xi
 &\le\frac{C|\nabla u|}P\int_0^P(P^{c_0/C_0}+v^{c_0/C_0})\,dv\notag\\
 &\le C\frac{1-u^2}{\sqrt2}\left(1+\frac{C_0}{C_0+c_0}\right)P^{c_0/C_0}
 \le C(1-u^2)e^{-cR} .\label{xi}
\end{align}

\smallskip
\noindent\emph{The equation and the gradient bound.}
We differentiate $\frac{\sigma}{2}\Delta(X,Y)=2(u^3-u)\nabla u$
with respect to $a$. Since $\Delta\partial_a u=(3u^2-1)\partial_a u$,
\begin{align*}
 \frac\sigma2\Delta\partial_a(X,Y)
 &=2(3u^2-1)(\partial_a u)\nabla u+2(u^3-u)\nabla\partial_a u,\\
 \Delta((\partial_a u)\nabla u)
 &=2(3u^2-1)(\partial_a u)\nabla u+2D^2u\,\nabla\partial_a u,\\
 \nabla u\cdot\Delta V&=2\nabla P\cdot\nabla\partial_a u.
\end{align*}
For the product rule applied to $V\cdot\nabla u$, we use
\eqref{Dder} and Lemma~\ref{operator} to compute
\begin{align*}
 \sum_{i,j=1}^2 u_{ij}\,\partial_i V_j
 &=2(\partial_a u)\det D^2u-\nabla P\cdot\nabla\partial_a u\\
 &=(\partial_a u)\Delta P-\nabla P\cdot\nabla\partial_a u.
\end{align*}
Here $x_1=x$ and $x_2=y$. Since $P(\partial_a u-\xi)=V\cdot\nabla u$,
we can use $(DV)^T\nabla u=(\partial_a u)\nabla P$ and
$2D^2u\,\nabla P=\Delta P\,\nabla u$ to obtain
\begin{align*}
 \nabla\big(P(\partial_a u-\xi)\big)&=(\partial_a u)\nabla P+D^2u\,V,\\
 2\nabla P\cdot\nabla\big(P(\partial_a u-\xi)\big)
 &=2(\partial_a u)|\nabla P|^2+P(\partial_a u-\xi)\Delta P,\\
 (\Delta+1-3u^2)\big(P(\partial_a u-\xi)\big)
 &=2\nabla P\cdot\nabla\partial_a u
   +2\big((\partial_a u)\Delta P-\nabla P\cdot\nabla\partial_a u\big)\\
 &=2(\partial_a u)\Delta P .
\end{align*}
We now apply \eqref{linear} to $v=P(\partial_a u-\xi)$ and use
$L_u\partial_a u=0$. The terms involving $\Delta P$ and $|\nabla P|^2$
cancel:
\begin{align}
 P^2\mathcal L\xi
 &=P^2\mathcal L\partial_a u-P^2\mathcal L(\partial_a u-\xi)\notag\\
 &=2(\partial_a u)(P\Delta P-|\nabla P|^2)-2P(\partial_a u)\Delta P
   +2(\partial_a u)|\nabla P|^2=0 .\label{simpleV}
\end{align}

For $|z|$ large, Proposition~\ref{coords},
Lemma~\ref{farlemma} and $\sqrt2|\nabla u|\le1-u^2$ imply
\begin{align*}
 |\Delta\log P|
 &=\big|2\nabla\log|\nabla u|\cdot\nabla\log P-|\nabla\log P|^2\big|\le C,\\
 |\nabla\log(1-u^2)|&=\frac{2|u||\nabla u|}{1-u^2}\le\sqrt2,\qquad
 \sup_{B_1(z)}(1-u^2)\le e^{\sqrt2}(1-u(z)^2).
\end{align*}
We apply the interior $W^{2,p}$ estimate to $\mathcal L\xi=0$
from \eqref{simpleV}, with $p>2$. By Sobolev embedding and \eqref{xi},
\begin{equation*}
 |\xi(z)|+|\nabla\xi(z)|\le C\|\xi\|_{W^{2,p}(B_{1/2}(z))}
 \le C\sup_{B_1(z)}|\xi|\le C(1-u(z)^2)e^{-c|z|}.
\end{equation*}
Enlarging $C$ on a fixed disk completes the proof.
\end{proof}

The factor $1-u^2$ in this decay estimate allows us to test the
equation for $\xi$ against functions that grow like $(1+R)/(1-u^2)$.

\begin{lemma}\label{green}
At $a=a_*$ the following conditions on a function
$w\in C^2(\{y\ge0\})$ are incompatible:
\begin{align}
 \mathcal Lw&>0\quad\text{for }y>0,\qquad w_y(x,0)\ge0,\label{Jreq}\\
 |w|+|\nabla w|&\le C(1+R)/(1-u^2)\quad\text{for }R\ge1.\label{Jgrowth}
\end{align}
\end{lemma}

\begin{proof}
Suppose $w$ satisfies \eqref{Jreq} and \eqref{Jgrowth}.
Let $\xi$ be the solution in Proposition~\ref{possol}.
Since $\mathcal L\xi=0$ and $\xi_y(x,0)=0$, Green's identity on the
upper half disk of radius $R>1$ implies
\begin{align*}
 0<\int_{B_1\cap\{y>0\}}\xi\mathcal Lw\,dx\,dy
 &\le\int_{B_R\cap\{y>0\}}(\xi\mathcal Lw-w\mathcal L\xi)\,dx\,dy\\
 &=\int_{\partial B_R\cap\{y>0\}}(\xi w_\nu-w\xi_\nu)\,ds
                       -\int_{-R}^R\xi(x,0)w_y(x,0)\,dx\\
 &\le CR(1+R)e^{-cR}\longrightarrow0 .
\end{align*}
Here $\nu$ is the outward unit normal. The last estimate follows from
$w_y(x,0)\ge0$, \eqref{Jgrowth} and the decay of $\xi$ and $\nabla\xi$.
This contradicts the strict positivity of the first integral.
\end{proof}

\subsection{A bound for the vertical derivative}

For small angles we need a lower bound on $Y$ that vanishes on
$y=0$. We obtain it by estimating a multiple of $u_y$ on the region
where $u\le0$. The estimate will also determine the sign of a boundary
derivative.

\begin{lemma}
Let $u$ be a normalized solution for $W_0$ with $a<0$. Wherever
$y\ge0$ and $u\le0$,
\begin{equation}\label{vertest}
 Y\ge\left(F(u)-\frac{2F(a)(1+u)}{2-u}\right)\frac{\sqrt2\,u_y}{1-u^2}.
\end{equation}
\end{lemma}

\begin{proof}
After multiplication by $\sqrt2$, inequality \eqref{vertest}
takes the form $\sqrt2\,Y-h(u)u_y\ge0$, where
\begin{equation*}
 h(u)=\frac{(1+u)(2-u)^2-4F(a)}{(1-u)(2-u)}
     =u+\frac{2-4F(a)}{1-u}+\frac{4F(a)}{2-u}.
\end{equation*}
We first examine the boundary of $\{y\ge0,\ u\le0\}$. On $y=0$,
both $Y$ and $u_y$ vanish. Since $F(a)<1$, we deduce from
\eqref{Ylower} and $\sqrt2\,u_y\le1$ that on $u=0$,
\begin{equation*}
 Y-(1-F(a))\sqrt2\,u_y\ge(1-F(a))(1-\sqrt2\,u_y)\ge0.
\end{equation*}
As $u\to-1$, we have $h(u)u_y\to0$ since $h$ is bounded and
$0\le\sqrt2\,u_y\le1-u^2$. Also $Y\ge0$. For each $c>0$, on
$-1+c\le u\le0$, Lemma~\ref{ends}, \eqref{edge} and reflection
imply that as $R\to\infty$,
\begin{equation*}
 \frac{\sqrt2\,u_y}{1-u^2}=\cos\theta+o(1),\qquad
 \sqrt2\,Y-h(u)u_y=\frac{2\sqrt2 F(a)(1+u)}{2-u}\cos\theta+o(1).
\end{equation*}

A negative infimum would therefore be attained at an interior point
with $-1<u<0$, $u_y>0$ and $h(u)>0$. At this point, the gradient of
$\sqrt2\,Y-h(u)u_y$ vanishes. By Lemma~\ref{stress} and
$\sigma=2\sqrt2/3$,
\begin{align*}
 \sqrt2\,\nabla Y&=(0,3P)+3u_y\nabla u,\qquad
 \sqrt2\,\Delta Y=6(u^3-u)u_y,\\
 h(u)\nabla u_y&=(0,3P)+(3-h'(u))u_y\nabla u .
\end{align*}
Since $\Delta u_y=(3u^2-1)u_y$, the second derivative test implies
\begin{align*}
 0&\le\frac1{u_y}\Delta\big[\sqrt2\,Y-h(u)u_y\big]\\
 &=(6-h'(u))(u^3-u)-(3u^2-1)h(u)
    -2h'(u)\frac{\nabla u\cdot\nabla u_y}{u_y}-h''(u)|\nabla u|^2 .
\end{align*}
To collect the coefficients of $P$ and $|\nabla u|^2$, we use
\begin{equation*}
 h(u)\frac{\nabla u\cdot\nabla u_y}{u_y}
 =3P+(3-h'(u))|\nabla u|^2,\qquad 1=\frac{4P+2|\nabla u|^2}{(1-u^2)^2}.
\end{equation*}
All denominators are positive. Substituting the expression for $h$
and multiplying through, we obtain
\begin{align*}
 0&\le\frac{(2-u)^3(1-u^2)^2}{4u_y}
       \big((1+u)(2-u)^2-4F(a)\big)\Delta\big[\sqrt2\,Y-h(u)u_y\big]\\
 &=P\big((1+u)(2-u)^2-4F(a)\big)\\
 &\quad\cdot\left[\frac{(1+u)^2(2-u)^2}{2}(4u-u^2-1)
       -2F(a)(8+3u+6u^2-7u^3)\right]\\
 &\quad+72u(1-u)^2F(a)^2 P\\
 &\quad-6|\nabla u|^2F(a)
 \left[(2+u^2)\big((1+u)(2-u)^2-4F(a)\big)-12u(1-u)F(a)\right].
\end{align*}
Since $-1<u<0$, we have $4u-u^2-1<0$ and $8+3u+6u^2-7u^3\ge5$.
The right hand side is at most
$-10PF(a)((1+u)(2-u)^2-4F(a))<0$, a contradiction.
\end{proof}

\subsection{Three test functions in the upper half plane}

We now construct the functions used to contradict Lemma~\ref{green}.
The choice of their coefficients is suggested by the graph of $F(u)$
over $(X,Y)$. At $a=a_*$, the chain rule, Lemma~\ref{bounds} and
the definition of $\xi$ in Proposition~\ref{possol} imply
\begin{align*}
 \left.\partial_a F(u)\right|_{X,Y}
 &=\frac32(1-u^2)\partial_a u
   -\frac{(1-u^2)\nabla u\cdot\partial_a(X,Y)}{\sqrt2\,(2W(u)-P)}\\
 &=\frac{3P(1-u^2)}{2(2W(u)-P)}\,\xi .
\end{align*}
On the right, the derivatives are taken at fixed $(x,y)$. Each test
function below has a similar form. We subtract a directional derivative
of $F(u)$ in the variables $(X,Y)$ from a polynomial in $X,Y,F(u)$,
then multiply by the common factor
\begin{equation*}
 A=\frac{\sqrt2\,(2W(u)-P)}{P(1-u^2)} .
\end{equation*}
This subtraction cancels the leading term at infinity on each fixed
level of $u$. In view of $A\nabla_{X,Y}F(u)=\nabla u/P$, we define,
for $y\ge0$,
\begin{align}
 J_0&=A\left(X^2+Y^2+\frac{(3u-u^3)^2}{4}-1\right)
       -(3u-u^3)\frac{Xu_x+Yu_y}{P},\notag\\
 J_1&=A\left(F(u)-2\sin^2\theta\right)
       -\frac{Xu_x+Yu_y}{P},\label{tests}\\
 J_2&=A(Y-1.28\sin^2\theta\cos\theta)
       -\left(F(u)-1.28\sin^2\theta\right)\frac{u_y}{P}.\notag
\end{align}
We use $J_0$ alone for angles near $\pi/4$. For smaller angles we
subtract a multiple of $J_1$ from $J_0$ or $J_2$. Only $J_2$ requires
an estimate of its derivative on the boundary.

\begin{lemma}\label{axis}
At $a=a_*$, we have $\partial_y J_0(x,0)=\partial_y J_1(x,0)=0$.
If $2\sin^2\theta\le0.006$, then
\begin{equation*}
 \partial_y J_2(x,0^+)\ge\frac{\sqrt2\,u_x(x,0)^2}{\sigma(1-u(x,0)^2)}\ge0 .
\end{equation*}
\end{lemma}

\begin{proof}
The first two derivatives vanish by evenness. Let us assume that
$2\sin^2\theta\le0.006$. Since $u(x,0)\le a_*$ and $F$ is increasing,
Proposition~\ref{bounda} implies that on $y=0$,
\begin{align*}
 u\le a_*<-0.92,\qquad
 F(u)
 &\le F(a_*)<2.4\sin^2\theta,\\
 F(u)+\frac{2F(a_*)(1+u)}{2-u}
 &\le2.4\left(1+\frac{0.16}{2.92}\right)\sin^2\theta
 <2.56\sin^2\theta .
\end{align*}
Both sides of \eqref{vertest} vanish on $y=0$, and
$u<0$ in a neighborhood of each point of this line. We may thus
differentiate the inequality from above. By evenness and the Hopf
lemma applied to $u_y$, we have $u_y=P_y=0$ and $u_{yy}>0$ there.
Using the preceding bound and Lemma~\ref{stress}, we obtain
\begin{align*}
 \frac{2P}{\sigma}=Y_y
 &\ge\left(F(u)-\frac{2F(a_*)(1+u)}{2-u}\right)
       \frac{\sqrt2\,u_{yy}}{1-u^2}\\
 &\ge 2\left(F(u)-1.28\sin^2\theta\right)
       \frac{\sqrt2\,u_{yy}}{1-u^2},\\
 \left(F(u)-1.28\sin^2\theta\right)\frac{u_{yy}}P
 &\le\frac{1-u^2}{\sqrt2\,\sigma}.
\end{align*}
Differentiation of \eqref{tests} on $y=0$ now gives
\begin{equation*}
 \begin{aligned}
 \partial_y J_2(x,0^+)
 &\quad=\frac{2\sqrt2\,(2W(u)-P)}{\sigma(1-u^2)}
    -\left(F(u)-1.28\sin^2\theta\right)\frac{u_{yy}}P\\
 &\quad\ge\frac{\sqrt2}{\sigma(1-u^2)}
        \left(2(2W(u)-P)-\frac{(1-u^2)^2}2\right)
 =\frac{\sqrt2\,|\nabla u|^2}{\sigma(1-u^2)}\ge0 .
 \end{aligned}
\end{equation*}
\end{proof}

The factor $A$ can grow rapidly as $P\to0$. To estimate the $J_i$,
we first show that $J_i/A$ tends to zero along each level curve
of $u$. We then integrate a bound on $\nabla(J_i/A)$ that is uniform
in the level.

\begin{lemma}\label{growth}
For $i=0,1,2$ and $y\ge0$,
\begin{equation*}
 |J_i|+|\nabla J_i|\le\frac{C(1+R)}{1-u^2}.
\end{equation*}
\end{lemma}

\begin{proof}
By reflection it suffices to work in the closed first quadrant.
Consider the vector field $G=\nabla_{X,Y}F(u)$ as a function of $(x,y)$.
On each fixed level $-1<u<1$, Lemma~\ref{ends} implies
$n=H^{-1}(u)+o(1)$ and $G=(-\sin\theta,\cos\theta)+o(1)$ as $R\to\infty$.
Using \eqref{edge} and $F(-u)=2-F(u)$, we find
\begin{align*}
 (X,Y)\cdot G&=-F(-u)\sin^2\theta+F(u)\cos^2\theta+o(1)
 =F(u)-2\sin^2\theta+o(1),\\
 X^2+Y^2&=F(-u)^2\sin^2\theta+F(u)^2\cos^2\theta+o(1)\\
 &=F(u)^2-2(3u-u^3)\sin^2\theta+o(1).
\end{align*}
Substitution in \eqref{tests} shows that $J_1/A=o(1)$ and
$J_2/A=Y-F(u)\cos\theta+o(1)=o(1)$. For $J_0$ we obtain
\begin{equation*}
 \frac{J_0}{A}=\left(F(u)-\frac{3u-u^3}2\right)^2-1+o(1)=o(1).
\end{equation*}

We next estimate $DG$ uniformly in the level. By Lemmas~\ref{bounds}
and~\ref{farlemma}, for $R$ large,
\begin{align*}
 G&=\frac{2\sqrt2\,\nabla u/(1-u^2)}{1+2|\nabla u|^2/(1-u^2)^2},\\
 |DG|&\le C\left|D\left(\frac{\sqrt2\,\nabla u}{1-u^2}\right)\right|
 \le\frac{CP}{(1-u^2)^2}.
\end{align*}
The chain rule and Lemma~\ref{stress} imply
\begin{align*}
 D(X,Y)G&=\nabla F(u),\\
 D(X,Y)(I-G\otimes G)
 &=\frac{2P}\sigma\left(I-\frac{\nabla u\otimes\nabla u}{2W(u)-P}\right).
\end{align*}
Consequently, the derivatives of the three quotients in \eqref{tests}
take the form
\begin{align*}
 \nabla(J_0/A)
 &=\frac{4P}\sigma\left(I-\frac{\nabla u\otimes\nabla u}{2W(u)-P}\right)\binom{X}{Y}
 -(3u-u^3)(DG)^T\binom{X}{Y},\\
 \nabla(J_1/A)&=-(DG)^T\binom{X}{Y},\\
 \nabla(J_2/A)
 &=\frac{2P}\sigma\left((0,1)-\frac{u_y\nabla u}{2W(u)-P}\right)
   -\left(F(u)-1.28\sin^2\theta\right)\nabla G_2 .
\end{align*}
Since $X^2+Y^2\le4$ and $|\nabla u|^2\le2W(u)-P$, we conclude that
$|\nabla(J_i/A)|\le CP/(1-u^2)^2$ for $i=0,1,2$.

From a point of radius $R$ we now follow the level curve of $u$ to
infinity as in Proposition~\ref{levels}. Let $s$ denote arclength
and $r$ the radius along this curve. Both coordinates are nondecreasing,
so $r\ge R$. Since $P$ decreases along the
curve, the bounds of Lemma~\ref{farlemma} and the length estimate in
Proposition~\ref{levels} imply
\begin{equation*}
 \frac{P(r)}{P(R)}\le\min\{1,Ce^{CR-cr}\},\qquad
 \int_{R\le r\le L}1\,ds\le\sqrt2\,L.
\end{equation*}
We take $L=(2C/c+1)R$ so that $CR-cr\le-cr/2$ for $r\ge L$.
Since $J_i/A$ tends to zero along this curve, integration of its
derivative gives
\begin{align*}
 \left|\frac{J_i}{A}\right|(R)
 &\le\frac{C}{(1-u^2)^2}\int_{r\ge R}P(r)\,ds\\
 &\le\frac{CP(R)}{(1-u^2)^2}
 \left(\sqrt2\,L+\sum_{j\ge0}\sqrt2(L+j+1)e^{-c(L+j)/2}\right)\\
 &\le\frac{C(1+R)P(R)}{(1-u^2)^2}.
\end{align*}
Finally, $W(u)\le 2W(u)-P\le2W(u)$. By Lemma~\ref{farlemma},
\begin{equation*}
 |\nabla\log A|
 \le\frac{2|u^3-u||\nabla u|+|\nabla P|}{2W(u)-P}
       +|\nabla\log P|+\frac{2|u||\nabla u|}{1-u^2}\le C.
\end{equation*}
The estimates for $J_i/A$ and its gradient thus imply
\begin{equation*}
 |J_i|+|\nabla J_i|
 \le CA\frac{(1+R)P}{(1-u^2)^2}\le\frac{C(1+R)}{1-u^2}.
\end{equation*}
All functions are smooth on compact sets, so the result follows
after enlarging $C$.
\end{proof}

We compute $\mathcal L J_i$ before choosing the coefficients of the
linear combination. For $J_0$, we complete a square to isolate the
term that changes sign at $|u|=1/\sqrt3$.

\begin{proposition}\label{images}
For $y\ge0$,
\begin{equation}\label{lowerJ0}
 \begin{aligned}
 \frac{(1-u^2)^3}{4\sqrt2\,P}\mathcal L J_0
 &=\frac{(1-3u^2)(1-u^2)^3}{8}+(1+u^2)(X^2+Y^2)\\
 &\quad+\left|\frac32(1-u^2)\nabla u+\sqrt2\,u\,(X,Y)\right|^2 .
 \end{aligned}
\end{equation}
\begin{align}
 \frac{(1-u^2)^3}{4\sqrt2\,P}\mathcal L J_1
 &=(1+u)^3-2(1+3u^2)\sin^2\theta,\notag\\
 \frac{(1-u^2)^3}{4\sqrt2\,P}\mathcal L J_2
 &=(1+3u^2)(Y-1.28\sin^2\theta\cos\theta)
     +\frac{3u(1-u^2)}{\sqrt2}u_y .\label{RJ12}
\end{align}
\end{proposition}

\begin{proof}
\emph{The common factor.}
We first compute $\mathcal L A$. For $i=x,y$, we have $L_u u_i=0$.
Using \eqref{graph} and \eqref{linear} from Lemma~\ref{operator},
we obtain
\begin{align*}
 P^2\mathcal L(u_i/P)&=u_i\Delta P-2\nabla P\cdot\nabla u_i=0,\\
 (\Delta+1-3u^2)(1-u^2)
 &=-2u(u^3-u)-2|\nabla u|^2+(1-3u^2)(1-u^2)=4P,\\
 2P^2\Delta\log P
 &=2P\Delta P-2|\nabla P|^2\\
 &=\tfrac12(1-u^2)^2\Delta P+2u(1-u^2)\nabla u\cdot\nabla P,\\
 \mathcal L\left(\frac{1-u^2}{\sqrt2\,P}\right)
 &=2\sqrt2+\frac{2\sqrt2}{1-u^2}\Delta\log P,\\
 \mathcal L\left(\frac{\sqrt2}{1-u^2}\right)
 &=\frac{2\sqrt2(1+3u^2)}{(1-u^2)^3}|\nabla u|^2
   +\frac{\sqrt2(1-5u^2)}{1-u^2}+\frac{2\sqrt2}{1-u^2}\Delta\log P .
\end{align*}
Since $A=(1-u^2)/(\sqrt2\,P)-\sqrt2/(1-u^2)$, subtraction gives
\begin{align*}
 \mathcal L A
 &=\frac{\sqrt2(1+3u^2)}{1-u^2}
       \left(1-\frac{2|\nabla u|^2}{(1-u^2)^2}\right)
 =\frac{4\sqrt2\,P(1+3u^2)}{(1-u^2)^3} .
\end{align*}

\smallskip\noindent\emph{The functions $J_1$ and $J_2$.}
To apply the product rule in \eqref{tests}, we use
\begin{align*}
 \nabla A
 &=-\sqrt2\,u\left(\frac1P+\frac2{(1-u^2)^2}\right)\nabla u
      -\frac{1-u^2}{\sqrt2\,P^2}\nabla P,\\
 \Delta F(u)
 &=\tfrac32(1-u^2)(u^3-u)-3u|\nabla u|^2=-6u(2W(u)-P).
\end{align*}
It follows that
\begin{align*}
 &\frac{\sigma}{4}\left[
 \mathcal L J_1-\left(F(u)-2\sin^2\theta\right)\mathcal L A
       +\mathcal L\left(\frac{Xu_x+Yu_y}{P}\right)\right]\\
 &\quad=\frac{\sigma}{4}\left[-6u(2W(u)-P)A
       +3(1-u^2)\nabla u\cdot\nabla A\right]\\
 &\quad=-\frac{2u(2W(u)-P)^2}{P(1-u^2)}
 +(u^3-u)\left(\frac1P+\frac2{(1-u^2)^2}\right)|\nabla u|^2
 -\frac{2W(u)}{P^2}\nabla u\cdot\nabla P .
\end{align*}
On the other hand, Lemmas~\ref{stress} and~\ref{operator}
imply
\begin{align*}
 \frac\sigma4\mathcal L\left(\frac{Xu_x+Yu_y}{P}\right)
 &=\frac\sigma4\left[\frac{u_x\Delta X+u_y\Delta Y}{P}
   +2\nabla X\cdot\nabla\frac{u_x}P+2\nabla Y\cdot\nabla\frac{u_y}P\right]\\
 &=\frac{(u^3-u)|\nabla u|^2}P+u^3-u+\frac{\nabla u\cdot D^2u\,\nabla u}P
                         -\frac{2W(u)-P}{P^2}\nabla u\cdot\nabla P\\
 &=(u^3-u)\left(1+\frac{2|\nabla u|^2}P\right)
                         -\frac{2W(u)}{P^2}\nabla u\cdot\nabla P .
\end{align*}
The terms involving $\nabla P$ cancel. Since
$(2W(u)-P)^2-2W(u)|\nabla u|^2=P^2$, we have
\begin{align*}
 &\frac\sigma4\left[\mathcal L J_1-\left(F(u)-2\sin^2\theta\right)
          \mathcal L A\right]\\
 &\quad=-\frac{2u}{1-u^2}
   \left(\frac{(2W(u)-P)^2-2W(u)|\nabla u|^2}{P}+|\nabla u|^2-2W(u)\right)
 =\frac{2uP}{1-u^2}.
\end{align*}
This proves the formula for $J_1$ in \eqref{RJ12}, since
\begin{equation*}
 (1+3u^2)F(u)+\tfrac32u(1-u^2)^2=(1+u)^3.
\end{equation*}

For $J_2$ we first perform the calculation for both components of
$(X,Y)$. By the product rule and Lemma~\ref{stress},
\begin{align*}
 &\frac\sigma4\left[\mathcal L\big(A\,(X,Y)\big)-(X,Y)\mathcal L A\right]\\
 &\quad=A\,(u^3-u)\nabla u
        -\sqrt2\,u\left(\frac1P+\frac2{(1-u^2)^2}\right)(2W(u)-P)\nabla u\\
 &\qquad-\frac{1-u^2}{\sqrt2\,P^2}\big(P\nabla P+(\nabla u\cdot\nabla P)\nabla u\big),\\
 &\frac\sigma4\mathcal L\left(F(u)\frac{\nabla u}P\right)\\
 &\quad=-\frac{\sqrt2\,u(2W(u)-P)}P \nabla u
      +\frac{1-u^2}{\sqrt2\,P}\big((u^3-u)\nabla u-\nabla P\big)
      -\frac{1-u^2}{\sqrt2\,P^2}(\nabla u\cdot\nabla P)\nabla u .
\end{align*}
Subtracting these identities, we obtain
\begin{align*}
 &\frac\sigma4\left[\mathcal L\left(A\,(X,Y)-F(u)\frac{\nabla u}P\right)
                        -(X,Y)\mathcal L A\right]\\
 &\quad=\sqrt2\,u \nabla u\left(1-\frac{2(2W(u)-P)}{(1-u^2)^2}\right)
 =\frac{2\sqrt2\,u P}{(1-u^2)^2}\nabla u .
\end{align*}
The second component and $\mathcal L(u_y/P)=0$ imply
\begin{equation*}
 \mathcal L J_2=(Y-1.28\sin^2\theta\cos\theta)\mathcal L A
                  +\frac{8\sqrt2\,uP}{\sigma(1-u^2)^2}u_y,
\end{equation*}
which proves the second identity in \eqref{RJ12}.

\smallskip\noindent\emph{The function $J_0$.}
The preceding calculations also apply to $J_0$. Indeed, by the
product rule and $\mathcal L(\nabla u/P)=0$,
\begin{align*}
 \Delta(X^2+Y^2)
 &=2X\Delta X+2Y\Delta Y+2|D(X,Y)|^2,\\
 \Delta\left(\frac{(3u-u^3)^2}4\right)
 &=(3u-u^3)\Delta F(u)
    +\frac92(1-u^2)^2|\nabla u|^2,\\
 \mathcal L\left((3u-u^3)\frac{Xu_x+Yu_y}P\right)
 &=(3u-u^3)\mathcal L\left(\frac{Xu_x+Yu_y}P\right)\\
 &\quad+2(X,Y)\cdot\mathcal L\left(F(u)\frac{\nabla u}P\right)\\
 &\quad+\frac{6(1-u^2)}P\nabla u\cdot D(X,Y)\nabla u .
\end{align*}
By Lemma~\ref{stress}, the remaining terms involving first
derivatives satisfy
\begin{align*}
 &2A
    \left(|D(X,Y)|^2+\frac94(1-u^2)^2|\nabla u|^2\right)
       -\frac{6(1-u^2)}P\nabla u\cdot D(X,Y)\nabla u\\
 &\quad=\frac{8A}{\sigma^2}
   \left(P^2+(2W(u)-P)^2-2W(u)|\nabla u|^2\right)\\
 &\quad=\frac{16\sqrt2\,(2W(u)-P)P}{\sigma^2(1-u^2)} .
\end{align*}
Combining these identities with those for $J_1$ and $J_2$, we find
\begin{equation*}
 \begin{aligned}
 \frac{(1-u^2)^3}{4\sqrt2\,P}\mathcal L J_0
 &=(1+3u^2)\left(X^2+Y^2+\frac{(3u-u^3)^2}{4}-1\right)\\
 &\quad+(3u-u^3)\frac{3u(1-u^2)^2}{2}
    +3\sqrt2\,u(1-u^2)(Xu_x+Yu_y)\\
 &\quad+\frac{4(1-u^2)^2}{\sigma^2}(2W(u)-P).
 \end{aligned}
\end{equation*}
We use $2W(u)-P=(1-u^2)^2/4+|\nabla u|^2/2$ to separate the terms
depending only on $u$ and complete the square in $\nabla u$:
\begin{align*}
 &\frac{4(1-u^2)^2}{\sigma^2}(2W(u)-P)
 =\frac98(1-u^2)^4+\frac94(1-u^2)^2|\nabla u|^2,\\
 &(1+3u^2)\left(\frac{(3u-u^3)^2}4-1\right)
   +\frac32u(1-u^2)^2(3u-u^3)+\frac98(1-u^2)^4\\
 &\quad=\frac{1-6u^2+12u^4-10u^6+3u^8}{8}
 =\frac{(1-3u^2)(1-u^2)^3}{8},\\
 &2u^2(X^2+Y^2)+3\sqrt2\,u(1-u^2)(Xu_x+Yu_y)+\frac94(1-u^2)^2|\nabla u|^2\\
 &\quad=\left(\tfrac32(1-u^2)u_x+\sqrt2\,uX\right)^2
       +\left(\tfrac32(1-u^2)u_y+\sqrt2\,uY\right)^2 .
\end{align*}
This proves \eqref{lowerJ0}.
\end{proof}

\subsection{Exclusion of a first critical point}\label{exclude}

We finish the proof of Theorem~\ref{main}. The choice of a function
satisfying \eqref{Jreq} and \eqref{Jgrowth} depends on the angle.
For the two intermediate ranges, the sign of $\mathcal Lw$ will
follow from positivity of five polynomials on explicit intervals.

\begin{proposition}\label{testfn}
At $a=a_*$ we have $0<2\sin^2\theta\le1.5$. Define
\begin{equation*}
 w=
\begin{cases}
 J_0 &0.5\le2\sin^2\theta\le1.5,\\
 J_0-0.18J_1&0.04\le2\sin^2\theta<0.5,\\
 J_0-0.5J_1&0.006\le2\sin^2\theta<0.04,\\
 J_2-0.8J_1&0<2\sin^2\theta<0.006 .
\end{cases}
\end{equation*}
Then $\mathcal Lw>0$ for $y>0$, $w_y(x,0)\ge0$, and
$|w|+|\nabla w|\le C(1+R)/(1-u^2)$ for $y\ge0$.
\end{proposition}

\begin{proof}
Since $u_x(0,y)=0$ and $a_*\le0$, Lemma~\ref{hamlemma} on the
vertical axis implies
\begin{align*}
 \sigma\cos\theta
 &=\int_0^\infty\big(W(u)+\tfrac12u_y^2\big)(0,y)\,dy
 \ge\int_0^\infty\frac{(1-u^2)u_y}{\sqrt2}(0,y)\,dy\\
 &=\int_{a_*}^1\frac{1-u^2}{\sqrt2}\,du
 =\frac{\sigma}{4}(1-a_*)^2(2+a_*)\ge\frac{\sigma}2,\\
 0<2\sin^2\theta&=2(1-\cos^2\theta)\le1.5 .
\end{align*}
Lemmas~\ref{axis} and~\ref{growth} prove the boundary and growth
estimates. It remains to prove $\mathcal Lw>0$ in each range.

\medskip\noindent\emph{The range $0.5\le2\sin^2\theta\le1.5$.}
For $|u|<1/\sqrt3$, the first term in \eqref{lowerJ0} is positive,
so $\mathcal L J_0>0$. When $|u|\ge1/\sqrt3$, we use \eqref{radius}
to bound the second term from below. Indeed,
\begin{align*}
 \tfrac12|3u-u^3|&\ge\frac4{3\sqrt3}>0.76,\qquad
 4\max\{\sin^2\theta,\cos^2\theta\}\le3,\\
 X^2+Y^2&\ge\left(1+\tfrac12|3u-u^3|\right)^2-3>1.76^2-3>0.09,\\
 \frac{(1-u^2)^3\mathcal L J_0}{4\sqrt2\,P(1+3u^2)}
 &\ge-\frac{(2/3)^3}{8}+\frac{1+u^2}{1+3u^2}(X^2+Y^2)
 >-\frac1{27}+\frac{0.09}2>0 .
\end{align*}

\medskip\noindent\emph{The range $0.006\le2\sin^2\theta\le0.5$.}
For $0.006\le2\sin^2\theta\le0.04$, Proposition~\ref{bounda}
and \eqref{Ylower} imply
\begin{equation*}
 X^2+Y^2\ge Y^2\ge\left(F(u)-4\sin^2\theta\right)_+^2
 \ge F(u)^2-8F(u)\sin^2\theta .
\end{equation*}
By Proposition~\ref{images}, we therefore have
\begin{align*}
 &\frac{(1-u^2)^3}{4\sqrt2\,P}\mathcal L(J_0-\tfrac12J_1)\\
 &\quad\ge\frac{(1-3u^2)(1-u^2)^3}{8}-\frac{(1+u)^3}2
        +(1+u^2)F(u)^2\\
 &\qquad+2\sin^2\theta\left(\frac{1+3u^2}2-4(1+u^2)F(u)\right).
\end{align*}
The lower bound is affine in $2\sin^2\theta$. It suffices to check
positivity of the two polynomials in $u$ obtained at $0.006$ and $0.04$.

For $0.04\le2\sin^2\theta\le0.5$, we use \eqref{radius} to estimate
the terms involving $(X,Y)$ and $\theta$ in $\mathcal L(J_0-0.18J_1)$:
\begin{align*}
 &(1+u^2)(X^2+Y^2)+0.36(1+3u^2)\sin^2\theta\\
 &\quad\ge (1+u^2)\left(F(u)^2-4\sin^2\theta\right)_+
                   +0.36(1+3u^2)\sin^2\theta\\
 &\quad\ge 0.18(1+3u^2)\cdot0.04 .
\end{align*}
We improve the last lower bound for $u\ge-0.4$. When $-0.4\le u<0$,
we use $1+u^2\ge0.09(1+3u^2)$ to obtain
\begin{align*}
 &(1+u^2)(X^2+Y^2)+0.36(1+3u^2)\sin^2\theta\\
 &\quad\ge0.09(1+3u^2)\left[\left(F(u)^2-4\sin^2\theta\right)_+
            +4\sin^2\theta\right]\\
 &\quad\ge0.09(1+3u^2)F(u)^2 .
\end{align*}
When $0\le u\le1$, we have $F(u)^2\ge1\ge4\sin^2\theta$, so
\begin{align*}
 &(1+u^2)(X^2+Y^2)+0.36(1+3u^2)\sin^2\theta\\
 &\quad\ge(1+u^2)F(u)^2-2(1.82+1.46u^2)\sin^2\theta\\
 &\quad\ge(1+u^2)\left(F(u)^2-1\right)+0.09(1+3u^2).
\end{align*}
Substitution in the formulas of Proposition~\ref{images} gives
\begin{align*}
 &\frac{(1-u^2)^3}{4\sqrt2\,P}\mathcal L(J_0-0.18J_1)\\
 &\quad\ge\frac{(1-3u^2)(1-u^2)^3}{8}-0.18(1+u)^3\\
 &\qquad+\begin{cases}
 0.0072(1+3u^2)&-1\le u<-0.4,\\[2pt]
 0.09(1+3u^2)F(u)^2&-0.4\le u<0,\\[4pt]
 (1+u^2)\left(F(u)^2-1\right)+0.09(1+3u^2)&0\le u\le1 .
 \end{cases}
\end{align*}

Let $Q$ denote either of the first two polynomials or any of the three
polynomials in the last bound. Since $\deg Q\le8$, we can expand $Q$
in the Bernstein basis of degree eight on $[l,r]$. To compute the
coefficients, we expand at $l$ and use $(u-l)+(r-u)=r-l$:
\begin{align*}
 Q(u)&=\sum_{k=0}^8\frac{Q^{(k)}(l)}{k!}(u-l)^k
          \left(\frac{(u-l)+(r-u)}{r-l}\right)^{8-k}\\
 &=\sum_{j=0}^8\frac{(u-l)^j(r-u)^{8-j}}{(r-l)^8}
   \sum_{k=0}^j\binom{8-k}{j-k}\frac{Q^{(k)}(l)}{k!}(r-l)^k\\
 &=\sum_{j=0}^8\binom8j\frac{(u-l)^j(r-u)^{8-j}}{(r-l)^8}b_j,\qquad
 b_j=\sum_{k=0}^j\frac{\binom jk}{\binom8k}\frac{Q^{(k)}(l)}{k!}(r-l)^k .
\end{align*}
For each interval, the following table lists the least coefficient
and an index $j_{\min}$ at which it occurs.
\begin{equation*}
\renewcommand{\arraystretch}{1.35}
\begin{array}{c|c|rr|c|c}
 \text{Test}&2\sin^2\theta&l&r&j_{\min}&\min_{0\le j\le8} b_j\\ \hline
 J_0-0.5J_1&0.006&-1&-0.75&7&17599/16384000\\
 J_0-0.5J_1&0.006&-0.75&1&0&89809/65536000\\
 J_0-0.5J_1&0.04&-1&-0.5&6&17/1792\\
 J_0-0.5J_1&0.04&-0.5&1&0&2317/51200\\ \hline
 J_0-0.18J_1&[0.04,0.5]&-1&-0.65&8&444096963/204800000000\\
 J_0-0.18J_1&[0.04,0.5]&-0.65&-0.4&2&29703987/179200000000\\
 J_0-0.18J_1&[0.04,0.5]&-0.4&0&0&1914381/78125000\\
 J_0-0.18J_1&[0.04,0.5]&0&1&0&7/200
\end{array}
\end{equation*}
For instance, on $[-0.65,-0.4]$,
\begin{align*}
 Q(u)&=\frac{(1-3u^2)(1-u^2)^3}8-0.18(1+u)^3+0.0072(1+3u^2),\\
 b_2&=Q(-0.65)+\frac{0.25}{4}Q'(-0.65)
       +\frac{0.25^2}{56}Q''(-0.65)=\frac{29703987}{179200000000}.
\end{align*}
The basis functions are nonnegative and sum to one. Hence on each
interval in the table,
\begin{align*}
 Q(u)&\ge\min_j b_j\sum_{j=0}^8\binom8j\frac{(u-l)^j(r-u)^{8-j}}{(r-l)^8}
 =\min_j b_j>0 .
\end{align*}

\medskip\noindent\emph{The range $0<2\sin^2\theta\le0.006$.}
We estimate $\mathcal L(J_2-0.8J_1)$ throughout this range. By \eqref{RJ12} and
$\cos\theta\le1$,
\begin{equation}\label{initial}
 \begin{aligned}
 &\frac{(1-u^2)^3\mathcal L(J_2-0.8J_1)}{4\sqrt2\,P(1+3u^2)}\\
 &\quad=Y+\frac{3u(1-u^2)u_y}{\sqrt2(1+3u^2)}
       -\frac{0.8(1+u)^3}{1+3u^2}+(1.6-1.28\cos\theta)\sin^2\theta\\
 &\quad\ge Y+\left(\frac{(1+u)^3}{1+3u^2}-F(u)\right)
         \frac{\sqrt2\,u_y}{1-u^2}-\frac{0.8(1+u)^3}{1+3u^2}+0.32\sin^2\theta .
 \end{aligned}
\end{equation}
For $-1<u\le0$, the coefficient of $u_y$ in the last expression
is nonpositive. We combine the bounds \eqref{Ylower} and
\eqref{vertest} with weights chosen to reproduce that
coefficient. By Proposition~\ref{bounda}, $a_*<-0.92$
and $F(a_*)<2.4\sin^2\theta$. Thus
\begin{align*}
 0&<\frac{2(1+u)}{(2-u)(1+3u^2)}\le1,\qquad
 0\le\frac{\sqrt2\,u_y}{1-u^2}\le1,\\
 Y&\ge F(u)-F(a_*)
   \ge F(u)-2.4\sin^2\theta,\\
 Y-F(u)\frac{\sqrt2\,u_y}{1-u^2}
 &\ge-\frac{2F(a_*)(1+u)}{2-u}\frac{\sqrt2\,u_y}{1-u^2}
 \ge-\frac{4.8(1+u)\sin^2\theta}{2-u}.
\end{align*}
Taking a convex combination of the two lower bounds, we find
\begin{align*}
 &Y+\left(\frac{(1+u)^3}{1+3u^2}-F(u)\right)
          \frac{\sqrt2\,u_y}{1-u^2}\\
 &\quad=\frac{2(1+u)Y}{(2-u)(1+3u^2)}
 +\left(1-\frac{2(1+u)}{(2-u)(1+3u^2)}\right)
     \left(Y-F(u)\frac{\sqrt2\,u_y}{1-u^2}\right)\\
 &\quad\ge\frac{(1+u)^3}{1+3u^2}
 -\frac{4.8(1+u)\sin^2\theta}{2-u}\left(1+\frac1{1+3u^2}\right),\\
 &\frac{(1-u^2)^3\mathcal L(J_2-0.8J_1)}{4\sqrt2\,P(1+3u^2)}\\
 &\quad\ge\frac{0.2(1+u)^3}{1+3u^2}+0.32\sin^2\theta
      -\frac{4.8(1+u)\sin^2\theta}{2-u}\left(1+\frac1{1+3u^2}\right).
\end{align*}
Since $0.2/(2\sin^2\theta)\ge100/3$, multiplication by
$(2-u)(1+3u^2)/(2\sin^2\theta)$ implies
\begin{align*}
 &\frac{(1-u^2)^3(2-u)}{8\sqrt2\,P\sin^2\theta}
                \mathcal L(J_2-0.8J_1)\\
 &\quad\ge\frac{100}3(1+u)^3(2-u)+0.16(1+3u^2)(2-u)
             -2.4(1+u)(2+3u^2)\\
 &\quad=1.92-15.52(1+u)+16.8(1+u)^2+92.32(1+u)^3-\tfrac{100}3(1+u)^4 .
\end{align*}
The second derivative in $u$ of the last polynomial satisfies
\begin{equation*}
 33.6+553.92(1+u)-400(1+u)^2
 =33.6+(1+u)(153.92-400u)\ge33.6 .
\end{equation*}
Taylor's inequality at $u=-4/5$ now proves positivity:
\begin{align*}
 &\frac{(1-u^2)^3(2-u)}{8\sqrt2\,P\sin^2\theta}
                \mathcal L(J_2-0.8J_1)\\
 &\quad\ge\frac{1624}{9375}+\frac{2272}{1875}(u+4/5)
                      +16.8(u+4/5)^2\\
 &\quad\ge\frac{1624}{9375}-\frac{(2272/1875)^2}{2\cdot33.6}
 >0.17-\frac{1.3^2}{2\cdot33.6}>0 .
\end{align*}

For $0\le u<1$, the coefficient of $u_y$ in \eqref{initial}
is nonnegative. To estimate the negative term, we bound
$(1+u)^3/(1+3u^2)$ by a multiple of $F(u)$. Indeed,
\begin{align*}
 \frac{(1+u)^3}{1+3u^2}-F(u)
 &=\frac{3u(1-u^2)^2}{2(1+3u^2)}\ge0,\\
 \frac{d}{du}\frac{2(1+u)}{(2-u)(1+3u^2)}
 &=\frac{6(u-1)(2u^2+3u-1)}{(2-u)^2(1+3u^2)^2},\\
 \max_{0\le u\le1}\frac{2(1+u)}{(2-u)(1+3u^2)}
 &=\left.\frac{2(1+u)}{(2-u)(1+3u^2)}\right|_{u=(\sqrt{17}-3)/4}\\
 &\le \frac{2(1.2808)}{(2-0.2808)(1+3(0.2807)^2)}<1.21 .
\end{align*}
Since $F(u)\ge1$, we conclude from \eqref{initial},
Lemma~\ref{bounds} and Proposition~\ref{bounda} that
\begin{align*}
 \frac{(1-u^2)^3\mathcal L(J_2-0.8J_1)}{4\sqrt2\,P(1+3u^2)}
 &\ge F(u)-2.4\sin^2\theta
    -\frac{0.8(1+u)^3}{1+3u^2}+0.32\sin^2\theta\\
 &\ge(1-0.8\cdot1.21)F(u)-2.08\sin^2\theta\\
 &\ge0.032-2.08\cdot0.003>0 .
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
If $\theta'$ vanished in $(-1,0]$, Proposition~\ref{jacdet} would
imply the existence of a first zero $a_*$. At this parameter,
Proposition~\ref{testfn} contradicts Lemma~\ref{green}.
Since $\theta'>0$ near $-1$ by Proposition~\ref{small}, we have
$\theta'(a)>0$ throughout $(-1,0]$. Proposition~\ref{center}
extends this inequality to $(0,1)$ by symmetry. The same proposition
shows that $a$ is a global smooth parameter and that $\theta(a)$
tends to $0$ and $\pi/2$ as $a$ tends to $-1$ and $1$, respectively.
Hence $\theta$ is a diffeomorphism onto $(0,\pi/2)$.

By Proposition~\ref{center}, the bounded kernel now satisfies
\begin{equation*}
 \ker_{L^\infty,\mathrm{ev}}L_u=\{0\},\qquad
 \ker_{L^\infty}L_u=\operatorname{span}\{u_x,u_y\}.
\end{equation*}
The even Morse index is locally constant by Lemma~\ref{cross}.
It equals one near $a=-1$ by Proposition~\ref{small}, hence everywhere
on $(-1,1)$. By Proposition~\ref{center} it agrees with the
Morse index in the full space.

For any rigid motion $\Phi$, the identity $W''(-u)=W''(u)$ implies
\begin{align*}
 Q_{\pm u\circ\Phi}(\zeta\circ\Phi)&=Q_u(\zeta),\qquad
 L_{\pm u\circ\Phi}(\zeta\circ\Phi)=(L_u\zeta)\circ\Phi,\\
 \nabla(\pm u\circ\Phi)&=\pm(D\Phi)^T(\nabla u)\circ\Phi .
\end{align*}
Thus the Morse index and the description of the bounded kernel are
invariant under the normalization. Finally, for any solution even in
both variables, both derivatives are odd under $(x,y)\mapsto(-x,-y)$.
An even bounded Jacobi field must therefore vanish.
\end{proof}

\section{Polynomial potentials with several critical angles}\label{examples}

We first count negative directions on annuli and then vary a coefficient to obtain the prescribed index in Theorem~\ref{many}. A second construction increases the index one step at a time.

\subsection{Polynomial potentials and their saddle solutions}

Let us first check the properties of the family \eqref{example}. The lower bound for $f$ will allow us to use the same subsolution in the quadrant for every $N$ and $\mu$.

\begin{lemma}\label{wells}
For odd $N\ge3$ and $0\le\mu\le1/4$, the polynomial $W_{N,\mu}$ in
\eqref{example} is a double well with $W_{N,\mu}''(\pm1)=2$. Moreover,
\begin{align*}
 W_{N,\mu}'''(s)&>0,\qquad f(s)-sf'(s)>0\qquad\text{for }s>0,\\
 f(s)&\ge s(1-s^2)\qquad\text{for }0\le s\le1,\\
 \|W_{N,\mu}-W_0\|_{C^1([-1,1])}&\le 2\mu c_N\le\sqrt\pi\,\mu,
 \qquad 3/8\le c_N\le\sqrt\pi/2 .
\end{align*}
\end{lemma}

\begin{proof}
After the change of variable $v=\sqrt N s$, Bernoulli's inequality and $1-z\le e^{-z}$ imply
\begin{align*}
 1-v^2&\le(1-v^2/N)^N\le e^{-v^2}\qquad\text{for }0\le v\le\sqrt N,\\
 \frac38&\le\int_0^{1/2}(1-v^2)\,dv
 \le c_N=\int_0^{\sqrt N}(1-v^2/N)^N\,dv
 \le\int_0^\infty e^{-v^2}\,dv=\frac{\sqrt\pi}{2}.
\end{align*}
Differentiation of \eqref{example} gives the next two identities. The sign of $W_{N,\mu}'''$ uses the fact that $N$ is odd.
\begin{align*}
 W_{N,\mu}''(s)
   &=(1-\mu c_N/2)(3s^2-1)+\mu c_N-\mu\sqrt N(1-s^2)^N,\\
 W_{N,\mu}'''(s)
   &=6(1-\mu c_N/2)s+2\mu N^{3/2}s(1-s^2)^{N-1}>0
       \quad\text{for }s>0.
\end{align*}
Thus $f=-W_{N,\mu}'$ is odd and strictly concave on $(0,\infty)$. Since
\[
 f(0)=f(1)=0,\qquad f'(0)=1-3\mu c_N/2+\mu\sqrt N>0,\qquad f'(1)=-2,
\]
we have $f>0$ on $(0,1)$ and $f(s)\le-2(s-1)$ for $s>1$.
It follows that $W_{N,\mu}(s)=\int_{|s|}^1 f(v)\,dv$ vanishes at $\pm1$ and is positive elsewhere. Also,
\[
 f(s)-sf'(s)=\int_0^s vW_{N,\mu}'''(v)\,dv>0\qquad\text{for }s>0 .
\]
To estimate the distance to $W_0$, observe that on $[0,1]$
\begin{align*}
 0\le G_N(s)&\le c_N,\qquad
 0\le (3s-s^3)/2=\int_0^s\tfrac32(1-v^2)\,dv\le1,\\
 f(s)-s(1-s^2)&=\mu\big(G_N(s)-c_N(3s-s^3)/2\big).
\end{align*}
\begin{equation*}
 \|W_{N,\mu}-W_0\|_{C^1([-1,1])}
 \le 2\sup_{0\le s\le1}|f(s)-s(1-s^2)|\le2\mu c_N .
\end{equation*}
For the lower bound on $f$, we use the fact that $(1-v^2)^{N-1}$ decreases on $[0,1]$. Indeed,
\begin{align*}
 \frac{G_N(s)}{c_N}-\frac{3s-s^3}2
 &=\frac{G_N(s)}{c_N}\int_s^1\tfrac32(1-v^2)\,dv
   -\frac{3s-s^3}2\int_s^1\frac{G_N'(v)}{c_N}\,dv\\
 &=\frac{3\sqrt N}{2c_N}\int_0^s\int_s^1
       (1-t^2)(1-v^2)\\[-1mm]
 &\hspace{13mm}\cdot\big((1-t^2)^{N-1}-(1-v^2)^{N-1}\big)\,dv\,dt\ge0.
\end{align*}
\end{proof}

Dang--Fife--Peletier \cite{DFP} studied the saddle solution in the plane, and Cabr\'e--Terra \cite{CT} constructed saddle solutions in even dimensions. We need estimates for two families of polynomials, including the perturbations in Section~\ref{perturb}, where $f$ can lose concavity. For both families we shall use only
\[
 (f(s)/s)'<0,\qquad f(s)\ge s(1-s^2)\qquad\text{for }0<s<1
\]
in addition to the hypotheses on the double well. We rotate the axes so that the saddle solution is positive in the quadrant $Q=\{s,t>0\}$. More precisely, we set
\begin{equation}\label{rotation}
 (s,t)=\left(\frac{y+x}{\sqrt2},\frac{y-x}{\sqrt2}\right),\qquad
 (x,y)=\left(\frac{s-t}{\sqrt2},\frac{s+t}{\sqrt2}\right).
\end{equation}
In these coordinates,
\begin{align*}
 \sqrt2\,\partial_x&=\partial_s-\partial_t,\qquad
 \sqrt2\,\partial_y=\partial_s+\partial_t,\qquad
 \Delta=\partial_{ss}+\partial_{tt},\\
 \zeta\ \text{even in }x,y
 &\iff\zeta(s,t)=\zeta(t,s)=\zeta(-t,-s).
\end{align*}

The following form of the maximum principle applies also to translates of the saddle solution.
\begin{lemma}\label{orderQ}
Suppose $f(s)-sf'(s)>0$ for $0<s<1$.
If $u,w$ are positive solutions of \eqref{ac} in $Q$,
bounded above by $1$ and locally Lipschitz on $\overline Q$, then
\begin{equation*}
 u\le w\ \text{on }\partial Q\quad\Longrightarrow\quad u\le w\ \text{in }Q .
\end{equation*}
\end{lemma}

\begin{proof}
On the set $\{u>w\}$ the equation for the quotient has a positive right hand side. Indeed,
\begin{align*}
 \operatorname{div}\big(w^2\nabla(u/w)\big)
 &=\operatorname{div}(w\nabla u-u\nabla w)=w\Delta u-u\Delta w\\
 &=uw\left(\frac{f(w)}w-\frac{f(u)}u\right),\\
 \frac{f(w)}w-\frac{f(u)}u
 &=\int_w^u\frac{f(s)-sf'(s)}{s^2}\,ds>0\qquad\text{for }u>w.
\end{align*}
For $\eta\in C_c^\infty(Q)$, testing by $\eta^2(u/w-1)_+$ gives
\begin{align*}
 &\int_Q\eta^2uw\left(\frac{f(w)}w-\frac{f(u)}u\right)(u/w-1)_+\,ds\,dt
 \quad+\int_Q\eta^2w^2|\nabla(u/w-1)_+|^2\,ds\,dt\\
 &=-2\int_Q\eta w(u-w)_+\nabla\eta\cdot\nabla(u/w-1)_+\,ds\,dt\\
 &\le \tfrac12\int_Q\eta^2w^2|\nabla(u/w-1)_+|^2\,ds\,dt
   +2\int_Q(u-w)_+^2|\nabla\eta|^2\,ds\,dt .
\end{align*}
To approach the axes, we multiply a radial cutoff by
$\min\{1,(2\min\{s,t\}/h-1)_+\}$ and use approximation in $H^1$.
For fixed $R>1$ the boundary inequality and local Lipschitz bounds imply
\begin{align*}
 (u-w)_+(s,t)&\le C_R\min\{s,t\}\qquad\text{for }(s,t)\in Q\cap B_{R^2},\\
 \frac C{h^2}\int_{Q\cap B_{R^2}\cap\{\min(s,t)<h\}}(u-w)_+^2\,ds\,dt
 &\le \frac{C_R}{h^2}\int_0^h t^2\,dt=\frac{C_Rh}3\longrightarrow0 .
\end{align*}
Let $r^2=s^2+t^2$. Taking the radial cutoff
$\eta=\min\{1,(\log(R^2/r))_+/\log R\}$ and letting $h\downarrow0$, we obtain
\begin{align*}
 0&\le\int_{Q\cap B_R}u\left(\frac{f(w)}w-\frac{f(u)}u\right)(u-w)_+\,ds\,dt\\
 &\le 2\int_{Q\cap(B_{R^2}\setminus B_R)}|\nabla\eta|^2\,ds\,dt
   =\pi\int_R^{R^2}\frac{1}{r(\log R)^2}\,dr
   =\frac{\pi}{\log R}\longrightarrow0,\\
 \{u>w\}&=\left\{u\left(\frac{f(w)}w-\frac{f(u)}u\right)(u-w)_+>0\right\}
   =\varnothing .
\end{align*}
\end{proof}

For the first family we need continuity as the coefficients vary. For both families we need a lower bound near the vertex that is independent of the degree.
\begin{lemma}\label{quadrant}
Let $W$ be a polynomial double well satisfying
\begin{equation*}
 f(s)\ge s(1-s^2),\qquad f(s)-sf'(s)>0\qquad\text{for }0<s<1.
\end{equation*}
In $Q=\{s,t>0\}$ there is a unique solution, locally Lipschitz on
$\overline Q$, of
\begin{equation*}
 -\Delta u=f(u),\qquad 0<u<1\quad\text{in }Q,\qquad u=0\quad\text{on }\partial Q .
\end{equation*}
Its odd extension across each axis is an entire solution, even in
$x$ and $y$, satisfying \eqref{norm}. In $Q$,
\begin{align*}
 u(s,t)&=u(t,s)\ge\tanh(s/2)\tanh(t/2),\qquad u_s,u_t>0,\\
 \frac{u(s,t)}{st}&\ge\tanh^2(1/2)\qquad\text{for }(s,t)\in Q\cap B_1.
\end{align*}
For polynomials of bounded degree the extended solution depends
continuously on the coefficients in $C^2_{\rm loc}(\R^2)$.
\end{lemma}

\begin{proof}
The function $v(s,t)=\tanh(s/2)\tanh(t/2)$ is a subsolution on every square $(0,R)^2$. In fact, the assumed lower bound for $f$ implies
\begin{align*}
 -\Delta v
 &=\tfrac12 v\big(1-\tanh^2(s/2)\big)+\tfrac12 v\big(1-\tanh^2(t/2)\big)\\
 &\le v\big(1-\tanh^2(s/2)\tanh^2(t/2)\big)=v(1-v^2)\le f(v).
\end{align*}
Let us iterate from this function with its boundary values fixed. For $C\ge\|f'\|_{L^\infty([0,1])}$, two successive iterates $v,w$ satisfy
\begin{align*}
 (-\Delta+C)w&=f(v)+Cv,\qquad
 w|_{\partial(0,R)^2}=v|_{\partial(0,R)^2}=\tanh(s/2)\tanh(t/2),\\
 (-\Delta+C)(w-v)&=f(v)+\Delta v\ge0,\\
 (-\Delta+C)(1-w)&=f(1)-f(v)+C(1-v)=\int_v^1(f'(s)+C)\,ds\ge0,\\
 v\le w\le1&\ \Longrightarrow\
 f(w)+\Delta w=\int_v^w(f'(s)+C)\,ds\ge0 .
\end{align*}
By monotone convergence, odd reflection and interior estimates,
\begin{align*}
 -\Delta u&=f(u)\quad\text{in }(-R,R)^2,\qquad
 \tanh(s/2)\tanh(t/2)\le u\le1\quad\text{in }(0,R)^2,\\
 \|u\|_{C^{2,\alpha}(B_{R/2})}&\le C
 \qquad\text{for }R\ge2,\ 0<\alpha<1.
\end{align*}
As $R\to\infty$, a subsequence converges in $C^2$ on every compact subset of the plane to an entire solution $u$. The strong maximum principle excludes the constant $1$ since $u$ vanishes on the axes. Furthermore, the quotient $\tanh(s/2)/s$ decreases on the positive half line:
\begin{align*}
 -\Delta u&=f(u)\quad\text{in }\R^2,\qquad
 \tanh(s/2)\tanh(t/2)\le u(s,t)<1\quad\text{in }Q,\\
 \frac{d}{ds}\frac{\tanh(s/2)}s
 &=\frac{s-\sinh s}{2s^2\cosh^2(s/2)}\le0\qquad\text{for }s>0.
\end{align*}
\begin{equation*}
 \frac{u(s,t)}{st}\ge \frac{\tanh(s/2)}s\,\frac{\tanh(t/2)}t
 \ge\tanh^2(1/2)\qquad\text{for }(s,t)\in Q\cap B_1.
\end{equation*}
Uniqueness follows by applying Lemma~\ref{orderQ} in both orders to two solutions with zero boundary values. Interchanging $s,t$ thus leaves $u$ unchanged. For $h>0$, the translates by $(h,0)$ and $(0,h)$ are nonnegative on the axes, so the same lemma implies
\[
 u(s,t)\le\min\{u(s+h,t),u(s,t+h)\}.
\]
Both derivatives $u_s,u_t$ are therefore nonnegative. Each solves the linearized equation and each is nonzero somewhere, since $u$ is positive in $Q$ and vanishes on both axes. The strong maximum principle implies $u_s,u_t>0$ in $Q$.

On compact coefficient families of bounded degree, for $\widetilde W\to W$,
\begin{align*}
 \|\tilde u\|_{C^{2,\alpha}(B_R)}&\le C_R,\qquad
 \|\Delta\tilde u+f(\tilde u)\|_\infty
 \le\|\widetilde W'-W'\|_{L^\infty([-1,1])}\to0,\\
 \tilde u\to w\ \text{in } C^2_{\rm loc}
 &\ \Longrightarrow\
 \begin{cases}
 -\Delta w=f(w),\quad w|_{\partial Q}=0,\\
 \tanh(s/2)\tanh(t/2)\le w\le1\quad\text{in }Q
 \end{cases}
 \ \Longrightarrow\ w=u .
\end{align*}
Thus $\tilde u\to u$ in $C^2_{\rm loc}(\R^2)$.

It remains to check the signs in the original coordinates. In the sector $s>t>0$,
\begin{equation*}
 L_u(u_t-u_s)=0,\qquad
 (u_t-u_s)(s,s)=0,\qquad (u_t-u_s)(s,0)=u_t(s,0)>0 .
\end{equation*}
The last inequality is Hopf's lemma. For $\zeta\in C_c^\infty(\{s>t>0\})$,
\begin{align*}
 |\nabla\zeta|^2
 &=u^2|\nabla(\zeta/u)|^2+\nabla u\cdot\nabla(\zeta^2/u),\\
 Q_u(\zeta)
 &=\int_{s>t>0}u^2|\nabla(\zeta/u)|^2\,ds\,dt
   +\int_{s>t>0}\frac{f(u)-uf'(u)}{u}\,\zeta^2\,ds\,dt .
\end{align*}
We use the logarithmic cutoff $\eta=\min\{1,(\log(R^2/r))_+/\log R\}$,
where $r^2=s^2+t^2$. The negative part of $u_t-u_s$ has zero trace on the sides of the sector. We may thus use $\zeta=\eta(u_t-u_s)_-$, extended by zero, by approximation. Fatou's lemma and the equation for $u_t-u_s$ imply
\begin{align*}
 &\int_{s>t>0}\frac{f(u)-uf'(u)}{u}\eta^2(u_t-u_s)_-^2\,ds\,dt\\
 &\le Q_u\big(\eta(u_t-u_s)_-\big)\\
 &=\int_{s>t>0}(u_t-u_s)_-^2|\nabla\eta|^2\,ds\,dt
   -\int_{s>t>0}\eta^2(u_t-u_s)_-L_u(u_t-u_s)\,ds\,dt\\
 &\le\frac{C\|\nabla u\|_\infty^2}{\log R}\longrightarrow0.
\end{align*}
By the strong maximum principle and odd reflection,
\begin{align*}
 u_t(s,t)&>u_s(s,t)>0 \qquad\text{for }s>t>0,\\
 u_t(s,-t)&=u_t(s,t),\qquad u_s(s,-t)=-u_s(s,t),\\
 x,y>0&\ \Longrightarrow\ s>|t|\ \Longrightarrow\ u_t>|u_s|.
\end{align*}
\begin{equation*}
 \sqrt2\,u_x=u_s-u_t<0,\qquad \sqrt2\,u_y=u_s+u_t>0 .
\end{equation*}
By evenness and the strong maximum principle,
\begin{align*}
 u_x(x,-y)=u_x(x,y)\le0,\quad L_u u_x=0
 &\ \Longrightarrow\ u_x<0\quad\text{for }x>0,\\
 u_y(-x,y)=u_y(x,y)\ge0,\quad L_u u_y=0
 &\ \Longrightarrow\ u_y>0\quad\text{for }y>0.
\end{align*}
\end{proof}

To follow the index along a path of polynomials we need uniform estimates at infinity as well as continuity on compact sets.
\begin{proposition}\label{saddle}
For a compact family of polynomials of bounded degree satisfying
the hypotheses of Lemma~\ref{quadrant}, the extended solutions belong to
$\mathcal M_4$ and have $a=0$, $\theta=\pi/4$ and $r=0$. Uniformly
over the family,
\begin{equation}\label{tails}
 \sup_{s\in\R}\sum_{j=0}^2|D^j(u(s,t)-H(s))|\le Ce^{-ct}\qquad\text{for }t\ge1.
\end{equation}
The corresponding estimates hold on the other three ends by symmetry.
Along every continuous path in this family the hypotheses of
Lemma~\ref{outside} and Corollary~\ref{coefjump} hold.
\end{proposition}

\begin{proof}
For $s\ge0$, $u(s,t)$ increases with $t$ and is bounded by $1$.
Interior compactness therefore gives convergence of $u(s,t+h)$ as $h\to\infty$ in $C^2$ on compact sets to a function of $s$ alone. This function vanishes at zero and lies between $\tanh(s/2)$ and $1$ for $s\ge0$. It solves the heteroclinic equation and is concave on the positive half line. Its derivative tends to zero at infinity. Hence the first integral is zero, and the limit is $H$. In particular,
\[
 0\le H(s)-u(s,t)\le 1-\tanh(s/2)\tanh(t/2)
 \le 2e^{-s}+2e^{-t}\qquad\text{for }s,t\ge0 .
\]
The initial data $H(0)=0$, $H'(0)=\sqrt{2W(0)}$ and
Lemma~\ref{quadrant} give continuity of $H$ and $u$ in the
coefficients. By Dini's theorem on the product of $[0,S]$ with
the coefficient family,
\begin{align*}
 \sup_{s\ge0}|H(s)-u(s,t)|
 &\le \sup_{0\le s\le S}|H(s)-u(s,t)|+2e^{-S}+2e^{-t},\\
 \limsup_{t\to\infty}\sup_{s\ge0}|H(s)-u(s,t)|
 &\le2e^{-S}\xrightarrow[S\to\infty]{}0
 \qquad\text{uniformly in the coefficients}.
\end{align*}
For $s\ge0$,
\begin{align*}
 -\Delta(H-u)&=f(H)-f(u)=(H-u)\int_0^1 f'(u+v(H-u))\,dv,\\
 \left|\int_0^1 f'(u+v(H-u))\,dv-f'(H)\right|
 &\le C\sup_{s\ge0}|H-u|\longrightarrow0\qquad\text{as }t\to\infty.
\end{align*}
To improve uniform convergence to exponential decay, let us use
\[
 \psi(s)=(2-e^{-s})H'(s)+\delta .
\]
First choose $S$ so large that $f'(H)\le-1$ on $[S,\infty)$ for the whole family. Since $H''\le0$ on the positive half line and $H'''=-f'(H)H'$, we have
\[
 -\psi''-f'(H)\psi=e^{-s}(H'-2H'')-\delta f'(H).
\]
This expression is at least $\delta$ on $[S,\infty)$. The minimum of $H'$ on $[0,S]$ and over the family is positive, so we can fix $\delta>0$ small enough that the expression has a positive lower bound on the whole half line. Since $\psi$ is uniformly bounded, we may now choose $t_1$ large and $0<c<1$ small so that
\[
 -\psi''-\psi\int_0^1 f'(u+v(H-u))\,dv>c^2\psi
 \qquad\text{for }s\ge0,\ t\ge t_1 .
\]
Let $C\delta\ge2$. The function $(H-u)/\psi-Ce^{-c(t-t_1)}$ is nonpositive on $s=0$ and $t=t_1$. Its upper limit at infinity is nonpositive as well. Indeed $(H-u)/\psi\to0$ uniformly as $t\to\infty$, while for $t$ in a compact interval,
\[
 \lim_{s\to\infty}(H(s)-u(s,t))=1-H(t)
 \le 2e^{-t}\le C\delta e^{-c(t-t_1)}
\]
locally uniformly by symmetry. At a positive interior maximum the derivative in $s$ of $(H-u)/\psi$ would vanish. The equation for $H-u$ would then imply
\[
 c^2(H-u)<\psi\Delta\left(\frac{H-u}{\psi}\right)
 \le c^2C e^{-c(t-t_1)}\psi<c^2(H-u).
\]
This proves $0\le H-u\le Ce^{-c(t-t_1)}\psi$.
By odd reflection and interior estimates,
\begin{align*}
 \sup_{s\in\R}\sum_{j=0}^2 |D^j(u(s,t)-H(s))|
 &\le C\sup_{s\in\R,\,|h|\le1/2}|u(s,t+h)-H(s)|
 \le Ce^{-ct}\quad\text{for }t\ge1,\\
 1-|u(s,t)|&\le2e^{-|s|}+2e^{-|t|}.
\end{align*}
Reflecting and interchanging $s,t$ gives, for $s^2+t^2\ge5$,
\begin{align*}
 \sum_{j=0}^2 |D^j(u-\operatorname{sgn}(t)H(s))|
 &\le Ce^{-c\sqrt{s^2+t^2}}\qquad\text{for }|t|\ge|s|/2,\\
 \sum_{j=0}^2 |D^j(u-\operatorname{sgn}(s)H(t))|
 &\le Ce^{-c\sqrt{s^2+t^2}}\qquad\text{for }|s|\ge|t|/2.
\end{align*}
The two estimates also hold on the overlap. A smooth angular partition of unity thus leaves a remainder in $W^{2,2}(\R^2)$. For the dependence on the coefficients, Lemma~\ref{quadrant} implies
\begin{align*}
 \|\widetilde W''(\tilde u)-W''(u)\|_{L^\infty(B_R)}
 &\le\|\widetilde W''-W''\|_{L^\infty([-1,1])}
     +C\|\tilde u-u\|_{L^\infty(B_R)}\longrightarrow0
\end{align*}
as $\widetilde W\to W$ in the coefficients. Together with \eqref{tails}, this proves the assertions for a continuous path.
\end{proof}

\subsection{Negative directions on annuli and the choice of the coefficient}

The new negative directions are supported near the intersection of the nodal lines. To estimate the angular integral of $f'(u)$ there, we need an upper bound on $u$ that keeps track of the coefficient of the logarithm. Let us use polar coordinates and set
\begin{equation*}
 (s,t)=r(\cos\alpha,\sin\alpha),\qquad \ell=\log(1/r).
\end{equation*}

\begin{lemma}\label{cornerlem}
For odd $N\ge3$ and $0\le\mu\le1/4$ the saddle of
Proposition~\ref{saddle} for $W_{N,\mu}$ satisfies
$\|\nabla u\|_\infty\le1$. For $0<r\le1$ and $0\le\alpha\le\pi/2$,
\begin{equation}\label{corner}
 0\le u(r,\alpha)\le r^2\left(2+\frac{\mu c_N}{\pi}\ell\right)\sin2\alpha .
\end{equation}
\end{lemma}

\begin{proof}
By Lemmas~\ref{hamlemma} and~\ref{wells} and the definition of $G_N$,
\begin{align*}
 \tfrac12|\nabla u|^2&\le W_{N,\mu}(u)\le W_{N,\mu}(0)\\
 &=\tfrac14+\mu\int_0^1\big(G_N(s)-c_N(3s-s^3)/2\big)\,ds
 \le \tfrac14+\mu c_N<\tfrac12 .
\end{align*}
By \eqref{example},
\begin{align*}
 0\le u(s,t)
 &=\int_0^s u_s(v,t)\,dv=\int_0^t u_t(s,v)\,dv\\
 &\le \min\{s,t\}=r\min\{\sin\alpha,\cos\alpha\}\le r\sin2\alpha,\\
 -\Delta u&=(1-\mu c_N/2)u(1-u^2)+\mu(G_N(u)-c_Nu)\\
 &\le u+\mu c_N\le r\sin2\alpha+\mu c_N .
\end{align*}
For $\Delta=\partial_{rr}+r^{-1}\partial_r+r^{-2}\partial_{\alpha\alpha}$,
\begin{align*}
 -\Delta(r^2\ell\sin2\alpha)
 &=-\big((2\ell-3)+(2\ell-1)-4\ell\big)\sin2\alpha=4\sin2\alpha,\\
 -\Delta(r^3\sin2\alpha)&=-(6+3-4)r\sin2\alpha=-5r\sin2\alpha,\\
 -(\partial_{\alpha\alpha}+4)
 \left[-\tfrac14+(\tfrac14-\alpha/\pi)\cos2\alpha\right]
 &=1-\tfrac4\pi\sin2\alpha,\\
 \left|\partial_\alpha\left[-\tfrac14+(\tfrac14-\alpha/\pi)\cos2\alpha\right]\right|
 &\le\tfrac1\pi+\tfrac12 .
\end{align*}
Since the bracket vanishes at $0$ and $\pi/2$,
\begin{align*}
 0\le\tfrac14-(\tfrac14-\alpha/\pi)\cos2\alpha
 &\le(\tfrac1\pi+\tfrac12)\min\{\alpha,\pi/2-\alpha\}\\
 &\le(\tfrac14+\tfrac\pi8)\sin2\alpha\le\sin2\alpha .
\end{align*}
These identities suggest adding the angular correction in brackets to the term in $r^2\ell\sin 2\alpha$. The resulting function satisfies
\begin{align*}
 &-\Delta\left\{r^2\left[\left(2+\frac{\mu c_N}{\pi}\ell-\frac r5\right)\sin2\alpha
             +\mu c_N\left(-\frac14+
                    \left(\frac14-\frac\alpha\pi\right)\cos2\alpha\right)\right]\right\}\\
 &=\frac{4\mu c_N}{\pi}\sin2\alpha+r\sin2\alpha+
     \mu c_N\left(1-\frac4\pi\sin2\alpha\right)
   \ge-\Delta u,\\
 &u(1,\alpha)\le \sin2\alpha\le(2-\mu c_N-1/5)\sin2\alpha .
\end{align*}
Both boundary values on the axes are zero. The maximum principle gives
\begin{align*}
 u(r,\alpha)&\le r^2\left[\left(2+\frac{\mu c_N}{\pi}\ell-\frac r5\right)\sin2\alpha
        +\mu c_N\left(-\frac14+
                    \left(\frac14-\frac\alpha\pi\right)\cos2\alpha\right)\right]\\
 &\le r^2\left(2+\frac{\mu c_N}\pi\ell\right)\sin2\alpha .
\end{align*}
\end{proof}

For radial tests the Dirichlet energy takes a particularly simple form in $\ell$. The estimate \eqref{corner} bounds the remaining term from below after angular integration.
\begin{lemma}\label{radial}
Let $u$ be as in Lemma~\ref{cornerlem}. For $\zeta(r)=p(\ell)$ with
$p\in H^1(\R)$ compactly supported in $[2,\infty)$,
\begin{equation}\label{radialQ}
 \frac{Q_u(\zeta)}{2\pi}
 =\int_2^\infty\left(|p'|^2-
    \frac{4r^2p^2}{\pi}\int_0^{\pi/4} f'(u(r,\alpha))\,d\alpha\right)\,d\ell .
\end{equation}
For $\ell\ge2$,
\begin{equation*}
 \frac{4r^2}{\pi}\int_0^{\pi/4} f'(u(r,\alpha))\,d\alpha
 \ge\frac{2\mu}{2\pi+\mu c_N\ell}
 \int_0^{\min\{\sqrt N,\,\sqrt N r^2(2\pi+\mu c_N\ell)/2\}}
 (1-v^2/N)^N\,dv .
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{cornerlem}, $|u|\le r\le e^{-2}<1/4$ for
$\ell\ge2$. Hence
\begin{align*}
 f'(u)&=(1-\mu c_N/2)(1-3u^2)-\mu c_N+\mu\sqrt N(1-u^2)^N\\
 &\ge \tfrac78\cdot\tfrac{13}{16}-\tfrac14+\mu\sqrt N(1-u^2)^N
 \ge\mu\sqrt N(1-u^2)^N .
\end{align*}
Since $f'$ is even and $u$ is odd in $s,t$ and symmetric under their interchange, the angular integral over the circle is eight times that over $[0,\pi/4]$. As $r\zeta_r=-p'(\ell)$ and $dr/r=-d\ell$, this proves \eqref{radialQ}.
By Lemma~\ref{cornerlem}, for $0\le\alpha\le\pi/4$,
\begin{equation*}
 0\le\sqrt N u(r,\alpha)
 \le 2\sqrt N r^2(2+\mu c_N\ell/\pi)\alpha.
\end{equation*}
Changing variables to $v=2\sqrt N r^2(2+\mu c_N\ell/\pi)\alpha$,
\begin{align*}
 &\frac{4r^2}{\pi}\int_0^{\pi/4}f'(u(r,\alpha))\,d\alpha\\
 &\quad\ge\frac{4\mu\sqrt N r^2}{\pi}\int_0^{\pi/4}
   \left(1-4r^4(2+\mu c_N\ell/\pi)^2\alpha^2\right)_+^N\,d\alpha\\
 &\quad=\frac{2\mu}{2\pi+\mu c_N\ell}
   \int_0^{\min\{\sqrt N,\,\sqrt N r^2(2\pi+\mu c_N\ell)/2\}}
          (1-v^2/N)^N\,dv .
\end{align*}
\end{proof}

We count negative directions separately on disjoint annuli.
\begin{lemma}\label{modes}
For $u$ as in Lemma~\ref{radial}, let $(\ell_{j-1},\ell_j)$ be the intervals of a finite partition
of a compact subinterval of $[2,\infty)$. If, on each such interval,
\begin{equation*}
 \frac{4r^2}{\pi}\int_0^{\pi/4} f'(u(r,\alpha))\,d\alpha
 \ge q_j\ge0,
\end{equation*}
then
\begin{align*}
 I_N(\mu)&\ge\sum_j\#\{k\ge1:\ k\pi<(\ell_j-\ell_{j-1})\sqrt{q_j}\}\\
 &\ge\sum_j\left(\frac{\ell_j-\ell_{j-1}}{\pi}\sqrt{q_j}-1\right).
\end{align*}
Here $k$ ranges over the positive integers.
\end{lemma}
\begin{proof}
We extend each Dirichlet mode by zero outside its interval. By \eqref{radialQ} and orthogonality, every nonzero linear combination of the indicated modes satisfies
\begin{align*}
 p(\ell)&=\sum_j\mathbf1_{(\ell_{j-1},\ell_j)}(\ell)
       \sum_k b_{jk}\sin\frac{k\pi(\ell-\ell_{j-1})}{\ell_j-\ell_{j-1}},\\
 \frac{Q_u(p(\log(1/r)))}{2\pi}
 &\le\sum_j\int_{\ell_{j-1}}^{\ell_j}(|p'|^2-q_j p^2)\,d\ell\\
 &=\sum_j\frac{\ell_j-\ell_{j-1}}2
   \sum_k b_{jk}^2\left(\frac{k^2\pi^2}{(\ell_j-\ell_{j-1})^2}-q_j\right)<0
 \qquad\text{for }p\ne0
\end{align*}
and all these radial tests are even in $x,y$.
\end{proof}

A single interval suffices for a uniform estimate. Subdividing it allows us to keep the leading constant in the limit.
\begin{proposition}\label{count}
For the saddles of Lemma~\ref{cornerlem} there is an absolute $c>0$
such that
\begin{equation*}
 I_N(\mu)\ge c\left(1+\min\{\sqrt\mu\,\log N,\sqrt{\log N}\}\right).
\end{equation*}
If $0<\mu_N\le1/4$ and $\mu_N\log N\to\infty$, then
\begin{equation*}
 \liminf_{\substack{N\to\infty\\N\ {\rm odd}}}
 \frac{I_N(\mu_N)}{\sqrt{\log N}}\ge\frac{\sqrt2}{\pi}.
\end{equation*}
\end{proposition}

\begin{proof}
By Lemma~\ref{radial}, for $2\le\ell\le T=\tfrac14\log N$,
\begin{align*}
 \sqrt N r^2(2\pi+\mu c_N\ell)/2
 &\ge e^{2(T-\ell)}\pi\ge1,\\
 \frac{4r^2}{\pi}\int_0^{\pi/4}f'(u(r,\alpha))\,d\alpha
 &\ge\frac{2\mu}{2\pi+\mu c_N T}\int_0^{1/2}(1-v^2)\,dv
 \ge\frac{c\mu}{1+\mu T}.
\end{align*}
When $T>2$ we apply Lemma~\ref{modes} on $(2,T)$. Since Lemma~\ref{negative} also gives $I_N(\mu)\ge1$, the estimates below hold for $T\le2$ as well:
\begin{align*}
 I_N(\mu)&\ge\#\left\{k\in\mathbb N:1\le k<
       \frac{(T-2)_+}{\pi}\sqrt{\frac{c\mu}{1+\mu T}}\right\}\\
 &\ge\frac{(T-2)_+}{\pi}\sqrt{\frac{c\mu}{1+\mu T}}-1
 \ge c\,\frac{\sqrt\mu\,\log N}{\sqrt{1+\mu\log N}}-C,\\
 1+\mu\log N&\le2\max\{1,\mu\log N\},\qquad I_N(\mu)\ge1,\\
 (2+C)I_N(\mu)&\ge 1+I_N(\mu)+C
 \ge 1+c\,\min\{\sqrt\mu\,\log N,\sqrt{\log N}\}.
\end{align*}

For the second assertion take $\mu=\mu_N$ and fix $0<\eta<1/2$.
For $\eta T\ge2$ and $\ell=Tz$, $\eta\le z\le1-\eta$,
\begin{align*}
 \tfrac12\sqrt N r^2(2\pi+\mu c_N\ell)&\ge\pi e^{2\eta T},\\
 0\le c_N-\int_0^{\min\{\sqrt N,\,\pi e^{2\eta T}\}}
             (1-v^2/N)^N\,dv
 &\le\int_{\pi e^{2\eta T}}^\infty e^{-v^2}\,dv=o(1),\\
 0\le\frac{2\pi}{\mu c_N Tz}&\le\frac{64\pi}{3\eta\mu_N\log N}\longrightarrow0 .
\end{align*}
By Lemma~\ref{radial}, uniformly in $z$,
\begin{align*}
 \frac{4Tr^2}{\pi}\int_0^{\pi/4}f'(u(r,\alpha))\,d\alpha
 &\ge\frac{2\mu T(c_N-o(1))}{2\pi+\mu c_N Tz}\\
 &=\frac{2}{z}\frac{1-o(1)/c_N}{1+2\pi/(\mu c_N Tz)}
 =\frac2z-o(1).
\end{align*}
Fix a partition $\eta=z_0<\cdots<z_k=1-\eta$. The error above is uniform, so Lemma~\ref{modes} applies for large $N$ with $\ell_j=Tz_j$ and $q_j=(2/z_j-o(1))/T$. We obtain
\begin{align*}
 I_N(\mu)&\ge\sum_{j=1}^k\#\left\{h\in\mathbb N:h\ge1,\
 \frac{h^2\pi^2}{T^2(z_j-z_{j-1})^2}
 <\frac{2/z_j-o(1)}{T}\right\}\\[-1mm]
 &\ge\sum_{j=1}^k
   \left(\frac{\sqrt T}{\pi}(z_j-z_{j-1})\sqrt{2/z_j-o(1)}-1\right),\\
 \liminf_{\substack{N\to\infty\\N\ {\rm odd}}}
 \frac{I_N(\mu_N)}{\sqrt{\log N}}
 &\ge\frac1{2\pi}\sum_{j=1}^k(z_j-z_{j-1})\sqrt{2/z_j}.
\end{align*}
We first let the mesh of the partition tend to zero and then let $\eta\downarrow0$. It follows that
\begin{align*}
 \liminf_{\substack{N\to\infty\\N\ {\rm odd}}}
 \frac{I_N(\mu_N)}{\sqrt{\log N}}
 &\ge \frac1{2\pi}\int_\eta^{1-\eta}\sqrt{2/z}\,dz
 =\frac{\sqrt2}{\pi}(\sqrt{1-\eta}-\sqrt\eta)
 \xrightarrow[\eta\downarrow0]{}\frac{\sqrt2}{\pi}.
\end{align*}
\end{proof}

We now vary the coefficients continuously. Even if the index decreases along part of the path, the first parameter at which it approaches values above $m$ determines a saddle of index exactly $m$.
\begin{lemma}\label{choice}
Let $W$ vary continuously in the coefficients along a path of
polynomials of bounded degree satisfying the hypotheses of Lemma~\ref{quadrant},
parametrized by $0\le\lambda\le\mu$ and starting at $W_0$.
Let $u$ denote the corresponding saddle. For each integer
$1\le m<\ind(u)|_{\lambda=\mu}$, the parameter
\begin{equation*}
 \lambda_m=\inf\{\lambda\in[0,\mu]:\ind(u)>m\}
\end{equation*}
lies in $(0,\mu)$. At $\lambda_m$,
\begin{equation*}
 \ind(u)=m,\qquad
 \ker_{L^\infty,\mathrm{ev}}L_u
 =\operatorname{span}\{\partial_a u_a|_{a=0}\},\qquad
 \partial_a u_a|_{a=0}\notin L^2(\R^2).
\end{equation*}
\end{lemma}

\begin{proof}
Proposition~\ref{saddle} permits the use of Corollary~\ref{coefjump}.
By Theorem~\ref{main} and that corollary,
\begin{align*}
 \ind(u)|_{\lambda=0}=1,\quad
 \ker_{L^\infty,\mathrm{ev}}L_u|_{\lambda=0}=\{0\}
 &\ \Longrightarrow\ \ind(u)=1\quad\text{for }0\le\lambda\ll1,\\
 \ind(u)|_{\lambda=\mu}>m
 &\ \Longrightarrow\ \ind(u)>m\quad\text{for }0\le\mu-\lambda\ll1.
\end{align*}
Hence $0<\lambda_m<\mu$. Lower semicontinuity gives the first inequality below. By the definition of the infimum, parameters with index at least $m+1$ approach $\lambda_m$ from the right. Corollary~\ref{coefjump} bounds the increase by one. Thus
\begin{align*}
 \ind(u)|_{\lambda=\lambda_m}
 &\le\liminf_{\lambda\uparrow\lambda_m}\ind(u)\le m,\\
 m+1&\le\limsup_{\lambda\downarrow\lambda_m}\ind(u)
 \le\ind(u)|_{\lambda=\lambda_m}+1\le m+1 .
\end{align*}
At $\lambda_m$, Corollary~\ref{coefjump} and
Proposition~\ref{center} now give
\begin{align*}
 \limsup_{\lambda\downarrow\lambda_m}\ind(u)>\ind(u)|_{\lambda=\lambda_m}
 &\ \Longrightarrow\ \dim\ker_{L^\infty,\mathrm{ev}}L_u=1
 \ \Longrightarrow\ \theta'(0)=0,\\
 \ker_{L^\infty,\mathrm{ev}}L_u
 &=\operatorname{span}\{\partial_a u_a|_{a=0}\},\qquad
 \partial_a u_a|_{a=0}\notin L^2(\R^2).
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{quant}]
Proposition~\ref{count} gives both index estimates, the second
with $\mu_N=\mu$. For fixed $N$, Lemmas~\ref{wells}
and~\ref{choice} apply along $W_{N,\lambda}$, $0\le\lambda\le\mu$.
For fixed $m$ choose $C_m$ with $c(1+\sqrt{C_m})>m$ in the uniform
estimate of Proposition~\ref{count}. For all sufficiently large odd $N$,
\begin{equation*}
 \mu=\frac{C_m}{(\log N)^2}\le\frac14,\qquad
 \log N\ge C_m,\qquad I_N(\mu)\ge c(1+\sqrt{C_m})>m .
\end{equation*}
Lemmas~\ref{choice} and~\ref{wells} imply
\begin{equation*}
 0<\lambda_m<\frac{C_m}{(\log N)^2},\qquad
 \|W_{N,\lambda_m}-W_0\|_{C^1([-1,1])}\le\frac{\sqrt\pi\,C_m}{(\log N)^2}.
\end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]
For $0<\mu\le1/4$ with $\sqrt\pi\,\mu<\tau$ and large odd $N$,
Theorem~\ref{quant} and Lemma~\ref{wells} give
\begin{align*}
 I_N(\mu)&>m,\qquad 0<\lambda_m<\mu,\qquad W=W_{N,\lambda_m},\\
 W'''(s)&>0\quad\text{for }s>0,\qquad
 \|W-W_0\|_{C^1([-1,1])}\le\sqrt\pi\,\lambda_m<\sqrt\pi\,\mu<\tau,\\
 \ind(u_0)&=I_N(\lambda_m)=m,\qquad
 \dim\ker_{L^\infty,\mathrm{ev}}L_{u_0}=1 .
\end{align*}
By Proposition~\ref{center} and Corollary~\ref{extrema},
\begin{align*}
 \theta(-a)&=\pi/2-\theta(a),\qquad \theta'(-a)=\theta'(a),\\
 &\#\{a\in(-1,0):\theta\text{ has a strict local extremum at }a\}\\
 &\quad=\#\{a\in(0,1):\theta\text{ has a strict local extremum at }a\}
 \ge m-1,\\
 \theta'(a)&=0\quad\Longrightarrow\quad
 \ker_{L^\infty,\mathrm{ev}}L_{u_a}=\operatorname{span}\{\partial_a u_a\}.
\end{align*}
For $m\ge2$, Corollary~\ref{extrema} gives three inequivalent solutions
for each angle in an open interval.
\end{proof}

At the chosen coefficient the angle has a critical point at the saddle. The symmetry of $\theta'$ distinguishes this point from the strict extrema on either side.
\begin{corollary}
For $W=W_{N,\mu}$ one has
\begin{equation*}
 \#\{a:0<|a|<1,\ \theta\text{ has a strict local extremum at }a\}
 \ge2(I_N(\mu)-1).
\end{equation*}
For $W=W_{N,\lambda_m}$ chosen as in Theorem~\ref{quant},
\begin{equation*}
 \theta'(0)=0,\qquad
 \theta'(-a)\theta'(a)=\theta'(a)^2>0\quad\text{for }0<a\ll1.
\end{equation*}
\end{corollary}

\begin{proof}
Apply Corollary~\ref{extrema} at $W_{N,\mu}$. At $W_{N,\lambda_m}$,
Theorem~\ref{quant} and Proposition~\ref{center} give
$\theta'(0)=0$ and $\theta'(-a)=\theta'(a)$. By
Proposition~\ref{analytic}, the zero of $\theta'$ at $0$ is isolated.
\end{proof}

\subsection{A perturbation near the intersection of the nodal lines}\label{perturb}

We now increase the index one step at a time. A perturbation of size $O(\mu)$ in $C^1([-1,1])$ changes the second derivative at zero by $-\mu\sqrt N$. We exploit this change near the origin and keep the previous negative directions away from it.

Consider the finite sums
\begin{equation}\label{class}
 W(s)=\tfrac14(1-s^2)^2+\sum_j b_j(1-s^2)^{N_j},
 \qquad b_j\ge0,\quad N_j\ge4\text{ even}.
\end{equation}
For fixed $W$ and $\mu\ge0$ put
\begin{equation}\label{pert}
 W_N(s)=W(s)+\frac{\mu\epsilon}{2}(1-s^2)^N,\qquad
 \epsilon=N^{-1/2},\quad N\ge4\text{ even}.
\end{equation}

The perturbation preserves the strict decrease of $f(s)/s$ for $s>0$. Its effect on $f'$ is most apparent at $s=\epsilon v$.
\begin{lemma}\label{pertlemma}
All polynomials in \eqref{class}, including $W_N$ in \eqref{pert},
satisfy the hypotheses of Lemma~\ref{quadrant}.
For $f_N=-W_N'$ and $|s|\le1$,
\begin{equation*}
 \begin{aligned}
 |f_N(s)-f(s)|+\epsilon|f_N'(s)-f'(s)|&\le C\mu e^{-cNs^2},\\
 \|W_N-W\|_{C^1([-1,1])}&\le C\mu,\qquad
 W_N''(0)=W''(0)-\mu/\epsilon .
 \end{aligned}
\end{equation*}
For fixed $\mu$, locally uniformly in $v$,
\begin{equation*}
 \lim_{N\to\infty}\epsilon\big(f_N'(\epsilon v)-f'(\epsilon v)\big)
 =\mu(1-2v^2)e^{-v^2}.
\end{equation*}
For fixed $\mu>0$, $f_N''(2\epsilon)>0$ for all sufficiently large $N$.
\end{lemma}

\begin{proof}
For each potential in \eqref{class},
\begin{align*}
 \frac{f(s)}s&=1-s^2+\sum_j2N_j b_j(1-s^2)^{N_j-1},\\
 \left(\frac{f(s)}s\right)'
 &=-2s-4s\sum_j N_j(N_j-1)b_j(1-s^2)^{N_j-2}<0\qquad\text{for }s>0.
\end{align*}
\begin{align*}
 f(1)&=0,\qquad \{s:W'(s)=0\}=\{0,\pm1\},\qquad W''(\pm1)=2,\\
 f(s)-s(1-s^2)&=s\sum_j2N_j b_j(1-s^2)^{N_j-1}\ge0\quad\text{for }0\le s\le1,\\
 f(s)-sf'(s)&=-s^2\left(\frac{f(s)}s\right)'>0\qquad\text{for }s>0.
\end{align*}
Differentiation of \eqref{pert} gives
\begin{equation}\label{force}
 \begin{aligned}
 f_N(s)-f(s)
 &=\mu N\epsilon s(1-s^2)^{N-1}
 =\frac{\mu s}{\epsilon}(1-s^2)^{N-1},\\
 f_N'(s)-f'(s)
 &=\frac{\mu}{\epsilon}\big(1-(2N-1)s^2\big)(1-s^2)^{N-2}.
 \end{aligned}
\end{equation}
For $|s|\le1$,
\begin{align*}
 (1-s^2)^{N-2}&\le e^{-(N-2)s^2}\le e^{-Ns^2/2},\\
 |f_N(s)-f(s)|+\epsilon|f_N'(s)-f'(s)|
 &\le\mu(1+\sqrt N|s|+2Ns^2)e^{-Ns^2/2}
 \le C\mu e^{-cNs^2}.
\end{align*}
Consequently,
\begin{align*}
 \|W_N-W\|_{C^1([-1,1])}
 &\le\mu\epsilon/2+\sup_{|s|\le1}|f_N(s)-f(s)|\le C\mu,\\
 W_N''(0)&=W''(0)-\mu/\epsilon .
\end{align*}
For bounded $v$, uniformly as $N\to\infty$,
\begin{align*}
 (N-2)\log(1-v^2/N)&=-v^2+O\big((v^2+v^4)/N\big),\\
 \epsilon\big(f_N'(\epsilon v)-f'(\epsilon v)\big)
 &=\mu\big(1-(2-1/N)v^2\big)(1-v^2/N)^{N-2}\\
 &=\mu(1-2v^2)e^{-v^2}+o(1).
\end{align*}
The loss of concavity follows by differentiating \eqref{force},
\begin{align*}
 \epsilon^2 f_N''(2\epsilon)
 &=\epsilon^2 f''(2\epsilon)
 +\mu\left.\frac{d}{dv}
 \left[\big(1-(2-1/N)v^2\big)(1-v^2/N)^{N-2}\right]\right|_{v=2}\\
 &\longrightarrow\mu(4\cdot2^3-6\cdot2)e^{-4}=20\mu e^{-4}>0
 \qquad\text{for }\mu>0.
\end{align*}
\end{proof}

For each fixed potential in this class we can choose the coefficient first and the degree afterwards.
\begin{proposition}\label{increase}
Fix $W$ in \eqref{class}. For all sufficiently small fixed $\mu>0$
and all sufficiently large even $N$ depending on $W,\mu$, the saddles
$u,u_N$ for $W,W_N$ satisfy
\begin{equation*}
 \ind(u_N)\ge\ind(u)+1 .
\end{equation*}
\end{proposition}

In the next three lemmas we use the coordinates \eqref{rotation} for the saddle solutions $u,u_N$ of Proposition~\ref{increase}. We fix $0<\mu\le1$ and let $N$ tend to infinity through even integers. Constants may depend on $W$.

We first show that the negative directions for $u$ can be chosen to vanish in a disk about the origin and remain negative for $u_N$.
\begin{lemma}\label{persist}
As $N\to\infty$,
\begin{equation}\label{conv}
 u_N\longrightarrow u\qquad\text{in } C^1_{\rm loc}(\R^2),
\end{equation}
\begin{equation}\label{form}
 Q_{u_N}(\zeta)\longrightarrow Q_u(\zeta)
 \qquad\big(\zeta\in C_c^\infty(\R^2\setminus\{0\})\big).
\end{equation}
For some $h>0$ there is a space of dimension $\ind(u)$ consisting of smooth even functions with compact support that vanish on $B_h$. On this space $Q_{u_N}$ is negative definite for all sufficiently large $N$.
\end{lemma}

\begin{proof}
By Lemma~\ref{pertlemma} and interior estimates, for $1<p<\infty$,
\begin{align*}
 \|\Delta u_N\|_\infty&\le\|f\|_{L^\infty([-1,1])}+C\mu,\\
 \|u_N\|_{W^{2,p}(B_R)}
 &\le C_{R,p}\big(\|u_N\|_{L^\infty(B_{2R})}+
                   \|\Delta u_N\|_{L^\infty(B_{2R})}\big)\le C_{R,p}.
\end{align*}
Off the axes, by Lemma~\ref{quadrant},
\begin{align*}
 |\Delta u_N+f(u_N)|
 &=\frac{\mu |u_N|}{\epsilon}(1-u_N^2)^{N-1}
 \le C\mu e^{-cNu_N^2}\\
 &\le C\mu\exp\big(-cN\tanh^2(s/2)\tanh^2(t/2)\big)
 \longrightarrow0 .
\end{align*}
By dominated convergence and compactness for $p>2$, along a subsequence,
\begin{align*}
 \|\Delta u_N+f(u_N)\|_{L^p(B_R)}&\longrightarrow0,\qquad
 u_N\longrightarrow w\quad\text{in }C^1_{\rm loc},\\
 -\Delta w=f(w),\quad w|_{\partial Q}=0,\qquad
 \tanh(s/2)\tanh(t/2)&\le w\le1\quad\text{in }Q .
\end{align*}
By Lemma~\ref{quadrant}, $w=u$ for every convergent subsequence,
which proves \eqref{conv}.

For $\zeta\in C_c^\infty(\R^2\setminus\{0\})$,
\begin{align*}
 Q_{u_N}(\zeta)-Q_u(\zeta)
 &=\int_{\R^2}\big(f'(u)-f'(u_N)\big)\zeta^2\,ds\,dt
  -\int_{\R^2}\big(f_N'(u_N)-f'(u_N)\big)\zeta^2\,ds\,dt,\\
 \left|\int_{\R^2}\big(f'(u)-f'(u_N)\big)\zeta^2\,ds\,dt\right|
 &\le C\|\zeta\|_{L^2}^2\sup_{\operatorname{supp}\zeta}|u-u_N|
 \longrightarrow0 .
\end{align*}
Locally uniformly off the axes, by \eqref{conv} and Lemma~\ref{pertlemma},
\begin{equation*}
 |f_N'(u_N)-f'(u_N)|\le C\mu\sqrt N e^{-cNu_N^2}
 \le C\mu\sqrt N e^{-cN}\longrightarrow0 .
\end{equation*}
In a small disk about a point of the axes other than zero, Hopf's lemma
and \eqref{conv} give $|\nabla u_N|\ge c>0$ for large $N$. For a smooth
test $\psi$ supported in the disk,
\begin{align*}
 \operatorname{div}\left(\frac{\psi\nabla u_N}{|\nabla u_N|^2}\right)
 &=\frac{\nabla\psi\cdot\nabla u_N+\psi\Delta u_N}{|\nabla u_N|^2}
   -2\psi\,\frac{D^2u_N(\nabla u_N,\nabla u_N)}{|\nabla u_N|^4},\\
 \int\big(f_N'(u_N)-f'(u_N)\big)\psi\,ds\,dt
 &=\int\nabla\big(f_N(u_N)-f(u_N)\big)\cdot\frac{\psi\nabla u_N}{|\nabla u_N|^2}\,ds\,dt\\
 &=-\int\frac{\mu u_N}{\epsilon}(1-u_N^2)^{N-1}
    \operatorname{div}\left(\frac{\psi\nabla u_N}{|\nabla u_N|^2}\right)\,ds\,dt.
\end{align*}
By the inequality of Cauchy and Schwarz,
\begin{align*}
 &\left|\int\big(f_N'(u_N)-f'(u_N)\big)\psi\,ds\,dt\right|\\
 &\qquad\le C_\psi\|\Delta u_N+f(u_N)\|_{L^2(\operatorname{supp}\psi)}
     \big(1+\|D^2u_N\|_{L^2(\operatorname{supp}\psi)}\big)
 \longrightarrow0 .
\end{align*}
A partition of unity on $\operatorname{supp}\zeta$ now gives \eqref{form}.

Let $\zeta$ run over a basis of a maximal negative subspace of smooth
compactly supported even tests for $Q_u$. For $0<h<1$ set
\begin{equation*}
 \eta(r)=
 \begin{cases}
 0 & 0\le r\le h^2,\\
 \log(r/h^2)/|\log h| & h^2<r<h,\\
 1 & r\ge h .
 \end{cases}
\end{equation*}
Then
\begin{align*}
 \int_{\R^2}|\nabla\eta|^2\,ds\,dt
 &=\frac{2\pi}{|\log h|^2}\int_{h^2}^h\frac1r\,dr
   =\frac{2\pi}{|\log h|},\\
 \|\eta\zeta-\zeta\|_{H^1}
 &\le\|\zeta\|_{H^1(B_h)}+\|\zeta\|_\infty\|\nabla\eta\|_{L^2}
 \le C_\zeta\big(h+|\log h|^{-1/2}\big).
\end{align*}
Smooth $\eta$ radially, keeping it zero on $B_{h^2/2}$ and the
$H^1$ error within the same bound.
By \eqref{form} and polarization, for basis vectors $\zeta,\psi$,
\begin{align*}
 4Q_{u_N}(\eta\zeta,\eta\psi)
 &=Q_{u_N}(\eta(\zeta+\psi))-Q_{u_N}(\eta(\zeta-\psi))\\
 &\longrightarrow 4Q_u(\eta\zeta,\eta\psi).
\end{align*}
For $\psi$ on the $L^2$ unit sphere of this subspace,
\begin{align*}
 \lim_{h\downarrow0}\sup_\psi Q_u(\eta\psi)
 &=\sup_\psi Q_u(\psi)<0,\\
 \lim_{N\to\infty}\sup_\psi Q_{u_N}(\eta\psi)
 &=\sup_\psi Q_u(\eta\psi)<0\qquad\text{for fixed small }h.
\end{align*}
For this choice of $h$ the products $\eta\zeta$ are linearly independent and vanish on $B_{h^2/2}$.
\end{proof}

On the scale $\sqrt\epsilon$ we estimate the difference between $u_N$ and the quadratic term in the Taylor expansion of $u$.
\begin{lemma}\label{innerest}
We have $u_{st}(0,0)\ge\tanh^2(1/2)$. Given $R>1$, for all sufficiently
large $N$ depending on $W,R,\mu$ and all $0\le X,Y\le R$,
\begin{equation}\label{inner}
 \begin{aligned}
 \frac{u_N(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}
 &\ge\tanh^2(1/2)XY,\\
 \left|\frac{u_N(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}
          -u_{st}(0,0)XY\right|
 &\le C\mu\min\{1,X,Y\}.
 \end{aligned}
\end{equation}
Here $C$ is independent of $R,\mu$.
\end{lemma}

\begin{proof}
By oddness and Lemma~\ref{quadrant},
\begin{align*}
 u(s,t)&=\int_0^s\int_0^t u_{st}(v,r)\,dr\,dv,\\
 u_{st}(0,0)&=\lim_{s,t\downarrow0}\frac{u(s,t)}{st}\ge\tanh^2(1/2)>0 .
\end{align*}
On $B_1$ solve
\begin{equation*}
 -\Delta w_N=f_N(u_N)-f(u_N)=\frac{\mu u_N}{\epsilon}(1-u_N^2)^{N-1},
 \qquad w_N|_{\partial B_1}=0 .
\end{equation*}
By oddness and the maximum principle,
\begin{equation*}
 w_N(-s,t)=w_N(s,-t)=-w_N(s,t),\qquad
 w_N|_{\partial(Q\cap B_1)}=0,\qquad w_N\ge0\quad\text{in }Q\cap B_1.
\end{equation*}
On $Q\cap B_{1/\sqrt\epsilon}$, Lemmas~\ref{quadrant}
and~\ref{pertlemma} give
\begin{align*}
 0\le-\Delta_{X,Y}\frac{w_N(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}
 &=\big(f_N(u_N)-f(u_N)\big)(\sqrt\epsilon X,\sqrt\epsilon Y)\\
 &\le C\mu\exp\big(-cN u_N(\sqrt\epsilon X,\sqrt\epsilon Y)^2\big)\\
 &\le C\mu e^{-cX^2Y^2}\le C\mu(e^{-cX^4}+e^{-cY^4}).
\end{align*}
Since the boundary values vanish on the quarter disk, the maximum principle implies
\begin{align*}
 -\partial_{XX}\int_0^X\int_r^\infty e^{-cz^4}\,dz\,dr
 &=e^{-cX^4},\\
 0\le\frac{w_N(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}
 &\le C\mu\int_0^\infty (\min\{X,z\}+\min\{Y,z\})e^{-cz^4}\,dz\\
 &\le 2C\mu\int_0^\infty z e^{-cz^4}\,dz\le C\mu.
\end{align*}
By odd reflection and the gradient estimate on disks of radius
$\sqrt\epsilon/2$, for $(s,t)\in B_{1/2}$,
\begin{equation*}
 |\nabla w_N(s,t)|
 \le C\left(\epsilon^{-1/2}\|w_N\|_\infty
                  +\sqrt\epsilon\|\Delta w_N\|_\infty\right)
 \le C\mu\sqrt\epsilon .
\end{equation*}
On $Q\cap B_{1/(2\sqrt\epsilon)}$,
\begin{align*}
 0\le\frac{w_N(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}
 &=\frac1{\sqrt\epsilon}
  \int_0^X\partial_s w_N(\sqrt\epsilon r,\sqrt\epsilon Y)\,dr\\
 &=\frac1{\sqrt\epsilon}
  \int_0^Y\partial_t w_N(\sqrt\epsilon X,\sqrt\epsilon r)\,dr\\
 &\le C\mu\min\{1,X,Y\}.
\end{align*}
In $B_1$,
\begin{equation*}
 -\Delta(u_N-w_N-u)=f_N(u_N)-(f_N(u_N)-f(u_N))-f(u)
 =f(u_N)-f(u).
\end{equation*}
By Lemma~\ref{persist} and the interior Schauder estimates, for $0<\alpha<1$,
\begin{align*}
 \|u_N-w_N-u\|_{C^{2,\alpha}(B_{1/2})}
 &\le C\big(\|u_N-u\|_{L^\infty(B_1)}+\|w_N\|_{L^\infty(B_1)}\\
 &\hspace{17mm}+\|f(u_N)-f(u)\|_{C^{0,\alpha}(B_1)}\big)\longrightarrow0 .
\end{align*}
For fixed $R>1$, oddness and integration on rectangles give, uniformly
on $[0,R]^2$,
\begin{align*}
 &\frac{(u_N-w_N)(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}
     -u_{st}(0,0)XY\\
 &\qquad=\int_0^X\int_0^Y
 \big(\partial_{st}(u_N-w_N)(\sqrt\epsilon s,\sqrt\epsilon t)-u_{st}(0,0)\big)
 \,dt\,ds=o(1)XY.
\end{align*}
For $N$ sufficiently large depending on $R,\mu$,
\begin{equation*}
 |o(1)|XY\le\frac{\mu XY}{R^2}\le\mu\min\{1,X,Y\}\qquad\text{for }0\le X,Y\le R.
\end{equation*}
Combining the estimates for $w_N$ and $u_N-w_N$ gives the second
bound in \eqref{inner}. The first follows from Lemma~\ref{quadrant}.
\end{proof}

We can now find an additional negative direction supported in a disk whose radius tends to zero.
\begin{lemma}\label{newtest}
For all sufficiently small fixed $\mu>0$ there is $R>1$ such that,
for every sufficiently large $N$, some even $\zeta_N\in H^1(\R^2)$
satisfies
\begin{equation*}
 \operatorname{supp}\zeta_N\subset\overline B_{\sqrt{2\epsilon}R},
 \qquad Q_{u_N}(\zeta_N)<0 .
\end{equation*}
\end{lemma}

\begin{proof}
For fixed $X>0$ the leading term in the rescaled potential has
zero integral over $0<Y<\infty$. Truncation at $Y=X$ gives
\begin{align*}
 \int_0^\infty\partial_Y\big(Ye^{-u_{st}(0,0)^2X^2Y^2}\big)\,dY&=0,\\
 \int_0^X\partial_Y\big(Ye^{-u_{st}(0,0)^2X^2Y^2}\big)\,dY
 &=Xe^{-u_{st}(0,0)^2X^4}>0.
\end{align*}
To keep this boundary term we choose a cutoff that is constant in $Y$ on the sector. For $R>1$ set
\begin{equation*}
 \eta_R(X,Y)=
 \begin{cases}
 1 &\max\{|X|,|Y|\}\le1,\\
 1-\log(\max\{|X|,|Y|\})/\log R&1<\max\{|X|,|Y|\}<R,\\
 0 &\max\{|X|,|Y|\}\ge R .
 \end{cases}
\end{equation*}
On $0\le Y\le X$,
\begin{align*}
 \eta_R(X,Y)&=\eta_R(X,0),\\
 \partial_Y\big(Ye^{-u_{st}(0,0)^2X^2Y^2}\big)
 &=\big(1-2u_{st}(0,0)^2X^2Y^2\big)e^{-u_{st}(0,0)^2X^2Y^2}.
\end{align*}
By reflection and interchange of $X,Y$,
\begin{equation*}
 \int_{\R^2}|\nabla\eta_R|^2\,dX\,dY
 =8\int_1^R\frac{1}{X(\log R)^2}\,dX=\frac8{\log R}.
\end{equation*}
\begin{align}
 &\int_{\R^2}\big(1-2u_{st}(0,0)^2X^2Y^2\big)
     e^{-u_{st}(0,0)^2X^2Y^2}\eta_R^2\,dX\,dY\notag\\
 &=8\int_0^R\eta_R(X,0)^2
   \left[Ye^{-u_{st}(0,0)^2X^2Y^2}\right]_{Y=0}^{Y=X}\,dX\notag\\
 &=8\int_0^R\eta_R(X,0)^2 X e^{-u_{st}(0,0)^2X^4}\,dX\notag\\
 &\ge8\int_0^1 X e^{-u_{st}(0,0)^2X^4}\,dX
 \ge4e^{-u_{st}(0,0)^2}>0 .\label{mass}
\end{align}
For fixed $R$, Lemma~\ref{innerest} and direct differentiation imply
\begin{align*}
 \sup_{[-R,R]^2}\left|\frac{u_N(\sqrt\epsilon X,\sqrt\epsilon Y)}{\epsilon}\right|
 &\le u_{st}(0,0)R^2+C\mu,\\
 \left|\frac{d}{dv}\left((1-2v^2)e^{-v^2}\right)\right|
 &=|4v^3-6v|e^{-v^2}\le Ce^{-cv^2}.
\end{align*}
By Lemmas~\ref{pertlemma} and~\ref{innerest}, on $[0,R]^2$,
\begin{align*}
 &\left|\epsilon\big(f_N'(u_N)-f'(u_N)\big)(\sqrt\epsilon X,\sqrt\epsilon Y)
     -\mu\big(1-2u_{st}(0,0)^2X^2Y^2\big)e^{-u_{st}(0,0)^2X^2Y^2}\right|\\
 &\quad\le o(1)+\mu\left|
 \int_{u_{st}(0,0)XY}^{u_N(\sqrt\epsilon X,\sqrt\epsilon Y)/\epsilon}
        (4v^3-6v)e^{-v^2}\,dv\right|\\
 &\quad\le o(1)+C\mu^2\min\{1,X,Y\}e^{-cX^2Y^2}.
\end{align*}
The $o(1)$ is uniform for fixed $R$, and
\begin{align*}
 \int_0^X\min\{1,X,Y\}e^{-cX^2Y^2}\,dY
 &\le\int_0^\infty Ye^{-cX^2Y^2}\,dY=\frac1{2cX^2}
       \qquad\text{for }X\ge1,\\
 \int_0^R\int_0^R\min\{1,X,Y\}e^{-cX^2Y^2}\,dY\,dX
 &\le 1+2\int_1^\infty\frac{1}{2cX^2}\,dX=1+\frac1c .
\end{align*}
By \eqref{mass}, for $C\mu\le2e^{-u_{st}(0,0)^2}$,
\begin{equation}\label{positive}
 \begin{aligned}
 &\liminf_{N\to\infty}\epsilon\int_{\R^2}
 \big(f_N'(u_N)-f'(u_N)\big)(\sqrt\epsilon X,\sqrt\epsilon Y)\eta_R^2\,dX\,dY\\
 &\qquad\ge4\mu e^{-u_{st}(0,0)^2}-C\mu^2
 \ge2\mu e^{-u_{st}(0,0)^2}.
 \end{aligned}
\end{equation}

Having chosen $\mu$ as in \eqref{positive}, fix $R$ so large that $8/\log R<\mu e^{-u_{st}(0,0)^2}$. Set
$\zeta_N(s,t)=\eta_R(s/\sqrt\epsilon,t/\sqrt\epsilon)$.
By \eqref{rotation} this function is even in $x,y$, and
\begin{equation*}
 \operatorname{supp}\zeta_N
 \subset[-\sqrt\epsilon R,\sqrt\epsilon R]^2
 \subset\overline B_{\sqrt{2\epsilon}R}.
\end{equation*}
Under the change of variables $(s,t)=\sqrt\epsilon(X,Y)$,
\begin{align*}
 \,ds\,dt&=\epsilon\,dX\,dY,\qquad
 |\nabla\zeta_N|^2=\epsilon^{-1}|\nabla\eta_R|^2,\\
 Q_{u_N}(\zeta_N)
 &=\int_{\R^2}\big(|\nabla\eta_R|^2
   -\epsilon f_N'\big(u_N(\sqrt\epsilon X,\sqrt\epsilon Y)\big)\eta_R^2\big)\,dX\,dY\\
 &=\frac8{\log R}-\epsilon\int_{\R^2}
      f'\big(u_N(\sqrt\epsilon X,\sqrt\epsilon Y)\big)\eta_R^2\,dX\,dY\\
 &\quad-\epsilon\int_{\R^2}\big(f_N'(u_N)-f'(u_N)\big)
      (\sqrt\epsilon X,\sqrt\epsilon Y)\eta_R^2\,dX\,dY .
\end{align*}
By \eqref{positive},
\begin{align*}
 \epsilon\left|\int_{\R^2}f'(u_N(\sqrt\epsilon X,\sqrt\epsilon Y))\eta_R^2\,dX\,dY\right|
 &\le4\epsilon R^2\|f'\|_{L^\infty([-1,1])}\longrightarrow0,\\
 \limsup_{N\to\infty}Q_{u_N}(\zeta_N)
 &\le\frac8{\log R}-2\mu e^{-u_{st}(0,0)^2}<0 .
\end{align*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{increase}]
Choose $\mu,R$ as in Lemma~\ref{newtest} and $h$ as in Lemma~\ref{persist}. Take $N$ large enough for both conclusions to hold and for $\sqrt{2\epsilon}R<h$. Every function $\psi$ in the fixed negative subspace then has support disjoint from that of $\zeta_N$. Hence
\begin{equation*}
 Q_{u_N}(\psi+t\zeta_N)=Q_{u_N}(\psi)+t^2Q_{u_N}(\zeta_N)<0
 \qquad\text{for }(\psi,t)\ne(0,0).
\end{equation*}
This proves $\ind(u_N)\ge\ind(u)+1$.
\end{proof}

A single perturbation of $W_0$ already leads to several solutions with the same angle.
\begin{corollary}
For every sufficiently small fixed $\mu>0$ and all sufficiently large
even $N$, consider the potential
\begin{equation*}
 W_0(s)+\frac{\mu}{2\sqrt N}(1-s^2)^N .
\end{equation*}
The angle map has a strict local extremum on each side of $a=0$.
Each angle in some open interval is realized by at least three
inequivalent normalized solutions. For some $0<\lambda<\mu$, replacing
$\mu$ by $\lambda$ gives a saddle with a nonzero bounded even Jacobi field.
\end{corollary}

\begin{proof}
By Theorem~\ref{main}, Proposition~\ref{increase} and Corollary~\ref{extrema},
\begin{align*}
 \ind(u_N)&\ge\ind(u)+1=2,\\
 \#\{a\in(-1,0):\theta\text{ has a strict local extremum at }a\}
 &\ge\ind(u_N)-1\ge1 .
\end{align*}
By Proposition~\ref{center},
\begin{equation*}
 \theta(-a)=\pi/2-\theta(a),\qquad \theta'(-a)=\theta'(a).
\end{equation*}
Corollary~\ref{extrema} gives the three solutions.
With $N$ fixed, apply Lemmas~\ref{pertlemma} and~\ref{choice}
to the path
\begin{equation*}
 W_0(s)+\frac{\lambda}{2\sqrt N}(1-s^2)^N,\qquad
 0\le\lambda\le\mu,\quad m=1 .
\end{equation*}
\end{proof}

By repeating the construction we can prescribe a lower bound for the index while keeping the potential arbitrarily close to $W_0$ in $C^1$.
\begin{corollary}
Given $\tau>0$ and a positive integer $k$, some $W$ of the form
\eqref{class} with $k$ summands satisfies
\begin{equation*}
 \|W-W_0\|_{C^1([-1,1])}<\tau,\qquad
 \ind(u)\ge k+1,\qquad (f(s)/s)'<0\quad\text{for }s>0.
\end{equation*}
\end{corollary}

\begin{proof}
Start with $W_0$. At step $j$ choose $\mu$ so small that Proposition~\ref{increase} applies to the current potential and $C\mu<2^{-j}\tau$ in Lemma~\ref{pertlemma}. Then choose the even integer $N_j$ large enough to increase the index. After $k$ steps we have
\begin{align*}
 \ind(u)&\ge1+k,\\
 \left(\frac{f(s)}s\right)'&=-2s-4s\sum_{j=1}^k N_j(N_j-1)b_j(1-s^2)^{N_j-2}<0
 \quad\text{for }s>0,\\
 \|W-W_0\|_{C^1([-1,1])}
 &\le\sum_{j=1}^k b_j\|(1-s^2)^{N_j}\|_{C^1([-1,1])}
 \le\tau\sum_{j=1}^k2^{-j}<\tau .
\end{align*}
\end{proof}


\small
\begin{thebibliography}{99}\setlength{\itemsep}{2pt}
\bibitem{AC}
S. M. Allen and J. W. Cahn,
A microscopic theory for antiphase boundary motion and its application to antiphase domain coarsening,
Acta Metall. \textbf{27} (1979), 1085--1095.
\bibitem{Cab}
X. Cabr\'e,
Uniqueness and stability of saddle-shaped solutions to the Allen--Cahn equation,
J. Math. Pures Appl. (9) \textbf{98} (2012), 239--256.
\bibitem{CT}
X. Cabr\'e and J. Terra,
Saddle-shaped solutions of bistable diffusion equations in all of $\R^{2m}$,
J. Eur. Math. Soc. \textbf{11} (2009), 819--843.
\bibitem{CT2}
X. Cabr\'e and J. Terra,
Qualitative properties of saddle-shaped solutions to bistable diffusion equations,
Comm. Partial Differential Equations \textbf{35} (2010), 1923--1957.
\bibitem{CM}
O. Chodosh and C. Mantoulidis,
Minimal surfaces and the Allen--Cahn equation on 3-manifolds: index, multiplicity, and curvature estimates,
Ann. of Math. (2) \textbf{191} (2020), 213--328.
\bibitem{DFP}
H. Dang, P. C. Fife, and L. A. Peletier,
Saddle solutions of the bistable diffusion equation,
Z. Angew. Math. Phys. \textbf{43} (1992), 984--998.
\bibitem{dPKP}
M. del Pino, M. Kowalczyk, and F. Pacard,
Moduli space theory for the Allen--Cahn equation in the plane,
Trans. Amer. Math. Soc. \textbf{365} (2013), 721--766.
\bibitem{ME}
M. del Pino, M. Kowalczyk, F. Pacard, and J. Wei,
Multiple-end solutions to the Allen--Cahn equation in $\R^2$,
J. Funct. Anal. \textbf{258} (2010), 458--503.
\bibitem{GG}
N. Ghoussoub and C. Gui,
On a conjecture of De Giorgi and some related problems,
Math. Ann. \textbf{311} (1998), 481--491.
\bibitem{GuiH}
C. Gui,
Hamiltonian identities for elliptic partial differential equations,
J. Funct. Anal. \textbf{254} (2008), 904--933.
\bibitem{Gui}
C. Gui,
Symmetry of some entire solutions to the Allen--Cahn equation in two dimensions,
J. Differential Equations \textbf{252} (2012), 5853--5874.
\bibitem{GWW}
C. Gui, K. Wang, and J. Wei,
Axially symmetric solutions of Allen--Cahn equation with finite Morse index,
arXiv:1901.11263 (2019).
\bibitem{HT}
J. E. Hutchinson and Y. Tonegawa,
Convergence of phase interfaces in the van der Waals--Cahn--Hilliard theory,
Calc. Var. Partial Differential Equations \textbf{10} (2000), 49--84.
\bibitem{KLP}
M. Kowalczyk, Y. Liu, and F. Pacard,
The space of $4$-ended solutions to the Allen--Cahn equation in the plane,
Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire \textbf{29} (2012), 761--781.
\bibitem{NHM}
M. Kowalczyk, Y. Liu, and F. Pacard,
Towards classification of multiple-end solutions to the Allen--Cahn equation in $\R^2$,
Netw. Heterog. Media \textbf{7} (2012), 837--855.
\bibitem{Class}
M. Kowalczyk, Y. Liu, and F. Pacard,
The classification of four-end solutions to the Allen--Cahn equation on the plane,
Anal. PDE \textbf{6} (2013), 1675--1718.
\bibitem{KLPW}
M. Kowalczyk, Y. Liu, F. Pacard, and J. Wei,
End-to-end construction for the Allen--Cahn equation in the plane,
Calc. Var. Partial Differential Equations \textbf{52} (2015), 281--302.
\bibitem{LPW}
Y. Liu, F. Pacard, and J. Wei,
Bouncing Jacobi fields and the Allen--Cahn equation on surfaces,
arXiv:2308.06414 (2023).
\bibitem{LWW}
Y. Liu, K. Wang, and J. Wei,
Stability of the saddle solutions for the Allen--Cahn equation,
arXiv:2001.07356 (2020).
\bibitem{LW}
Y. Liu and J. Wei,
Classification of finite Morse index solutions to the elliptic sine--Gordon equation in the plane,
Rev. Mat. Iberoam. \textbf{38} (2022), 355--432.
\bibitem{Man}
C. Mantoulidis,
Allen--Cahn min-max on surfaces,
J. Differential Geom. \textbf{117} (2021), 93--135.
\bibitem{Modica}
L. Modica,
A gradient bound and a Liouville theorem for nonlinear Poisson equations,
Comm. Pure Appl. Math. \textbf{38} (1985), 679--684.
\bibitem{Mod2}
L. Modica,
The gradient theory of phase transitions and the minimal interface criterion,
Arch. Rational Mech. Anal. \textbf{98} (1987), 123--142.
\bibitem{PR}
F. Pacard and M. Ritor\'e,
From constant mean curvature hypersurfaces to the gradient theory of phase transitions,
J. Differential Geom. \textbf{64} (2003), 359--423.
\bibitem{PW}
F. Pacard and J. Wei,
Stable solutions of the Allen--Cahn equation in dimension 8 and minimal cones,
J. Funct. Anal. \textbf{264} (2013), 1131--1167.
\bibitem{Savin}
O. Savin,
Regularity of flat level sets in phase transitions,
Ann. of Math. (2) \textbf{169} (2009), 41--78.
\bibitem{Sch}
M. Schatzman,
On the stability of the saddle solution of Allen--Cahn's equation,
Proc. Roy. Soc. Edinburgh Sect. A \textbf{125} (1995), 1241--1275.
\bibitem{Smyrnelis}
P. Smyrnelis,
Gradient estimates for semilinear elliptic systems and other related results,
Proc. Roy. Soc. Edinburgh Sect. A \textbf{145} (2015), 1313--1330.
\bibitem{Wang}
K. Wang,
A new proof of Savin's theorem on Allen--Cahn equations,
J. Eur. Math. Soc. \textbf{19} (2017), 2997--3051.
\bibitem{HT2}
K. Wang,
Some remarks on the structure of finite Morse index solutions to the Allen--Cahn equation in $\R^2$,
NoDEA Nonlinear Differential Equations Appl. \textbf{24} (2017), Art. 58.
\bibitem{WW}
K. Wang and J. Wei,
Finite Morse index implies finite ends,
Comm. Pure Appl. Math. \textbf{72} (2019), 1044--1119.
\end{thebibliography}
\end{document}